\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,verbatim}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,67,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksnumbered=true,bookmarksdepth=2,
 pdftitle={Projective trace fields and Tsuboi's one-leaf problem in codimension two},
 pdfauthor={Nuutti Kuosa},
 pdfkeywords={Haefliger structure, germ, foliation, Postnikov section, algebraic K-theory}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\HH}{\mathbb H}
\newcommand{\cO}{\mathcal O}
\newcommand{\cF}{\mathcal F}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tor}{\mathrm{tors}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\hofib}{\operatorname{hofib}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}

\newcommand{\eps}{\varepsilon}
\newcommand{\st}{\Sigma^\infty}
\newcommand{\wedgealt}{\mathbin{\wedge}}
\allowdisplaybreaks[2]
\title{\vspace{-2em}\bfseries\LARGE Projective trace fields and Tsuboi's\\[3pt]
one-leaf problem in codimension two}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small 2 January 2027}
\begin{document}
\maketitle

\begin{abstract}
Tsuboi asked whether a framed smooth Haefliger structure
whose zero section is a leaf is homotopically trivial.
We prove integral nullity in codimension two for groups of
positive germs subject to arithmetic conditions on their
derivatives in a common positive basis. Over either cubic
field of discriminant $-31$ or $-23$, the determinant-normalized
derivatives may lie in the special linear group over the ring
of integers with any three finite places inverted. Projective
derivatives may instead be represented by invertible matrices
over the ring with any two finite places away from two inverted.
Over any cubic field with one real place the projective result
holds for one inverted prime ideal of norm congruent to one
modulo $1440$.

For arbitrary projective traces in either of the two specified
fields we prove nullity through the seventh Postnikov stage
after inverting two. This holds integrally for totally real
algebraic traces. The proof compares two sphere actions,
computes the degree-six diagonal using arithmetic transfers
and controls the eighth stage by descent to the projective
group. Without a trace condition, tests on finite connected
complexes of dimension at most seven or closed connected smooth
eight-manifolds become null on finite regular covers.

\end{abstract}

\section{Motivation and the one-leaf map}

What information about a foliation survives on a single leaf?
The transverse structure restricted to the leaf is determined by
its holonomy. In 1984 Tsuboi asked whether the resulting Haefliger
structure is homotopically trivial when the normal bundle is trivial.
He proved the codimension-one case
\cite[pp.~222--223, Theorem~1.1]{Tsuboi}.
We study the framed version of this question, Problem~9.3 in
the September 2025 revision of the CIRM problem list
\cite[p.~33]{List}. Geometrically, the zero section is a leaf
of a foliation defined near it and transverse to the fibres.
A framing of the normal bundle is part of the data.

The distinction between orientation and framing matters already in
codimension two. The March 2025 version of Question~9.3
\cite[p.~33]{ListFirst} used the oriented classifying spaces.
For $q\ge2$, let $C_2$ act by a half-turn in a coordinate plane
and trivially on its complement. Over $BC_2$ the normal bundle
is the sum of two sign lines and a trivial bundle. Its second
Stiefel--Whitney class is $x^2\ne0$ for the generator
$x\in H^1(BC_2;\FF_2)$. Thus the oriented map cannot be null.
The revised question passes to the homotopy fibres of the
normal bundle classifiers, removing this obstruction.
For $q=1$ the positive linear group is contractible, so the
two formulations agree.

Ghys's question in Langevin's list from the 1992 Rio meeting
\cite[Problem~F.1.1]{Langevin} illustrates what an Euler number
can detect without a framing. Monod and Nariman proved
unboundedness of the universal Euler class for flat $S^3$-bundles
\cite[Theorem~1.8]{MN}. In \cite[\S4]{FixedBase} we constructed
flat topological $S^3$-bundles with unbounded Euler numbers over
a single closed oriented four-manifold. In the present smooth
problem the normal bundle already has a frame. The Euler class
used below lives on the base of a frame bundle and enters a
transfer calculation.

\subsection*{The map and its restriction to the frame fibre}

Let $\Gamma_q^+$ be the groupoid of germs of orientation-preserving
smooth local diffeomorphisms of $\RR^q$ with the germ topology.
Throughout, $B$ on topological groupoids denotes fat realization
of the nerve, using only face identifications. Put $L_q=\GL_q^+(\RR)$ with its Lie topology and
\[
 \cF_q=\hofib(B\Gamma_q^+\xrightarrow{\nu}BL_q),
\]
where $\nu$ classifies the normal bundle. A framing determines the
orientation, so this is also the framed space obtained using all germs.
For any subgroup $G$ of the isotropy at $0$, taken discrete, define
\[
 X(G)=\hofib(BG\xrightarrow{BD_0}BL_q),\qquad
 j_G:X(G)\longrightarrow\cF_q .
\]
Here $j_G$ comes from the inclusion of germs. We work with CW models.

Question~9.3 asks if $j_G$ is null for the full isotropy group.
Using positive germs gives the same question. Indeed the full
isotropy acts transitively on the two components of the frame
group, with positive isotropy stabilizing the positive component.
The homotopy quotient of the full frame group is therefore
equivalent to that of the positive component by positive isotropy.
A map into $X(G)$ classifies a framed structure with a distinguished
leaf given by the zero section and holonomy reduced to $G$.

The Hurder--Vogt question \cite[Problem~F.2.1]{Langevin},
\cite[Question~9.2]{List} is the restriction to the frame fibre,
or equivalently $G=\{1\}$. A connectivity criterion for this
restriction appears in \cite{Orbit}. In particular, the smooth
Haefliger--Thurston connectivity bound in a given codimension
would settle the frame question there. See \cite{Shin} for a
proposed proof of that bound and \cite{Proj,Rotation} for
geometric constructions. In codimension two the frame fibre is a
circle and its map is null by simple connectivity. Even the
Haefliger--Thurston bound would give only $4$-connectivity here.
The full source also records holonomy, and it can carry a
nonzero degree-six diagonal even for linear holonomy
(Proposition~\ref{prop:oneprime}).
We know of no general answer to the framed one-leaf question
in any smooth codimension $q\ge2$.

We prove integral nullity for certain arithmetic restrictions
on holonomy in codimension two. Under more general trace
conditions we reach the seventh Postnikov stage. Removing the
holonomy restrictions and controlling all higher stages remain
open. For related work on secondary
classes of transversely homogeneous foliations and integration
over sphere bundles see \'Alvarez L\'opez--Nozawa \cite{AN}.

From now on $q=2$. We give two integral results on the
whole source. Both concern arbitrary subgroups of the
indicated groups of germs.

\paragraph{Several places (Theorem~\ref{th:several}).}
Take the real embedding of either cubic field of discriminant
$-31$ or $-23$. Let $A$ be its ring of integers with a fixed
set of finite places inverted. Suppose that, in one positive
basis, each derivative divided by the positive square root
of its determinant belongs to $\SL_2(A)$. Then $j_G$ is
null-homotopic for any set of at most three such places.
If only the projective derivatives have representatives in
$\GL_2(A)$, the same conclusion holds for at most two
places, both away from two. In particular the first assertion
permits denominators at the prime above two. Neither assertion
requires a congruence on the residue cardinalities.

\paragraph{An integral family (Theorem~\ref{th:integral}).}
Let $F\subset\RR$ be a cubic field with one complex place.
For any prime ideal $\mathfrak l$ of $F$ satisfying
$N\mathfrak l\equiv1\pmod{1440}$ Tsuboi's
conclusion holds for the group of all positive germs at zero
whose derivatives, up to scalar, belong to
$\GL_2(\cO_{F,\{\mathfrak l\}})$. The
ring here allows denominators only at $\mathfrak l$.
Infinitely many prime ideals work in every such field.
For any prime ideal, regardless of its norm, the full
conclusion holds after localization at any $p\ge7$
(Corollary~\ref{cor:order}).
There is no bound on the higher jets. For the real root $t$
of $t^3+t=1$ an explicit choice is
\[
               D=\QQ(t),\qquad
               \mathfrak l=(8641,t-6540).
\]
In this example the linear group has a nonzero degree-six
diagonal (Proposition~\ref{prop:oneprime}), so this requires a vanishing argument in the target.
For $D$ the one-place calculation already reduces the modulus to
$32$ (Corollary~\ref{cor:tight}), allowing for example
$\mathfrak l=(353,t-99)$. The result does not require passage
to a finite cover.

\paragraph{The projective trace condition.}
For a positive-determinant real matrix $A$ write
\[
 u(A)=\frac{(\tr A)^2}{\det A},\qquad
 K(G)=\QQ\big(u(D_0g):g\in G\big)\subset\RR .
\]
This is the trace field of the adjoint action, since the trace on
traceless matrices is $u(A)-1$. The condition involves all group
elements. Scalar multiples of the derivatives and a common change
of basis leave it unchanged. Write $P_m$ for Postnikov truncation
through degree $m$. We localize the target only.

For instance, a conjugate of a determinant-one matrix with
rational entries has rational projective trace even when its
off-diagonal entries are transcendental. No restriction is imposed
on higher derivatives of the germs.

\begin{theorem}\label{th:main}
Let $D=\QQ(t)$, where $t$ is the real root of $t^3+t=1$.
If $K(G)\subset D$, then the composite
\begin{equation}\label{eq:claim}
 X(G)\xrightarrow{j_G}\cF_2\longrightarrow(P_7\cF_2)_{(p)}
\end{equation}
is null-homotopic for every odd prime $p$. It is also null
with target $(P_7\cF_2)[1/2]$, localized away from two.
If every element of $K(G)$ is totally real algebraic,
then $X(G)\xrightarrow{j_G}\cF_2\to P_7\cF_2$ is null-homotopic integrally.
There is no finite generation assumption on $G$ or finite
dimensionality assumption on $X(G)$.
\end{theorem}

Corollary~\ref{cor:other} proves the same result for the real
cubic field of discriminant $-23$. It also gives the analogues
of the full-target results for $D$ below.

For example, the first assertion applies to the full inverse image,
under differentiation and projectivization, of the positive projective
linear group over $D$. On a CW base of dimension at most seven,
pulling back along any map from that base gives a null-homotopy
in $(\cF_2)_{(p)}$ itself, or in $\cF_2$ in the totally real case,
since the fibre of the seventh truncation is $7$-connected.

\begin{theorem}\label{th:uniform}
For each number field $F\subset\RR$ there is a positive integer
$N_F$ with the following property. Whenever $K(G)\subset F$,
the map $X(G)\to P_7\cF_2$ has a lift to the seventh stage
of the $4$-connected cover of $\cF_2$ whose order divides $N_F$.
In particular \eqref{eq:claim} is null simultaneously for
all such $G$ at each prime not dividing $N_F$, including
two or three when applicable.
\end{theorem}

\subsection*{A criterion for one complex place}

Let $F\subset\RR$ have $r\ge1$ real places and one pair of complex
places. Fix one of the complex embeddings. Let $B_F$ be the
absolute value on a generator of $K_3(F)/\tor$ of the stable
volume homomorphism normalized on $\SL_2(\CC)$ by the hyperbolic
volume form of curvature $-1$. Section~\ref{sec:cusp} specifies this
normalization and proves $B_F>0$. Put
\begin{equation}\label{eq:b}
 b_F=\frac{|\operatorname{disc}F|^{3/2}\zeta_F(2)}
 {(4\pi^2)^{r+1}},\qquad c_F=b_F/B_F .
\end{equation}
We use the valuation $v_p(p)=1$.

\begin{theorem}\label{th:criterion}
Suppose $K(G)\subset F$, $p\ge5$ and
$\QQ(\zeta_p+\zeta_p^{-1})\not\subset F$ for a primitive $p$th
root of unity $\zeta_p$. Then $c_F$ is a nonzero element of
$\ZZ_{(p)}$. If $p\ge7$ and $v_p(c_F)=0$, the map
\eqref{eq:claim} is null-homotopic. More precisely it admits
a lift to the seventh stage of the $4$-connected cover of
$(\cF_2)_{(p)}$ whose order divides
\[
                         p^{v_p(15c_F)} .
\]
In particular, for fixed $F$ the null-homotopy holds at all but
finitely many primes.
\end{theorem}

The group law in Theorems~\ref{th:uniform} and~\ref{th:criterion} is on maps into the indicated
cover after truncation. It is the stable group law given by
Freudenthal in Section~\ref{sec:diagonal}. The order bounds concern
the lifts constructed below and require no uniqueness. The
proof of Theorem~\ref{th:uniform} does not compute $N_F$.
We use only the classical $3$-connectivity
of $\cF_2$ \cite[Theorem~3.3]{Hurder}. In particular the assertion
does not require the smooth Haefliger--Thurston conjecture.
For $F=D$ the volume computation also gives $v_5(c_D)=0$.
This gives an order bound of five on the lift by this method.
We remove the bound using a second argument that also treats three.

\subsection*{Outline}

Three steps yield the large-prime result for the cubic field. A product
homotopy for framed circle actions lets us express the lifted map
through a degree-six diagonal. The seventh stage presents a subtlety
on an infinite source. We lift the diagonal to a free lattice before
testing the map on homology. Next we compare the block and symmetric
square actions on the sphere. They give the same framed evaluation
and differ by a factor of sixteen on certain transfers. For $p\ge7$ the
split arithmetic quotient produces a multiple of the lattice
generator. We prove that this multiple is a unit for $D$
by constructing a presentation for the rank-three Steinberg
module and using the rank filtration of algebraic $K$-theory.
The geometry of a three-dimensional lattice controls the
necessary relations. This proves the index calculation
at every prime $p\ge5$ at once, with no special-value
conjecture or numerical estimate of a regulator.
Section~\ref{sec:special} compares the result with
special-value formulas for other cubic fields.

In Section~\ref{sec:full} we obtain a result without Postnikov
truncation. For instance, if all determinant-normalized derivatives
belong to $\SL_2(\cO_{D,S})$ for at most three fixed finite
places $S$ of $D$, we get nullity in $(\cF_2)_{(p)}$ itself at
the primes in the first assertion of Theorem~\ref{th:main}. The argument also
treats totally real fields integrally. It uses a descent of the
degree-eight term to the projective group and restriction to
rotation subgroups.

Section~\ref{sec:finite} treats finitely generated derivative
images with no trace restriction. After a finite cover we obtain
integral nullity through degree seven, and in the full target
under a virtual dimension bound. This uses a simultaneous
congruence construction for the stable third homology. On closed
eight-manifolds the remaining term can be killed by controlling
the degree of a second cover.

Section~\ref{sec:nine} extends the cubic full-target
result to four finite places without passing to a cover. A
second lift and a relative calculation on a product of trees
control the ninth stage. In the general form of the argument,
Hecke correspondences implement the required orientation
changes even at nonprincipal primes.

Sections~\ref{sec:five} and~\ref{sec:integral} give the
low-dimensional and integral results. For one inverted place
of norm $Q$ the two cusp degrees $1,Q$ force a factor $Q-1$
in the relevant diagonal, up to a uniform denominator.
We show integrally that the image of an absolute split
transfer under the stable lift is killed by $15$. At two this uses a spin lift and a stable
representative of a circle transfer.
Combining these facts proves the integral assertion above.
This part of the proof uses Sections~\ref{sec:frames}--\ref{sec:cusp}
and the dimension and boundary arguments of
Sections~\ref{sec:full} and~\ref{sec:nine}. It is independent
of the rank filtration and the calculations with fixed tori.

Sections~\ref{sec:tori} and~\ref{sec:divide} complete the
small-prime proofs. An order-$p$ group acts on a compact
arithmetic manifold with tori as fixed components. Their
contributions to a top pairing have a common sign. By counting
the components we realize a full lattice in the Euler
cap product image. Passing up a tower of cyclic extensions
then realizes all rational multiples under the hypothesis of
Theorem~\ref{th:euler}. This also gives a general test in
terms of the second $K$-group of a ring of integers.

Sections~\ref{sec:bodd} and~\ref{sec:projective-two} treat the prime
two for the two specified cubic fields. They use an integral volume
calculation and the projective normalizer of a maximal quaternion order.
A lattice enlarged by a factor of two in degree six controls
the last operation in degree eight. This proves
Theorem~\ref{th:several}. The unrestricted question in
codimension two remains open.

\section{Framed evaluations}\label{sec:frames}

For a subgroup $\Lambda\subset\SL_n(\RR)$ given the discrete topology, set
\[
 Y_\Lambda=B\Lambda,\qquad
 X_\Lambda=E\Lambda\times_\Lambda\SL_n(\RR).
\]
The action on the frame matrix is by left multiplication.
For a field $L\subset\RR$ abbreviate these spaces in rank two by
$Y_L,X_L$, with $\Lambda=\SL_2(L)^\delta$. Write $Y_{3,L},X_{3,L}$
in rank three. The superscript $\delta$ indicates the discrete
topology. A change of structure group by positive rescaling identifies
the space of determinant-one frames, up to homotopy, with the space
of all positive frames.

For a real matrix $M$ of positive determinant let $p_M(u)=Mu/|Mu|$ on the sphere
of positive rays, oriented by the outward-normal-first convention.
In rank two let $f_\Lambda:X_\Lambda\to\cF_2$ be the evaluation at
zero of the linear germs with their tautological frame. Let
$\psi_\Lambda:X_\Lambda\to\cF_1$ evaluate the circle action at
$p_M(e_1)$ with frame $D_{e_1}p_M(e_2)$. The analogous evaluation
for the sphere in rank three is $\Phi:X_{3,L}\to\cF_2$. Any two
initial positive tangent frames with their marked points give
homotopic evaluations, by moving the initial framed point along
a path. Write $s$ for adjoining a trivial coordinate first, and
$\mu$ for the ordered transverse product.

\paragraph{Cocycle conventions.}
A framed cocycle consists of marked points $x_i$, positive frames
$P_i$ and transition germs $h_{ji}$ satisfying
$x_j=h_{ji}(x_i)$, $P_j=D_{x_i}h_{ji}P_i$ and the cocycle rule.
Such data give maps to $\cF_q$ \cite{Haef}. One model is the groupoid
of pairs $(x,P)$ with arrows the germs sending the framed source
to the framed target. Its nerve projects to the germ nerve with
fibre $L_q$, by remembering the initial frame. Each face square
for the projection is a pullback with vertical fibrations, since a
change of initial frame is an invertible derivative. Comparing with
the translation groupoid of $L_q$ on itself gives the homotopy-fibre
description by the realization criterion \cite[Theorem~2.12]{ERW}.
The translation groupoid has contractible classifying space.
Order the index set of a locally finite
numerable cover. At each point use the indices with positive
partition weights in this order and the weights as barycentric
coordinates on the nerve. This construction is continuous by
local finiteness and the face identifications, with closed
supports subordinate to the cover. Changes of charts give
concordant cocycles by using the two families together with
interpolated weights. More explicitly, include the cross-transitions
given by the changes of charts, order the second family after the
first and multiply the two sets of weights by $1-t$ and $t$.
At any point all indices whose closed supports contain it give
a single simplex on a neighbourhood, possibly with zero weights.
Dropping such indices gives the prescribed faces, including the
change of initial frame when dropping the first index.
The same argument works over an interval. For the evaluation
maps the local charts come from the pulled-back numerable
principal bundle and its tautological frame. This gives precisely
the classifying map of the framed cocycle by naturality.
These descriptions also work in oriented charts on a manifold.
In particular a fixed local diffeomorphism with a moving source
point gives a continuous family of germs in the germ topology.
We will keep this distinction in the deformations below.

\subsection{Removing nonlinear terms}

For $A\in L_2$ put $\widehat A=(\det A)^{-1/2}A$. Set
$\Lambda=\{\widehat{D_0g}:g\in G\}$. The normalized derivative and
the same normalization on frames induce $d:X(G)\to X_\Lambda$.

\begin{lemma}\label{lem:collar}
There are homotopies
\[
                  j_G\simeq s\psi_\Lambda d,\qquad
                  f_\Lambda\simeq s\psi_\Lambda .
\]
\end{lemma}
\begin{proof}
We use a flat change of radial variable, as in smooth gluing
constructions \cite{Parkhe} and Tsuboi's graph construction
\cite[\S\S2--3]{Tsuboi}. Put $h(z)=\exp(-\exp(1/z))$ for small
$z>0$. For a fixed representative $g$ with $g(0)=0$ write
\[
 g(\rho u)=\rho b_g(u,\rho),\qquad
 b_g(u,\rho)=\int_0^1 D_{a\rho u}g\,u\,da .
\]
Then $b_g(u,0)=Au$ with $A=D_0g$, and $c=|b_g|$ is positive near
the boundary. In coordinates $(z,u)$ with $\rho=h(z)$ the new
radius and angle are
\begin{equation}\label{eq:flat}
 z'=\frac{z}{1+z\log(1-e^{-1/z}\log c(u,h(z)))},\qquad
 u'=b_g(u,h(z))/c(u,h(z)).
\end{equation}
Both $e^{-1/z}$ and $h(z)$ extend smoothly by zero with zero jets.
Thus the fixed diffeomorphism extends smoothly across $z=0$ by
$(z,p_A(u))$ on $z\le0$. Inversion and composition are preserved
as germs. The extension on the positive side is a conjugacy there.

Here are details ensuring a homotopy on the entire source. Work on
a CW model of $X(G)$ with local transitions $g_{ji}$ and frames
$M_j=D_0g_{ji}M_i$. Take a locally finite trivializing cover with
a subordinate partition of unity $(w_i)$ whose closed supports
lie in the respective charts. Work near the closed supports,
keeping the original charts for this purpose.
Choose one representative for each germ at zero. Locally
only finitely many supports occur, and the transitions are locally
constant as germs. Form the local maps
\[
 B_i(x,v)=\sum_l w_l(x) M_l(x)^{-1}g_{li}(v).
\]
They satisfy $B_j(x,g_{ji}(v))=B_i(x,v)$ near zero and
$D_0 B_i=M_i^{-1}$. By the inverse function theorem with continuous
parameters (locally only finitely many weights and matrix entries), the local inverses $E_i(x,\cdot)$ depend
continuously on $x$ with all derivatives on smaller balls. At each
base point one can choose a common positive radius valid on a
neighbourhood for all participating charts, compositions, inverses
and collars. Indeed, after shrinking, only supports containing that
point need be considered. All these charts and their pairwise
transitions are defined on a common neighbourhood there. Hence
the data for each face of the nerve extend over a neighbourhood
of the intersection of its closed supports. Choose a continuous
positive minorant $\eps(x)$ by averaging half of the local bounds
with a second locally finite partition of unity. Each active
bound at $x$ works for \emph{all} supports meeting $x$, so their
weighted average is admissible as well. In particular
$E_j(x,y)=g_{ji}(E_i(x,y))$ for all participating indices when
$|y|\le\eps(x)$, by the identity for $B_i$ and uniqueness of inverses.

Move the point to $v_i=E_i(x,r e_1)$, retaining the compatible frame
$P_i=D E_i(x,r e_1)$, as $r$ runs from zero to $\eps(x)$. Here and
below a varying interval is parametrized by $r/\eps(x)$. At its
positive end use the fixed polar change of charts. With $C(v)=(z,u)$
as above, rescale the columns to obtain
\[
 D_{v_i}C\,P_i\,
     \operatorname{diag}\big(r\log(1/r)(\log\log(1/r))^2,r\big).
\]
Choose $\eps$ so that $r,|v_i|<e^{-e}$ along the positive path
and interpolate to this positive rescaling. Now decrease $r$ to zero, using the same formula.
Since $v_i=rM_i e_1+O(r^2)$ and $P_i=M_i+O(r)$ locally uniformly,
the limiting frame is $(1,D_{e_1}p_{M_i}(e_2))$ in the radial and
angular factors. To check the limit write
$L(r)=\log(1/r)(\log\log(1/r))^2$ and $\rho=|v_i|$. Then
$dz/d\rho=1/(\rho L(\rho))$, $\rho/r\to |M_i e_1|$ and
$L(r)/L(\rho)\to1$. The leading radial entry tends to one.
The radial component of the second column is $O(1/L(\rho))$.
Since the component of $P_i e_1$ perpendicular to $v_i$ is
$O(r)$, the angular part of the first column is $O(rL(r))$.
Both errors go to zero locally uniformly. The remaining entry
is the perpendicular projection of $P_i e_2$ multiplied by
$r/\rho$, which gives the claimed angular derivative. The marked point tends to $(0,p_{M_i}(e_1))$.
Move to a fixed negative $z$ with the same frame. At this last
point the germ itself is a product. At $z=0$ we used the germ of
the extension \eqref{eq:flat}, including its positive side.
The projective point and frame are unchanged by normalization.
This proves the first assertion, and using linear germs gives
the second.
Throughout the construction $E_i$ is used only to prescribe
points and frames. All transitions are germs of the fixed
representatives or of their fixed extensions.
\end{proof}

The conclusion does not itself imply nullity. The circle
evaluation need not give a one-leaf structure in codimension
one. In particular the smooth space $\cF_1$ has a surjective
Godbillon--Vey map on $\pi_3$ \cite[Theorem~6.2]{Hurder}.

\subsection{The product and the two representations}

Suppress $L$ in the notation, put $X=X_L$ and
$m=\mu(\psi\times\psi):X\times X\to\cF_2$, and denote the axes
and diagonal by $i_1,i_2$ and $\Delta$. The representations
\[
 \rho_0(g)=\operatorname{diag}(g,1),\qquad
 \rho_2(g)=\Sym^2(g)
\]
induce maps $A_i:X\to X_{3,L}$ by acting both on the discrete
group and on real frames.

\begin{lemma}\label{lem:product}
There are framed homotopies
\[
        m i_1\simeq m i_2\simeq m\Delta\simeq f_L
                       \simeq\Phi A_0\simeq\Phi A_2 .
\]
\end{lemma}
\begin{proof}
The axes stabilize the circle action. Interchanging the position
of the trivial line is allowed because the chart change $(x,z)\mapsto(-z,x)$
and a constant right rotation of the frames joined to the identity
give the desired order. On the diagonal, move the second reference
point from $e_1$ to $e_2$ along a positive quarter circle, carrying
its positive tangent. In chart $i$ apply $p_{M_i}$ to the reference
points and transport the tangents by its derivative. At the endpoint
the two points have angular separation in $(0,\pi)$. This open set
of pairs is invariant under the action, which commutes with the
antipodal involution.

Use coordinates $(x,z)$ for the ordered pair of angles
$(x,x+H(z))$, where $H$ agrees with $h$ for small positive
arguments and extends to an increasing diffeomorphism
$(0,\infty)\to(0,\pi)$ with positive derivative. Such an extension
is obtained by extending the derivative with a positive integrable
tail and adjusting its integral with a bump. For an increasing lift
$U$ of the angle action the separation changes from $r$ to
\[
        U(x+r)-U(x)=r\int_0^1 U'(x+ar)\,da .
\]
The fixed action in the new coordinates therefore extends by
$(U(x),z)$ at $z\le0$, by the radial calculation in
\eqref{eq:flat}. Return the second reference angle from $\pi/2$ to
zero, using the inverse of $H$ on the transported separation.
The marked points in these coordinates extend to $(x,0)$.

For the frames in this return path take local candidates
$Q_i=\operatorname{diag}(T_i,1)$, with $T_i=D_{e_1}p_{M_i}(e_2)$
in angular coordinates. Average the transported candidates
$\sum_l w_l D\widehat g_{il}Q_l$ at the moving points, where
$\widehat g_{il}$ denotes the fixed extended transition.
These frames are compatible by the chain rule. The extended
coordinate changes have a first component independent of $z$
and positive diagonal derivatives. Their differentials and
the averages are therefore lower triangular with positive
diagonal. At the start the pulled-back product frame is
also lower triangular with positive diagonal, so one can first
interpolate to the average. At the boundary the candidates already
agree. Move the point to negative $z$ and use the axis argument.
This proves $m\Delta\simeq s\psi\simeq f_L$.

For $\rho_0$ evaluate at the north pole framed by $(e_1,e_2)$.
The chart $v\mapsto(v_1/v_3,v_2/v_3)$ gives exactly the framed
linear action. For $\rho_2$ use the basis
$(a,b,c)=(e_1^2,e_1e_2,e_2^2)$ of symmetric tensors and the
equivariant map
\[
 S^1\times S^1\longrightarrow S^2,\qquad
 (u,v)\longmapsto uv/|uv|.
\]
It is an oriented local diffeomorphism at $(e_2,e_1)$ since the
radial vector and tangent columns, up to positive factors and radial
components, are $(b,-a,c)$. Equivariance gives the same chart
comparison at all transported pairs. Taking the image tangent
frame identifies $\Phi A_2$ with the product evaluation at these
distinct reference points. Move them to the diagonal in the
product of circles, where the frames stay nonsingular. No local
inverse of the tensor map on the diagonal is used.
\end{proof}

\section{The diagonal in degree six}\label{sec:diagonal}

Put $k=\RR\cap\overline\QQ$. When localizing we use $R=\ZZ_{(p)}$ for $p\ge5$.
Write $X=X_k$, $Y=Y_k$ and $f=f_k$. Use integral homology unless
coefficients are specified. The projection $\pi:X\to Y$ is
homotopy equivalent over $Y$ to the oriented circle bundle of
the standard flat plane, with Euler class $e$. The space $X$
is aspherical by this bundle description. We will use its
homology, without assuming that $X$ is simply connected. Its homological
Gysin map raising degree by one is denoted by $T_0$.

\subsection{The first homology groups of the source}
For a field or a commutative local ring $A$ we use
$H_3(\SL(A);R)=K_3(A)\otimes R$ in the stable rank.
Indeed the elementary group is the stable special linear group,
and the kernel of the surjective Hurewicz map is the image of
multiplication by $[-1]$ on $K_2(A)$
\cite[IV, Corollary~1.20]{Weibel}. For a number field $L$,
$K_3(L)$ is finitely generated of rank $r_2(L)$, the number of
pairs of complex places, by localization and Borel's theorem
\cite[IV, Theorems~1.18 and~6.9 and V, Theorem~6.8]{Weibel}. Also
$K_3^M(L)$ is killed by two by Bass--Tate
\cite[III, Examples~7.2(d)]{Weibel}. Thus $K_3$ and its
indecomposable quotient agree over $R$ for these fields and
their filtered unions.

\begin{lemma}\label{lem:low}
We have $H_1(X)=H_2(X)=0$ and $H_4(X;\QQ)=H_4(Y;\QQ)=0$.
The group $V=H_3(X)$ is a $\QQ$-vector space fitting into
\begin{equation}\label{eq:gysin}
 0\longrightarrow \ZZ v_0\longrightarrow V
    \xrightarrow{\pi_*}K_3^{\mathrm{ind}}(k)\longrightarrow 0 ,
\end{equation}
where $v_0=T_0 z_0$ with $\langle e,z_0\rangle=1$ and the
identification on the right uses the natural map to indecomposable $K_3$.
\end{lemma}
\begin{proof}
The group $\SL_2(k)$ is perfect.
Hutchinson and Tao identify its second integral homology with
$K_2^{MW}(k)$ \cite[Theorems~2.2 and 3.10]{HTMW}.
For a number field $L$ the tame kernel $K_2(\cO_L)$ is finite
by finite generation and the rank theorem. The terms from
residue fields in the localization sequence are torsion
\cite[IV, Theorems~1.18 and~6.9 and V, Theorem~6.8]{Weibel}.
Thus $K_2(\overline\QQ)$ is a filtered colimit of torsion groups. It has no elements of prime
order by the Merkurjev--Suslin sequence \cite[Theorem~3.1]{FM},
so it vanishes.
Transfer from $k(i)=\overline\QQ$ gives $2K_2(k)=0$.
By Matsumoto's theorem positive entries in symbols can be
removed since they are squares. The remaining symbol
$\{-1,-1\}$ is detected by the sign pairing, which respects
the Steinberg relation. Thus $K_2(k)=\ZZ/2$.
Its reduction to $I^2/I^3$ in the Milnor--Witt pullback
square is an isomorphism since the corresponding Pfister form has
signature four. Since $W(k)=\ZZ$ by signature, this gives
$H_2(Y)=I^2(k)=4\ZZ\cong\ZZ$.

The Euler class is primitive. For example take a hyperbolic
regular octagon of angle $\pi/4$ with opposite sides identified.
To see that the genus-two holonomy is algebraic, note that the hyperbolic
cosine of the circumradius is $\cot^2(\pi/8)$, so the vertices
in the disk and the side-pairing matrices can be chosen
algebraic. The Cayley transform has algebraic coefficients
and gives projective matrices over $k$ in the upper half-plane.
The projective boundary circle bundle is the unit
tangent bundle by the endpoint map. Its Euler number has absolute value two.
The obstruction to lifting the holonomy through the double
cover $\SL_2\to\PSL_2$ is this Euler number modulo two, as
seen by restriction to the maximal compact circles. The lift
has entries in $k$, and its standard plane has Euler number
of absolute value one. Choose the surface orientation to
obtain $z_0$.
Thus $e\cap-:H_2(Y)\to\ZZ$ is an isomorphism.
The real class of $e^2=p_1$ vanishes by flatness. Hence the
cap product $H_4(Y)\to H_2(Y)$ vanishes, by pairing again
with $e$. The circle Gysin sequence gives the lower vanishings
and \eqref{eq:gysin}, using the isomorphism of Cuit\'un Coronado
\cite[Theorem~6.1]{CC} for $H_3(Y)$.

We stress the integral input, including the prime two. The field
$k$ is real closed and in particular real quadratically closed.
In \cite[Corollary~4.7 and \S5.3]{CC} the refined Bloch group
reduces to the ordinary Bloch group and the map from $H_3(Y)$
to the latter has kernel of order at most four. The natural
surjection onto $K_3^{\mathrm{ind}}(k)$
\cite[Lemma~5.1]{HT3} commutes with these Bloch group maps.
On the $K_3^{\mathrm{ind}}$ side Suslin's kernel has order four
since $\mu(k)=\{\pm1\}$. Thus the map on kernels and then the
surjection itself are isomorphisms, as in \cite[Theorem~6.1]{CC}.
See also Sah \cite[\S3]{Sah} for the real case.

For any prime $\ell$ let $B=K_3^{\mathrm{ind}}(k)$. The same
Merkurjev--Suslin sequence gives
\[
 B[\ell]\cong H^0(k,\mu_\ell^{\otimes2})=\FF_\ell,\qquad
 0\to B/\ell B\to H^1(k,\mu_\ell^{\otimes2})
       \to K_2(k)[\ell]\to 0 .
\]
The last map on the right is bijective. Indeed the absolute
Galois group is $C_2$, acting trivially on the second twist,
so both groups have order two when $\ell=2$ and are zero
otherwise. Thus $B/\ell B=0$ and $H_3(Y;\FF_\ell)=0$.
The class $e$ restricts to a generator in degree two on the
cyclic group of order $\ell$ acting by rotations. Its square
modulo $\ell$ is nonzero, so $e\cap-:H_4(Y;\FF_\ell)\to
H_2(Y;\FF_\ell)$ is onto. The mod-$\ell$ Gysin sequence gives
$V/\ell V=0$. The connecting map from $B[\ell]$ to
$\ZZ/\ell$ in \eqref{eq:gysin} is therefore onto, hence bijective.
It follows that $V[\ell]=0$. This proves unique divisibility
at every prime.

For the remaining vanishing, let $L\subset k$ be a number field.
Borel--Yang \cite[Theorem~2.1 and \S4.1]{BY} identifies
$H^*(Y_L;\RR)$ with the continuous cohomology of the product
of the archimedean groups. This uses the all-degree comparison
for rational points. The algebraic group $\SL_2$ is simply
connected, absolutely almost simple and has positive $L$-rank.
One takes the limit over sets of places in that theorem,
so there is no homological stability range in the matrix size.
The compact duals are $S^2$ at real
places and $S^3$ at complex places. Consequently the ring is
\[
 \RR[e_1,\ldots,e_r]/(e_1^2,\ldots,e_r^2)
       \otimes\bigwedge(\nu_1,\ldots,\nu_s),
 \qquad |e_i|=2,\quad |\nu_j|=3.
\]
Here $e_1$ is the Euler class for the given embedding, the other
$e_i$ come from the remaining real places and the $\nu_j$ are
volume classes. Multiplication by $e_1$ is injective in degree
three, so $H^4(X_L;\RR)$ is spanned by the products $e_i e_j$
with $1<i<j$. To see that fields with at most two real places
are cofinal, choose by weak approximation an element positive
at the given real place and negative at all the others. Adjoin
its positive square root. Any real places that remain in the
extension lie over the given one.
For these fields the displayed span is zero. Homology commutes
with the filtered union, using the bar models for the framed
spaces. This proves $H_4(X;\QQ)=0$. The integral
Gysin sequence above gives a surjection $H_4(X)\to H_4(Y)$
since $e\cap H_4(Y)=0$, proving the last assertion for $Y$.
\end{proof}

\subsection{Lifting the product}

Write $\tau_{\le n}$ for spectral Postnikov truncation and
$HA$ for the Eilenberg--MacLane spectrum of an abelian group.
Suspension spectra of based spaces are reduced. Put
\[
 M_4=\pi_4\cF_2,\qquad
 E=\hofib\big(\cF_2\xrightarrow{\chi}K(M_4,4)\big),\qquad
 W=\tau_{\le7}\st E ,
\]
where $\chi$ induces the identity on $\pi_4$. Thus $E$ is
$4$-connected and $P_7 E\simeq\Omega^\infty W$ by Freudenthal.

\begin{lemma}\label{lem:stable}
The map $f:X\to\cF_2$ admits a lift to $E$ whose seventh
truncation has stable adjoint
\begin{equation}\label{eq:factor}
 \st X \xrightarrow{\,q\,} \Sigma^6 H(V\otimes_{\QQ}V)
                   \xrightarrow{\,\alpha\,}W .
\end{equation}
Here $q$ is determined by the $(3,3)$ component of the homology
diagonal. At $p\ge5$ we have a natural isomorphism
$\pi_6 W\otimes R\cong H_6(\cF_2;R)$, under which the effect of
\eqref{eq:factor} on degree six is $f_*$.
\end{lemma}
\begin{proof}
Since $\widetilde H_i(X)=0$ for $i<3$, restriction to the axes
identifies $H^4(X\times X;M_4)$ with two copies of $H^4(X;M_4)$.
By Lemma~\ref{lem:product},
$f^*\chi=\Delta^*m^*\chi=2f^*\chi$. Thus $m^*\chi=0$.
Choose a lift $\widetilde m$ of $m$ to $E$. Fix a homotopy from
$m i_1$ to $m\Delta$. Transporting the first restriction of the
lift along this homotopy and comparing with the diagonal restriction
gives a difference in $H^3(X;M_4)$, since lifts are null-homotopies
of the composite with $\chi$. Acting on $\widetilde m$ by the
pullback of the correcting class from the second factor leaves
the first restriction unchanged and gives
$\widetilde m\Delta\simeq\widetilde m i_1$. We use based models:
the spaces of values and the fibre $K(M_4,3)$ are simply connected.

In the stable splitting of the product, the difference of
$\widetilde m$ and the sum of its axis restrictions pulled back by
the two projections factors through $X\wedge X$. Restricting to the
diagonal shows that the second restriction, a lift of $f$ up to
homotopy, factors stably through the reduced diagonal
$X\to X\wedge X$, with a minus sign on the subsequent map.

Put $U=\st(X\wedge X)$ and $V_2=V\otimes_{\QQ}V$.
By K\"unneth,
\[
 H_i(U)=0\quad(i<6),\qquad H_6(U)=V_2,\qquad H_7(U)=0.
\]
Indeed $H_4(X)$ is torsion and $V$ is rational. As $U$ is
connective, the stable Hurewicz theorem gives
$\pi_i U=0$ for $i<6$ and $\pi_6 U=V_2$.
If $I$ is the fibre of the unit $\mathbb S\to H\ZZ$,
then $\pi_i I=0$ for $i<1$ and $\pi_1 I=\ZZ/2$.
Consequently $I\wedge U$ has no homotopy below degree seven
and its degree-seven group is $(\ZZ/2)\otimes V_2=0$,
by the bottom-degree tensor product formula for connective spectra.
Hence $\pi_7 U=0$ as well. Truncation gives
$\tau_{\le7} U\simeq\Sigma^6 H V_2$. This proves
\eqref{eq:factor}, since $V_2$ is injective as an abelian group and
hence the universal coefficient theorem identifies $q$ by
homology alone.

For the last assertion localize at $p\ge5$. The first three
positive stable stems are $\ZZ/2,\ZZ/2,\ZZ/24$. Thus in degrees
through seven the stable Hurewicz map is an isomorphism for
spectra with no homotopy below degree four. This applies to
$\st E$ and $\st K(M_4,4)$. By Freudenthal the stabilization
map on $K(M_4,4)$ is an isomorphism on $\pi_6$ and surjective
on $\pi_7$. Both corresponding stable groups are therefore zero. The corresponding
$R$-homology groups vanish. In the homology Serre spectral sequence
for $E\to\cF_2\to K(M_4,4)$ the mixed terms start in total degree
nine. There is no transgression into $H_6(E;R)$, and
\[
 \pi_6 W\otimes R\xrightarrow{\ \cong\ } H_6(E;R)
                          \xrightarrow{\ \cong\ } H_6(\cF_2;R).
\]
The identification respects the chosen lift of $f$.
\end{proof}

For $v,w\in V$ write $v\wedgealt w=v\otimes w-w\otimes v$
inside $V_2$. The diagonal is alternating by the degree-three sign.
The following observation applies even when the test space is
infinite.

\begin{lemma}\label{lem:lattice}
Let $a:T\to X$ be a map of connected CW spaces.
If $a_*H_3(T;\QQ)$ has dimension at most one, then
$T\to X\to P_7\cF_2$ is null integrally.
For $p\ge5$, suppose $a_*H_3(T;R)\subset L$ for a free
rank-two $R$-submodule $L\subset V$ with basis $v,w$.
If $N\alpha_*(v\wedgealt w)=0$ in $H_6(\cF_2;R)$, then
$N$ annihilates the corresponding lift of $fa$ to $(P_7 E)_{(p)}$.
\end{lemma}
\begin{proof}
Let $u\in H^3(X;V)$ induce the identity on $V$. The class of
$q$ is $u\smile u$ with tensor coefficients, using the corresponding
choice of cross product sign. Indeed both classes evaluate by
the same map on $H_6(X)$ and $V_2$ is injective.
On an arbitrary $T$, work with $a^*u\smile a^*u$ so no
K\"unneth splitting for $T$ has to be chosen.
In the first case $a^*u$ takes values in a rational line
and the square of a scalar class of degree three over $\QQ$
vanishes. This already kills the map to $\Sigma^6 HV_2$.

In the second case the two coordinates of $a_*$ lift, by the
universal coefficient theorem, to classes $x,y\in H^3(T;R)$.
Thus $a^*u=xv+yw$ by injectivity of $V$.
Graded commutativity gives $a^*(u\smile u)=(x\smile y)
(v\wedgealt w)$. This gives a lift of $qa$ to $\Sigma^6 HJ$
for $J=R(v\wedgealt w)$.

Maps $\Sigma^6 HJ\to W_{(p)}$ are detected on $\pi_6$.
Indeed the cofiber of the map from the degree-six localized
sphere associated to a basis of $J$ has no homotopy in
degrees $\le7$. Precomposition with that sphere is therefore
injective on maps to the $7$-truncated spectrum. Apply this to
the restriction of $N\alpha$ and use the stable adjunction.
This argument does not choose separate null-homotopies on
finite subcomplexes.
\end{proof}

\section{What the projective trace field controls}\label{sec:trace}

For the normalized derivative group $\Lambda$ the squared traces
$\tr(\gamma)^2$ lie in $K(G)$. We need a statement on the image
of homology over this field even when the representation does not
descend to it. Let $F\subset k$ be any subfield containing $K(G)$.

\begin{lemma}\label{lem:path}
Let $H$ be a discrete group and let $\rho_t:H\to\SL_2(\RR)$ be a
path of representations, smooth in $t$ on each element. The
evaluation for $\rho_0$ factors up to homotopy through the
evaluation for $\rho_1$. This holds also on restriction to
subgroups, with no finiteness assumption.
\end{lemma}
\begin{proof}
For an individual representation use the space of frames
$X_\rho=EH\times_H\SL_2(\RR)$ and the linear evaluation, which
factors through $X_{\rho(H)}$. Reparametrize the path to be
constant on end collars and extend it to the real line. On a CW
model of $X_{\rho_0}$ pull back the discrete principal bundle.
Its associated plane bundles for $\rho_t$ form a vector bundle on
the cylinder. The given frame at zero extends over this cylinder
by homotopy invariance. Normalize its determinant and take it
constant in the parameter near the ends. Write $M_i$ for the
local frame matrices.

By Lemma~\ref{lem:collar} we may use the suspended circle
evaluation at the ends. Work transversally on $\RR\times S^1$.
For each $g\in H$ use the single diffeomorphism
\[
              (t,u)\longmapsto(t,p_{\rho_t(g)}(u)).
\]
Use the marked point $(t,p_{M_i}(e_1))$ and angular tangent
$D_{e_1}p_{M_i}(e_2)$. To complete this to a frame, choose a
first vector projecting to $1$ in the parameter direction.
The allowed choices transform affinely. Transport the local
coordinate vectors into a common chart and average them with
a partition of unity, which gives compatible choices. On the
end collars they are the parameter vectors themselves.
This is a framed homotopy by the cocycle conventions of
Section~\ref{sec:frames}, since the transition diffeomorphisms
are fixed. At the final end the extended frame supplies the
map to $X_{\rho_1}$. The construction applies unchanged after
pullback to subgroups.
\end{proof}

\begin{lemma}\label{lem:trace}
If $\Lambda$ has a common invariant real line, $f_\Lambda$
is null integrally. Otherwise a positive conjugation puts $\Lambda$
in $\SL_2(k)$, and under such a conjugation one has the integral containment
\begin{equation}\label{eq:fourfold}
 4\,\im\big(H_3(Y_\Lambda)\to H_3(\SL(k))\big)
       \subset \im\big(H_3(\SL(F))\to H_3(\SL(k))\big).
\end{equation}
Consequently the stabilized image over $R$ lies in the image
from $K_3(F)\otimes R$.
\end{lemma}
\begin{proof}
Positive conjugation is a change of charts for the linear action,
transporting the frame by the conjugating matrix. A constant positive
rescaling corrects the determinant and is joined to the identity.
It therefore suffices to prove the assertions after this operation.

If there is a common real line, put it first. In this case even
the trace assumption is unnecessary. For upper triangular
matrices, first scale all upper-right entries to zero. Then on
the diagonal replace the first entry $a$ by
$\operatorname{sgn}(a)|a|^{1-t}$ and the other by its reciprocal.
These are paths of homomorphisms, joined with constant collars.
At the end the image is contained in $\{\pm I\}$, whose frame
space is homotopy equivalent to a circle. Its evaluation is null
by simple connectivity of $\cF_2$. Apply Lemma~\ref{lem:path}.

Suppose there is no common real line. If there is an invariant
complex line, it and its conjugate exhibit $\Lambda$ in a
conjugate of $\SO(2)$. In rotation coordinates the cosine is
half the trace, so all entries lie in $k$. Otherwise the action
is absolutely irreducible. By Burnside's matrix theorem choose
four elements spanning $M_2(\RR)$. Their trace pairing is
nonsingular. All traces of products belong to $k$, so the
$k$-span of the four elements contains $\Lambda$ and is an
algebra. It is dense in $M_2(\RR)$, so it contains an element
with distinct real eigenvalues. These lie in $k$ by the
characteristic equation. Its spectral projections also belong
to the algebra. In a real eigenbasis their products with the
algebra isolate the four matrix entries. For the off-diagonal
positions choose nonzero multiples of $E_{12},E_{21}$. The
product of their coefficients is a nonzero trace in $k$.
Rescale one eigenvector to make the first coefficient one.
All four matrix units then lie in the algebra. Its dimension
over $k$ is four, so it is now $M_2(k)$. In both cases
a further change by a $k$-rational reflection, if needed, makes
the conjugation positive.

Let $N=\langle\gamma^2:\gamma\in\Lambda\rangle$.
We use $\tr(N)\subset F$, a consequence of Vinberg's
invariant-algebra identity \cite[Theorem~1]{Vinberg}. Here is a
direct proof. Write $t_g=\tr(g)$, $b_g=t_g g=g^2+1$ and note that
\[
  2t_gt_ht_{gh}=t_g^2t_h^2+t_{gh}^2-t_{gh^{-1}}^2\in F .
\]
If $t_{gh}\ne0$, then $b_gb_h$ is an $F$-multiple of $b_{gh}$.
If $t_{gh}=0$ and $t_gt_h\ne0$, use $t_{gh^{-1}}=t_gt_h$ and
$b_gb_h=t_h^2b_g-b_gb_{h^{-1}}$. The other products are zero.
Thus the $F$-span of the $b_g$ is an algebra containing all
squares and their inverses, and all its traces belong to $F$.

If $N$ consists of scalars, the projective image has
exponent two and is abelian. A nonidentity involution fixes a
unique point in $\HH^2$, which must then be fixed by the whole
image. A group of rotations of exponent two has order at most
two, so $|\Lambda|$ divides four. Hence $4H_3(\Lambda)=0$ by
transfer, giving \eqref{eq:fourfold}.

Otherwise the
$k$-span of $N$ is either $M_2(k)$ or a two-dimensional commutative
semisimple algebra. Indeed a unique common complex eigenline
would be real by conjugation and $\Lambda$-invariant by normality.
With two common eigenlines the algebra is simultaneously diagonal
over $k(i)$ and contains a nonscalar element. With none, use
Burnside's theorem. In either case the trace pairing is nonsingular,
so a basis from $N$ gives an $F$-algebra $A$ on the same basis
containing $N$, by the trace-pairing argument again.

In the matrix case $\Lambda$ acts on $A$ by conjugation since
it normalizes $N$. After scalar extension this is the action
on $M_2(k)$, equivalent to $1\oplus\Sym^2$. It therefore has
determinant one. The effect on stable third homology is four
times the usual map, integrally, by the tensor calculation in
Lemma~\ref{lem:four} below.

In the commutative case let $\Lambda_0$ be the subgroup fixing
both eigenlines individually. It is abelian and has index at most
two. On the $F$-plane $A$ let $R_g$ for $g\in\Lambda_0$ be
multiplication by $g^2\in N$. In a common eigenbasis over $k(i)$
the weights are the squares of the two plane weights. If $\Lambda_0\ne\Lambda$,
fix one $w\in\Lambda$ interchanging the lines and put
$R_w(a)=\tr(a)1-a$, exchanging the two coordinates. Define
$R_{wg}=R_w R_g$ for $g\in\Lambda_0$. This extends the
representation since $w^2=-1\in\Lambda_0$, $R_{-1}=1$ and
$wgw^{-1}=g^{-1}$ for $g\in\Lambda_0$.

Write $\epsilon$ for the sign of the permutation of the two lines.
Then $R\oplus\epsilon$ is defined over $F$ and is equivalent
over $k(i)$ to $\Sym^2$ on $\Lambda$. This follows directly from the
weights if $\epsilon=1$. In the other case on the pure squares
$w$ acts by an antidiagonal matrix with entries $u^2,u^{-2}$
for some nonzero $u$. Rescaling the first pure square by $u^2$
makes this a swap. On the mixed term $w$ acts by $-1$.
The equivalence descends to $k$ because the intertwining
equations are linear over $k$ and the determinant is a nonzero
polynomial on their solution space, with $k$ infinite.
In particular the determinant of this representation is one.
The tensor calculation again proves \eqref{eq:fourfold}.
In both cases the stabilized conjugations may be made special
linear by a correction on a trivial line.
\end{proof}

If $K(G)$ is totally real algebraic, take $F$ to be the field
of all totally real algebraic numbers. Each finite subset lies
in a totally real number field, so $K_3(F)\otimes\QQ=0$.
Stabilization on $H_3(Y;\QQ)$ is injective by
Lemma~\ref{lem:low} and the stable $K_3$ comparison.
Thus Lemma~\ref{lem:trace} shows that the image from
$H_3(X_\Lambda;\QQ)$ in $V$ is contained in $\QQ v_0$.
By Lemmas~\ref{lem:lattice} and~\ref{lem:collar} this proves
the integral totally real assertion of Theorem~\ref{th:main}.

Now let $F$ be as in Theorem~\ref{th:criterion}. We have
$K_3(F)[p]=0$ by \cite[Theorem~3.1]{FM}, since
$H^0(F,\mu_p^{\otimes2})$ vanishes precisely when the
mod-$p$ cyclotomic character has image larger than $\{\pm1\}$.
Thus $K_3(F)\otimes R$ is free of rank one. Its image in
$K_3(k)\otimes R$ is isomorphic to it by rational injectivity,
which follows from transfer at every finite extension. Define
\begin{equation}\label{eq:LF}
 L_F=\pi_*^{-1}\big(\im(K_3(F)\otimes R\to K_3(k)\otimes R)\big)
             =Rv_0\oplus R\xi\subset V ,
\end{equation}
where $\xi$ is any lift of a free generator. Here and below
$\pi_*$ in \eqref{eq:gysin} is localized at $p$.
Lemma~\ref{lem:trace} puts the relevant image inside $L_F$.
We need only this containment. Replacing $\xi$ by another lift
does not affect $v_0\wedgealt\xi$.

\section{A transfer killed by fifteen}\label{sec:transfer}

We now use $R$-coefficients, $p\ge5$. All maps in this section
are induced by the representations over $k$.
Let $T_3:H_j(Y_{3,k};R)\to H_{j+3}(X_{3,k};R)$ be the Gysin
map for the rank-three frame bundle, with normalization specified
below. Its fibre retracts to $\SO(3)$, an $R$-homology 3-sphere.
Write $\rho_{i*}$ for the homology map on the base.

\begin{lemma}\label{lem:thom}
For $m_0=1$ and $m_2=2$ one has
\[
       (A_i)_*T_0 z=m_i^2\,T_3\rho_{i*}(e\cap z).
\]
\end{lemma}
\begin{proof}
Use the pair consisting of the mapping cylinder of a frame
projection and its domain. Over the universal base in rank two
take the relative Thom class $u_2$ mapping to $e$, and in rank
three take $u_3$ mapping to $p_1$. These are Thom generators
over $R$. Indeed in the universal bundle the total space is
contractible, so the fibre transgressions are isomorphisms
in these degrees. The class $p_1$ restricts to $e^2$ under
the standard inclusion of the rotation circle, so it is a
generator at odd primes. The homology transfer is the boundary
after the inverse of cap product with the relative generator,
identifying the cylinder with its base up to homotopy.
This specifies $T_3$, and fixes signs for $T_0$.

Under $\rho_i$ the rotation circle acts on a plane with weight
$m_i$ and fixes a line. Thus $\rho_i^*p_1=m_i^2 e^2$ and on
universal pairs the relative pullback is $m_i^2 e\,u_2$, by
injectivity upon forgetting the relative structure. Pull back
to the flat bundles. If a relative class $w$ satisfies
$u_2\cap w=z$, then the pushforward of $w$ caps with $u_3$ to
$m_i^2\rho_{i*}(e\cap z)$. Taking boundaries proves the formula.
\end{proof}

\begin{lemma}\label{lem:four}
On $H_3(Y;\ZZ)$ one has $\rho_{2*}=4\rho_{0*}$ in
$H_3(Y_{3,k};\ZZ)$. The stable calculation holds over
any infinite field of characteristic zero.
\end{lemma}
\begin{proof}
By Hutchinson--Tao \cite[Theorem~4.7]{HT3}, stabilization is
an isomorphism on $H_3(\SL_n)$ for every $n\ge3$ over
these fields. In particular one can compare the two images
in $\SL_5$ and detect equality already in $\SL_3$.
After adding
a trivial line, the symmetric square is the tensor square,
since the exterior square is trivial. The representation
$g\mapsto g\otimes g$ factors through the diagonal and the
homomorphism $(g,h)\mapsto g\otimes h$. In degree three the
diagonal is the sum of the axis maps by perfectness. Each
restriction is a direct sum of two standard representations,
which again contributes twice the stabilized block inclusion.
Any conjugating determinant is absorbed on a further trivial
line. This proves the equality before passing to rational
coefficients.
\end{proof}

\begin{proposition}\label{prop:15}
For every $z\in H_5(Y;R)$ one has $15f_*T_0z=0$ in
$H_6(\cF_2;R)$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:product}, followed by
Lemmas~\ref{lem:thom} and~\ref{lem:four}, to obtain
\[
 f_* T_0z
   =4\Phi_*T_3\rho_{2*}(e\cap z)
   =16\Phi_*T_3\rho_{0*}(e\cap z)
   =16f_* T_0z .
\]
\end{proof}

This is a statement on the image of a particular homology
transfer. To use it for a number field we must determine the
index of this image after taking the diagonal.

\subsection{A uniform bound for a fixed trace field}\label{sec:uniform}

Here we prove a finiteness result that also applies with
several complex places. First we record the rational comparison
needed in its proof.

\begin{lemma}\label{lem:rational}
The homomorphism $f_*:H_6(X;\QQ)\to H_6(\cF_2;\QQ)$ is zero.
\end{lemma}
\begin{proof}
Work over any number field $L\subset k$ and write $C=X_{3,L}$.
The degree-six real cohomology of $Y_{3,L}$ is spanned by
products of degree-three classes. Indeed by Borel--Yang
\cite[Theorem~2.1 and \S4.1]{BY} the compact dual factors are
$\SU(3)/\SO(3)$ and $\SU(3)$. The first is a real cohomology
five-sphere and the second has exterior generators of degrees
three and five.

On $\SL_3(\RR)$ the closed left invariant three-form
$\Omega=\tr((M^{-1}dM)^3)$ determines a class on $C$.
For clarity, in the action nerve each component in nerve
degree $a$ is a copy of $\SL_3(\RR)$ indexed by an $a$-tuple
of discrete group elements. In nerve degree zero integrate
$\Omega$ on smooth singular chains. Its two face pullbacks
agree by left invariance, so this is a cocycle in the total
complex. Smooth singular chains compare levelwise with ordinary
ones and the total complex computes the homology of the
realization by the skeletal filtration. The form restricts
to a volume form on the maximal compact $\SO(3)$, since
$\tr(U[V,W])$ is nonzero on a basis of infinitesimal rotations.
Leray--Hirsch now shows that $H^6(C;\RR)$ is spanned by
products of degree-three classes.

On the degree-three classes from the base $A_2^*=4A_0^*$ by
Lemma~\ref{lem:four}. On $\Omega$ the same formula holds by
the trace pairing. The invariant bilinear forms on
$\mathfrak{sl}_2$ are proportional, and the traces of the
squares of the images of $\operatorname{diag}(1,-1)$ are
$8$ and $2$, respectively. Hence $A_2^*=16A_0^*$ in degree
six, including all fibre contributions.
Since $\Phi A_2\simeq\Phi A_0\simeq f_L$, this proves the
vanishing on $X_L$. Pass to rational homology and the filtered
union.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:uniform}]
Use integral coefficients. Stabilization
$s_3:H_3(Y)\to H_3(\SL(k))$ is injective by
\cite[Proposition~6.4]{CC} and \cite[Theorem~4.7]{HT3}.
Its domain has at most four elements killed by four,
since multiplication by two carries them into the subgroup
of order two in the proof of Lemma~\ref{lem:low}.
Let $M_F$ be the inverse image under $4s_3$ of the image of
$H_3(\SL(F))$. This latter group is finitely generated, being
a quotient of $K_3(F)$. Hence $M_F$ is finitely generated.
So is its inverse image $L'_F$ in $V$ under \eqref{eq:gysin}.
It is free because $V$ is torsion-free.

Consider all derivative groups in Lemma~\ref{lem:trace} without
a common real line, after positive conjugation into $\SL_2(k)$.
Their $H_3(X_\Lambda)$ has image in $L'_F$. The integral
coordinate cup products, as in Lemma~\ref{lem:lattice},
therefore place all the images of $H_6(X_\Lambda)$ under $q_*$
in $L'_F\otimes L'_F\subset V_2$. Integral scalar cup squares here
are killed by two and hence evaluate to zero on integral cycles. Let $J_F$ be the sum of
these images. It is free of finite rank. The image of $J_F$
under $\pi_6\alpha$ in $\pi_6 W$ is torsion, by
Lemma~\ref{lem:rational} and the rational Hurewicz comparison
in Lemma~\ref{lem:stable}, using also the rational stable
Hurewicz isomorphism on $\st X$ in degree six.
Take its finite exponent $N_F$,
using $N_F=1$ for the zero group.

For each $\Lambda$, the map to $\Sigma^6 HV_2$ lifts to
$\Sigma^6 HJ_F$. In fact the map on sixth homology lifts
by definition, and the universal coefficient theorem supplies
a cohomology lift whose image is the original class by
injectivity of $V_2$. No uniqueness of the lift over $J_F$
is needed. Maps $\Sigma^6 HJ_F\to W$ are detected
on $\pi_6$ also integrally. To see this, take a wedge of degree-six spheres
on a basis. The cofiber of the map from that wedge to
$\Sigma^6 HJ_F$ is $7$-connected. Hence $N_F$ kills the lifted
map for every group, by adjunction and the reduction of
Lemma~\ref{lem:collar}. For invariant real lines take the
constant lift as before.
\end{proof}

\section{The split volume cycle}\label{sec:cusp}

Let $F$ and $p$ satisfy the hypotheses of Theorem~\ref{th:criterion}.
Write $\sigma$ for the chosen complex embedding. Orient the
real factors so that the Euler classes $e_i$ of the corresponding
flat standard planes agree up to sign with the normalized area
classes below, and take $e_1=e$ at the given real embedding.

\paragraph{Volume normalization.}
On $\SL_n(\CC)/\SU(n)$ use the invariant real three-form
whose value on traceless Hermitian matrices is
\[
              C\,\operatorname{Im}\tr\big(U[V,W]\big).
\]
Here the real constant $C$ is chosen once to give the oriented
volume form of hyperbolic three-space with curvature $-1$ for
$n=2$. The form is alternating and nonzero there, as seen on
the three Pauli matrices. It is closed since the bracket of
two tangent vectors lies in the compact Lie algebra.
The forms agree on standard blocks under stabilization and add
on block sums. They yield compatible classes for the discrete
groups by integration over straight simplices, or equivalently
by continuous cohomology comparison. In this description take
the geodesic cone inductively on faces. Closedness and Stokes'
theorem give the cocycle identity, and changing the base point
gives a cochain homotopy by straight prisms. In particular the
class is natural for the block maps. On a locally symmetric
quotient the class pulled back by the holonomy is represented
by the descended form, by straightening simplices upstairs.

Evaluating via $\sigma$ and the stable Hurewicz map defines a
homomorphism $\operatorname{vol}_\sigma:K_3(F)\to\RR$.
Let $B_F$ be its absolute value on a generator modulo torsion.
The restriction to $Y_F$ will be denoted by $\omega$.
It evaluates on third homology by stabilization followed by
the inverse Hurewicz map over $R$ and $\operatorname{vol}_\sigma$.
In particular its values lie in $B_F R$. We shall see directly
that $B_F$ is nonzero.

\begin{lemma}\label{lem:split}
There is a class $Z\in H_{2r+3}(Y_F;R)$ and a positive integer
$d$ prime to $p$ such that
\begin{equation}\label{eq:volpair}
              |\langle e_1\cdots e_r\omega,Z\rangle|=d b_F.
\end{equation}
\end{lemma}
\begin{proof}
The group $\SL_2(\cO_F)$ has no element of order $p$.
Its trace would generate $\QQ(\zeta_p+\zeta_p^{-1})$.
It has a torsion-free normal subgroup of finite index by
Selberg's lemma. Take $\Gamma$ to be the preimage of a Sylow
$p$-subgroup of the finite quotient. A finite subgroup of
$\Gamma$ injects into that Sylow subgroup and hence is trivial.
The index $d$ of its projective image in $\PSL_2(\cO_F)$ is prime
to $p$. Let
\[
 M^\circ=\Gamma\backslash
       \big((\HH^2)^r\times\HH^3\big).
\]
This is an oriented finite-volume manifold. The covolume
formula for a maximal order in $M_2(F)$
\cite[Theorem~39.1.12]{Voight} gives
\begin{equation}\label{eq:splitvol}
                  \vol(M^\circ)=d(4\pi)^r b_F .
\end{equation}

\paragraph{Filling the cusps.}
The restriction of scalars of $\SL_2$ has $\QQ$-rank one.
Use its truncated manifold $M$ with boundary, homotopy
equivalent to the interior. The cusps correspond to rational
parabolics, and a boundary component is aspherical with
fundamental group the corresponding cusp stabilizer
\cite{BS,KKK}. Conjugate each stabilizer separately into the
upper triangular subgroup $P\subset\SL_2(F)$. These conjugations
supply homotopies of classifying maps on the boundary collars.
The resulting map of pairs $(M,\partial M)\to(Y_F,BP)$ gives
a relative class $\bar Z$ from the fundamental class. We use
the mapping cylinder convention for this pair.

The diagonal projection $P\to F^\times$ induces a homology
isomorphism. Indeed, the unipotent radical is the additive
group of $F$, whose homology in degree $j>0$ is
$\bigwedge^j_{\QQ} F$. The element $2$ of the diagonal group
acts on this by $4^j$. The action on group homology induced by a central
element acting on coefficients is the identity. Since $4^j-1$ acts invertibly on this module, all
positive fibre rows of the extension spectral sequence vanish.
The diagonal of each conjugated cusp group consists of units:
the eigenvalues are in $F$, integral and inverse to one another.
The unit group has rank $r$ and torsion of order two, since
$F$ has a real place. Its $R$-homology vanishes in degree
$2r+2$. Thus $\partial\bar Z=0$ in $H_{2r+2}(BP;R)$.
Choose an absolute lift $Z$ by the exact sequence of the pair.

\paragraph{Evaluating the lift.}
The projective boundary circle of a real hyperbolic plane is its
unit tangent circle equivariantly over the plane, by the endpoint
map. It is a degree-two quotient of the circle of positive rays.
Gauss--Bonnet therefore represents each $e_i$ over $\RR$ by
signed area divided by $4\pi$. The class $e_1$ restricts to
zero on $BP$ over $R$ since on the index-two subgroup preserving the
orientation of the invariant line it admits a section.
Also $\omega$ restricts to zero over $\RR$ by inversion of the
diagonal. Conjugation by the Weyl element induces inversion
there, acting as $-1$ on $H_3(F^\times;\QQ)$ by exterior
powers, while acting trivially on the ambient homology.
Choose a relative lift
$\widetilde e_1$ of $e_1$. We get
\[
 \langle e_1\cdots e_r\omega,Z\rangle
       =\langle\widetilde e_1 e_2\cdots e_r\omega,\bar Z\rangle .
\]
Any ambiguity from a boundary class pairs trivially, since
$\omega$ restricts to zero there.

For precision, on $M$ one may compute the relative lift in
real cohomology with the area form and a primitive on each
boundary component. The same boundary argument makes the answer
independent of which relative lift on $M$ is chosen. Each
conjugation taking a cusp to infinity acts by isometries in all
factors. Write $E_1$ for the signed area form divided by $4\pi$
and $\Psi$ for the product of the remaining normalized forms.
On the truncation $M_T$ the relative pairing is
\[
      \int_{M_T} E_1\wedge\Psi
       -\int_{\partial M_T}\lambda\wedge\Psi,\qquad
      \lambda=\pm\frac{dx_1}{4\pi y_1},\quad d\lambda=E_1
\]
with $\lambda$ given in upper half-space coordinates separately
at each cusp. This primitive is invariant under the cusp group
and bounded, as is $\Psi$. On a cusp section
$\sum_{i=1}^r\log y_i+2\log y_{r+1}=T$
the volume is $O(e^{-T})$. Indeed the horizontal measure has
factor $\prod_{i=1}^r y_i^{-1}\,y_{r+1}^{-2}$, the translations
give a fixed Euclidean lattice and Dirichlet's unit theorem gives a
fixed lattice in the hyperplane of heights. Thus the relative
boundary integral tends to zero. Moving the truncation along
the collar preserves the relative class. Taking the limit,
the absolute pairing has magnitude $\vol(M^\circ)/(4\pi)^r$.
Equation~\eqref{eq:splitvol} finishes the proof.
\end{proof}

Let $\eta\in H^3(Y_F;R)$ lift the homomorphism to the free
$K_3(F)\otimes R$ coordinate under stabilization. We choose its
sign according to $\xi$ in \eqref{eq:LF}. By the real universal
coefficient theorem $\omega=\pm B_F\eta_{\RR}$. In particular
Lemma~\ref{lem:split} implies $B_F>0$, and
\[
 C_F=\langle e_1\cdots e_r\eta,Z\rangle\in R,\qquad
 |C_F|=d c_F .
\]
This proves integrality at $p$ and rationality of $c_F$.

\begin{proposition}\label{prop:cuspdiag}
The image under $q_*$ of transfers from $H_5(Y_F;R)$ contains
$C_F(v_0\wedgealt\xi)$.
\end{proposition}
\begin{proof}
Set $z=(e_2\cdots e_r)\cap Z$ (with empty product one), and
map it to $Y$. Its transfer $T_0z$ comes from $X_F$ by
naturality. By \eqref{eq:LF} and the diagonal calculation in
Lemma~\ref{lem:lattice}, $q_*T_0z$ is a multiple of
$v_0\wedgealt\xi$.

Choose a rational linear functional on $V$ taking values
$1,0$ on $v_0,\xi$, respectively, and denote the corresponding
cohomology class of $X$ by $\theta$. Integration along $\pi$
takes $\theta$ to $e$ over $\QQ$, since pairing with $z_0$
gives one. A second functional, with values $0,1$, factors
through $\pi_*$ and defines a class on $Y$ whose restriction
to $Y_F$ is $\eta_{\QQ}$. Thus the coefficient of the
alternating tensor, up to orientation sign, is the pairing
of $\theta\smile\pi^*\eta_{\QQ}$ with the transfer, computed
on $X_F$. The projection formula gives
\[
 \langle\theta\smile\pi^*\eta_{\QQ},T_0 z\rangle
    =\pm\langle e_1\eta_{\QQ},z\rangle=\pm C_F .
\]
This computes a single ordered tensor coordinate, so there is
no factor of two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:criterion}]
By Propositions~\ref{prop:15} and~\ref{prop:cuspdiag}, the
restriction of $\alpha_*$ to $R(v_0\wedgealt\xi)$ is annihilated
by $15C_F$. The index $d$ is a unit. Apply
Lemmas~\ref{lem:trace} and~\ref{lem:lattice} to the normalized
derivative group and precompose with the map of
Lemma~\ref{lem:collar}. In the invariant-line case use the
constant lift of the null map. Localization of the simply
connected cover here agrees with taking the $4$-connected cover
after localization, by homotopy groups. Finally, for a fixed
field only finitely many primes fail the cyclotomic exclusion,
and the nonzero rational number $15c_F$ is a unit away from
finitely many primes.
\end{proof}

\section{The Euler lattice of the cubic field}\label{sec:rank}

Let $D=\QQ(t)\subset\RR$ with $t^3+t=1$, as in
Theorem~\ref{th:main}. The polynomial has no rational root and
has squarefree discriminant $-31$. Hence $A=\cO_D=\ZZ[t]$.
The field has one real place and one pair of complex places.
Since $D$ is a non-Galois cubic, it contains no nontrivial abelian
extension of $\QQ$. In particular the cyclotomic exclusion in
Theorem~\ref{th:criterion} holds for every $p\ge5$.

Fix such a prime and write $R=\ZZ_{(p)}$.
Put $\Gamma=\SL_2(A)$ and $G_n=\GL_n(A)$.
Let $K_3(D)_{\mathrm f}=K_3(D)/\tor$ and take $e$ at the given
real embedding. We use the map to $K_3(D)_{\mathrm f}\otimes R$
induced by stabilization and inverse stable Hurewicz.

\begin{proposition}\label{prop:ranklattice}
The composite
\[
 H_5(Y_D;R)\xrightarrow{e\cap-}H_3(Y_D;R)
            \longrightarrow K_3(D)_{\mathrm f}\otimes R
\]
is onto. More precisely, let $\Gamma'$ be the kernel of reduction
of $\Gamma$ at $(3,t+1)$. Every absolute lift of the relative
fundamental class constructed from $\Gamma'$ as in
Lemma~\ref{lem:split} maps to a generator.
\end{proposition}

The main step is to reach a stable generator already from
$H_3(\Gamma;R)$. We use the rank filtration of the first
delooping of algebraic $K$-theory. Only one relation module in
rank three will be needed. We construct it first.

\subsection{Reduction by units}

Write $D_\infty=\RR\times\CC$ and identify $A$ with its image
in $D_\infty$. For $x=(r,z)$ put
\[
 N(x)=|r||z|^2,\qquad Q(x)=r^2+2|z|^2,\qquad
 L(x)=\{a\in A:N(x-a)<1\}.
\]
Join two elements of $A$ by an edge when their difference is
a unit. The following conditions play the role of the geometric
lemmas in \cite[\S2]{KMPW}. In the last condition we allow
the error to be a unit.

\begin{lemma}\label{lem:rankunits}
\begin{enumerate}
\item For every $x\in D_\infty$, the graph on $L(x)$ is
nonempty and connected. In particular $A$ is norm Euclidean.
\item If $N(x-a)=1$, then $a$ has a neighbour in $L(x)$.
\item For any $x,y\in D_\infty$ there are $a\in L(x)$,
$b\in L(y)$ and $c\in L(x+y)$ with
$c-a-b\in A^\times\cup\{0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the basis $E=t^{-1}=1+t^2$, $I=1$, $T=t$.
The inner product $(\, ,\,)$ of $Q$ has matrix
\[
 G=\begin{pmatrix}
  1+3t+t^2&1&-t\\
  1&3&0\\
  -t&0&2+3t^2
 \end{pmatrix},\qquad \det G=31 .
\]
Put
\[
 U=\{\pm t^i:-2\le i\le3\},\quad h=I+T,\quad j=T+t^2,
 \quad \mathcal V=U\cup\{\pm h,\pm j\}.
\]
For a finite set $S$ let
\[
 P(S)=\{x:2(x,u)\le Q(u)\text{ for every }u\in S\}.
\]
We give the small polytope calculations used in the proof at
the end of the lemma. The first is
\begin{equation}\label{eq:rankcore}
 Q(x)<15/8\quad(x\in P(\mathcal V)),\qquad
 \{v\in A:0<Q(v)\le15/2\}\subseteq\mathcal V .
\end{equation}
A nearest lattice point for $Q$ gives a remainder in
$P(\mathcal V)$. The arithmetic-geometric mean inequality gives
$N(x)\le (Q(x)/3)^{3/2}$, proving nonemptiness.

\paragraph{The region $Q<3$.}
Work with remainders $y=x-a$. If some $u\in U$ decreases $Q$
on replacing $y$ by $y-u$, make this move. Otherwise $y\in P(U)$.
Subtracting either sign of $h$ cannot decrease $Q$, since
$(I,T)=0$. If subtracting $j$ decreases $Q$, use $j=T+t^2$
and the bound
\begin{equation}\label{eq:rankaverage}
 \frac{Q(y-T)+Q(y-t^2)}2<3
 \quad\big(y\in P(U),\ 2(y,j)\ge Q(j)\big).
\end{equation}
At least one intermediate point is allowed. Use the negative
of the same path for $-j$. Each move of one or two steps decreases
$Q$ at its endpoint. Discreteness gives termination in $P(\mathcal V)$.

Two such final remainders differ by an element of
$\mathcal V\cup\{0\}$ by \eqref{eq:rankcore} and the triangle
inequality for $\sqrt Q$. For a difference $\pm h$ or $\pm j$
write it as $u+v$ using the decompositions just given. If the
endpoints are $y$ and $y-u-v$, the average of $Q$ on the two
possible intermediate points is
\[
 \frac{Q(y)+Q(y-u-v)}2-(u,v)
                 <15/8+0.683<3 ,
\]
since $(T,t^2)=-t$ and $0.682<t<0.683$. This proves
connectivity within $Q<3$ in each coset modulo $A$.

\paragraph{Reduction to this region.}
Suppose $N(y)\le1$ and $Q(y)\ge3$. If $Q(y)\le27/5$, some
$u\in U$ has $Q(y-u)<3$. Indeed on the polytope
\begin{equation}\label{eq:rankshell}
 3\le s\le27/5,\qquad 2(y,u)\le Q(u)+s-3\quad(u\in U)
\end{equation}
one has $Q(y)-s<0$ by the table below. If every move failed,
$s=Q(y)$ would give a contradiction.

Let $a_0=|r|$, $b_0=|z|$ for $y=(r,z)$. If $Q(y)>27/5$,
either $a_0>2.11$ or $b_0>1.62$. To check this, for
$a_0\le 1/1.62^2$ bound $Q$ by $a_0^2+2(1.62)^2$ under the
opposite assumptions. On $[1/1.62^2,2.11]$ use the endpoint
bounds for the convex function $a_0^2+2/a_0$. In particular
$27/5-2.11^2-2/2.11=69/2110000>0$.

For $a_0>2.11$ choose $u=\pm t^i$ with the real sign of $r$
and $|u_{\RR}|/a_0\in[\sqrt t,1/\sqrt t]$, using the closest
power on a logarithmic scale. Since $b_0\le a_0^{-1/2}$ and
$|u_{\CC}|=|u_{\RR}|^{-1/2}$, use
$t^{-1/2}-1<0.22$, $1+t^{-1/4}<2.11$ and
$(1-0.22^2)2.11>2$ to get
\[
 N(y-u)<0.22(2.11)^2<1,\qquad
 Q(y-u)<0.22^2a_0^2+2(2.11)^2/a_0<a_0^2 .
\]

For $b_0>1.62$ take the power of $t$ closest in logarithmic
complex absolute value and the two neighbouring powers on each
side. For all five, $c=|u_{\CC}|/b_0$ lies in
$[t^{5/4},t^{-5/4}]\subset[0.615,1.62]$. The upper half-plane
conjugate of $t$ has argument $\pi/2+\delta$ with
$\sin\delta=t^{3/2}/2$ and $0.28<\delta<0.30$.
Modulo $\pi$ the five arguments, up to a common rotation,
are $0,2\delta,4\delta,\pi/2+\delta,\pi/2+3\delta$ in order.
The largest gap is less than $0.74$. Choosing an exponent and
a sign gives a cosine of the angle with $z$ greater than $0.93$.
Using $a_0\le b_0^{-2}$ gives
\[
\begin{aligned}
 N(y-u)&\le(c+c^{-1})(c+c^{-1}-1.86)<1,\\
 Q(y-u)&\le (1+c^{-2})^2b_0^{-4}
                  +2b_0^2(1+c^2-1.86c)\\
       &\le 13.4 b_0^{-4}+1.224 b_0^2<2b_0^2 .
\end{aligned}
\]
Thus each step decreases $Q$ and ends at $N<1$. The iteration
terminates by discreteness. This proves the first two assertions,
including the initial equality case $N=1$.

\paragraph{Three remainders.}
Choose $y_1,y_2,y_3\in P(\mathcal V)$ representing $x,y,-x-y$
modulo $A$. Their sum $v$ is in $A\cap3P(\mathcal V)$ and
$Q(v)<135/8$. Up to sign the possibilities with $N(v)>1$
are $j$ and the four entries in the first row below.
\[
\begin{array}{c|cccc}
 v & I+T & E-T & E+I & E+I-T\\
 u & I   & E   & I   & E
\end{array}
\]
In each column $v-u$ is a unit and
\[
 \frac13\sum_i Q(y_i-u)
        <15/8+Q(u)-2(u,v)/3<3 .
\]
Subtract $u$ from one corresponding remainder. If $v=j$,
choose an $i$ with $3(y_i,j)\ge Q(j)$. For
$S_0=\{T,t^2,-I,E\}$ the table below gives
$\min_{w\in S_0}Q(y_i-w)<3$. Each $j-w$ is a unit.
Negating the choices treats the opposite signs. We have
arranged that the sum of the three remainders is zero or
a unit. Writing the new remainders as $x-a,y-b,-x-y+c$
proves the last assertion.

\paragraph{Verification of the bounds.}
In the chosen basis $t^{-2}=E+T$, $t^2=E-I$ and $t^3=I-T$.
For a lattice vector $v=(a,b,c)$ the norm is the absolute
determinant of
\[
 \begin{pmatrix}a+b&a&c\\ c&b&a-c\\ a&c&b\end{pmatrix}.
\]
Each diagonal entry of $G^{-1}$ is less than $2/5$.
As $v_i^2\le(G^{-1})_{ii}Q(v)$, the two lattice lists above
are obtained by the following finite substitutions. In
$\{-1,0,1\}^3$ keep $0<Q(v)\le15/2$, giving the sixteen
members of $\mathcal V$. In $\{-2,-1,0,1,2\}^3$ keep
$8Q(v)\le135$, $N(v)>1$ and $2(v,u)\le3Q(u)$ for all
$u\in\mathcal V$, giving the ten signed entries in the
three-remainder calculation.

For the real inequalities put
\[
\begin{aligned}
 P_j&=P(U)\cap\{2(y,j)\ge Q(j)\},\\
 P_w&=P(\mathcal V)\cap\{3(y,j)\ge Q(j)\}
               \cap\bigcap_{u\in S_0}\{Q(y-w)\le Q(y-u)\}.
\end{aligned}
\]
The following table gives strict upper bounds. The count is of
nonsingular feasible sets of active rows, counting different
sets defining the same vertex separately.
\[
\begin{array}{llrr}
 \toprule
 \text{region}&\text{function}&\text{count}&\text{bound}\\
 \midrule
 P(\mathcal V)& Q(y)&40&15/8\\
 P_j & (Q(y-T)+Q(y-t^2))/2&13&256/100\\
 \eqref{eq:rankshell}& Q(y)-s&50&-4/100\\
 P_w,\ w=T,t^2,-I,E &Q(y-w)&22,23,20,17&253/100\\
 \bottomrule
\end{array}
\]
Here are exact reproduction details. Use variables $X=Gy$,
adjoining $s$ only for \eqref{eq:rankshell}. Replace each
$(y,u)$ by $u^tX$, and write the last inequalities for $P_w$
as $2(u-w)^tX\le Q(u)-Q(w)$. For every subset of as many
rows as variables, form the equality system $Mz=b$. Skip
$\det M=0$. Put $d=|\det M|$ and
$Z_i=\operatorname{sgn}(\det M)\det M_i$, where $M_i$
replaces column $i$ by $b$. Keep the subset if every original
row $l z\le f$ has $lZ\le df$. To compare to the last column use
\[
 Q(y-u)=
 \frac{Z_{[3]}^t\operatorname{adj}(G)Z_{[3]}
            -62d\,u^tZ_{[3]}+31d^2Q(u)}{31d^2},
\]
where $Z_{[3]}$ denotes the first three entries, and $s=Z_4/d$
when present. Reduce all products by $t^3=1-t$.
Test zero on the three coefficients and otherwise bisect
$[0,1]$ for the real root until the sign is determined.
These checks suffice since the regions are bounded polytopes
and the functions in the table are convex.
\end{proof}

\subsection{Two complexes of lines}

A line of $A^n$ is the span of a primitive vector, taken
up to multiplying that vector by a unit. Two lines form an
edge if they are part of a basis. In rank two let $\mathcal C_2$
consist of the vertices, edges and every triangle with its
three edges present. In rank three use the same vertices and
edges in $A^3$. A triple with all three edges is a triangle
of $\mathcal C_3$ if it lies in a plane or forms a basis.
Include a tetrahedron if its four triangles are present
and at least one is a basis. If a basis in the tetrahedron
is fixed, the fourth vector has all its nonzero coefficients
units, by considering the other three faces. Both two and
three nonzero coefficients are allowed.

\begin{lemma}\label{lem:rankcomplex}
The complexes $\mathcal C_2$ and $\mathcal C_3$ are connected
and have zero first integral homology. The second integral
homology of $\mathcal C_3$ is generated by cycles lying in
the plane of last coordinate zero.
\end{lemma}
\begin{proof}
Order the lines by the norm $N$ of the last coordinate of
a primitive representative. This height is an integer independent
of the representative. Start with all lines of height zero
and within each positive height fix any enumeration. At each
step add the star of the next line $w$ over its earlier link,
the part of the link spanned by the preceding vertices.
Homology commutes with the increasing unions at limit steps.

In rank two the initial complex is a point. Complete $w$
to a basis $v,w$, using the same letters for chosen vectors.
Its neighbours are the lines of $v+aw$ with $a\in A$. Those
of smaller height correspond to $L(-v_2/w_2)$.
Two are adjacent in the link precisely for a unit difference.
Lemma~\ref{lem:rankunits}(1),(2) shows that the earlier link
is connected and nonempty, including any earlier neighbours
of equal height. Coning it off preserves connectivity and
creates no first homology.

In rank three the initial complex is $\mathcal C_2$. Project
the earlier link at $w$ to the lines of $A^3/Aw\simeq A^2$.
Over each such line the possible lifts in the link form
a nonempty connected graph by the same argument, now using
the third coordinate. Two lifts of distinct projected lines
are joined in the link exactly when their projections form
a basis. Indeed $w$ and the two lifts must then form a basis.
Over each edge of $\mathcal C_2$ the link contains the whole
two-skeleton of the join of the two fibre graphs. In particular
an edge between two lifts of a single vertex can be coned off
from any lift of the other vertex. The required tetrahedron
has a dependent face through $w$ and three basis faces.
This part over an edge is connected with zero first homology.

It follows that the first homology of the link is generated
by lifts of loops in the base graph, with any one lift chosen
at each vertex. To see this, connect each vertex appearing
in a loop to the chosen lift by a path in its fibre. Replace
each edge between fibres, with the two connecting paths,
by the edge between chosen lifts. The difference bounds over
the corresponding base edge. A loop within a single fibre
bounds by coning from a lift of a neighbour.

Every triangle of the base admits lifts spanning a triangle
of the link. Scale the projected vectors to the form
$\bar a,\bar b,\bar a+\bar b$ and choose initial lifts $a,b$.
Apply Lemma~\ref{lem:rankunits}(3) to $-a_3/w_3,-b_3/w_3$.
The resulting lower lifts satisfy
$c'=a'+b'+d w$ for $d=0$ or a unit. In both cases
$w,a',b',c'$ is one of the allowed tetrahedra. Thus the
boundary of every base triangle gives zero in the homology
of the link, independently of the chosen vertex lifts.
Since $H_1(\mathcal C_2;\ZZ)=0$, the earlier link is connected
with vanishing first homology. The relative groups in degrees
one and two for the star attachment are therefore zero.
This proves both assertions in rank three.
\end{proof}

Let $\mathcal T_n$ be the building of proper nonzero subspaces
of $D^n$ and put
$\mathrm{St}_n=\widetilde H_{n-2}(\mathcal T_n;\ZZ)$ for
$n\ge2$, with $\mathrm{St}_1=\ZZ$.

\begin{lemma}\label{lem:ranksteinberg}
We have
\[
 H_1(G_3;\mathrm{St}_3\otimes R)=0,\qquad
 H_0(G_4;\mathrm{St}_4\otimes R)=0 .
\]
\end{lemma}
\begin{proof}
Delete the tetrahedra and the basis triangles from
$\mathcal C_3$, obtaining $\mathcal C'_3$. This is the union
of copies of $\mathcal C_2$ on the saturated planes.
Indeed a pair forming an edge already spans a saturated
plane. Since $A$ is a principal ideal domain, such planes
are in bijection with the $D$-planes and distinct ones meet
in a line. We have a natural $G_3$-isomorphism
\[
 H_1(\mathcal C'_3;\ZZ)=H_1(\mathcal T_3;\ZZ)=\mathrm{St}_3 .
\]
For clarity, take separate plane complexes and one point
per line, joining that point to the corresponding vertex
in each incident plane by an edge. Collapsing the resulting
disjoint stars of the line points recovers $\mathcal C'_3$
up to homotopy. Collapsing instead the individual plane
complexes induces an isomorphism on first homology, since
each is connected with zero first homology. The result
is the incidence graph $\mathcal T_3$. Both maps respect
the action.

By Lemma~\ref{lem:rankcomplex}, $H_2(\mathcal C'_3;\ZZ)$
surjects onto $H_2(\mathcal C_3;\ZZ)$. The pair sequence
now gives a presentation by oriented relative chains
\[
 C_3(\mathcal C_3,\mathcal C'_3;\ZZ)
   \longrightarrow C_2(\mathcal C_3,\mathcal C'_3;\ZZ)
   \longrightarrow \mathrm{St}_3\longrightarrow0 .
\]
There are two tetrahedron types, according as the fourth
line has two or three nonzero basis coordinates.
Every tetrahedron has an orientation-reversing stabilizer.
After scaling the nonzero coefficients of the fourth vector
to one by choosing representatives of the basis lines,
interchange two basis vectors contributing to that sum.
Consequently the coinvariants of the first module and of
its image vanish over $R$.

The middle module is induced from the sign character of
$(A^\times)^3\rtimes S_3$ via its permutation quotient.
Shapiro's lemma and inversion of $6$ identify its first
group homology over $R$ with the coinvariants of
$(A^\times\otimes R)^3$ twisted by sign. A transposition
fixing any one summand negates it in the twisted module.
These coinvariants vanish. The exact sequence for the image
of the first arrow proves the assertion in rank three.

In rank four the integral apartments generate the Steinberg
module by the Euclidean case of the Ash--Rudolph theorem
\cite[\S1.2]{KMPW}. Interchanging two basis vectors
negates an apartment class, proving the second vanishing.
\end{proof}

\section{Stabilization from rank two}\label{sec:rankstable}

We continue with the notation of Section~\ref{sec:rank}.
The two complexes there control terms on both sides of
the stabilization map.

\subsection{The determinant action in rank two}

Put $\Delta=A^\times/(A^\times)^2$, of order four by
Dirichlet's theorem. Conjugation on $\Gamma$ by $G_2$
acts on homology through $\Delta$, since matrices of square
determinant are products of scalars and elements of $\Gamma$.
Write $\eps$ for the real sign of the determinant and a
subscript $1$ or $\eps$ for the corresponding isotypic part
over $R$. Let $B$ be the upper triangular subgroup of $G_2$
and let $T_B$ be its diagonal subgroup.

\begin{lemma}\label{lem:rankaction}
There are equalities and isomorphisms
\[
\begin{gathered}
 H_1(\Gamma;R)=0,\qquad H_2(\Gamma;R)_1=0,\qquad
 e:H_2(\Gamma;R)_\eps\xrightarrow{\sim} R,\\
 H_3(\Gamma;R)_1\xrightarrow{\sim} H_3(G_2;R),\qquad
 H_2(B;R)\simeq R .
\end{gathered}
\]
The map denoted by $e$ is evaluation on the Euler class.
\end{lemma}
\begin{proof}
Let $u(a)$ and $l(a)$ be the upper and lower elementary
unipotents. These generate $\Gamma$ by the Euclidean algorithm.
Conjugation by $\operatorname{diag}(t,t^{-1})$ scales their
parameters by $t^2$ and $t^{-2}$. Since $N(t^2-1)=3$,
both families vanish in the abelianization over $R$.

The same conjugation argument applies to the canonical lifts
of the one-parameter groups in the universal cover of
$\SL_2(\RR)$. Let $\widetilde\Gamma$ be the preimage of
$\Gamma$. The lift of $u(1)l(-1)u(1)$ given by this product
has first-column angle $-\pi/2$. Along the middle segment
the first column is $(1-s,-s)$, $0\le s\le1$, and it stays
constant on the last segment. The endpoint downstairs is the
rotation through $-\pi/2$. The fourth power upstairs therefore
generates the central kernel. It follows that
$H_1(\widetilde\Gamma;R)=0$. The five-term sequence for
the central extension gives a surjection
$e:H_2(\Gamma;R)\to R$. Indeed the action on the first
column identifies the fundamental group with the winding number
of a positive ray, so the extension class is the Euler class
up to sign. Conjugation multiplies this class by $\eps$.

Choose $s$ generating $A^\times/\{\pm1\}$. The subgroup
$\Gamma\times\langle sI_2\rangle$ has index four in $G_2$.
By transfer and K\"unneth, for $\chi=1,\eps$ we have
\[
 H_2(G_2;R_\chi)\simeq H_2(\Gamma;R)_\chi ,
\]
where $R_\chi$ is twisted by $\chi$. We compute these two
groups using $\mathcal C_2$.

For $B$ the unipotent subgroup is the additive group $A$.
On its homology in degrees one and two,
$\operatorname{diag}(t,1)$ acts by multiplication by $t$
and its exterior square, respectively. In both cases the
action minus the identity is invertible. Indeed $1-t=t^3$
is a unit, and the eigenvalues in the exterior square are
the inverse conjugates of $t$ since $N(t)=1$ and the field
norm is positive. The diagonal element has positive real
determinant. Applying the central element argument in $T_B$
to the extension spectral sequence gives
\[
 H_i(B;R_\chi)\simeq H_i(T_B;R_\chi)\quad (i=1,2).
\]
For trivial coefficients the right side in degree two is
$R$, since $T_B$ has free rank two. For $\chi=\eps$ both
groups vanish by $\operatorname{diag}(-1,1)$.

Consider the equivariant homology of $\mathcal C_2$ with
these coefficients. The projection to $BG_2$ induces a
surjection to $H_2(G_2;R_\chi)$ by the homology spectral
sequence of the Borel construction, since the fibre is
connected with vanishing first homology.
The cellular spectral sequence has one orbit in each degree
zero, one and two, with the orientation twist on the cell
stabilizer. In fact the vertex stabilizer is $B$, the edge
stabilizer is $T_B\rtimes S_2$, and any triangle is equivalent
to the lines of $e_1,e_2,e_1+e_2$ in a basis. The last
stabilizer acts by all permutations, since a transposition
and a three-cycle lift to changes of basis. The kernel
consists of the scalar units.

For $\chi=1$ the triangle coinvariants vanish by a transposition.
In homological degrees one and two the edge terms are the
antisymmetric parts of $H_i(T_B;R)$ under interchange.
Their first differential to the vertex is, up to sign,
the difference of interchange and identity followed by
diagonal inclusion. This follows by using the ordered edge
and then taking the antisymmetric part, since two is a unit.
It is injective in degree one and surjective in degree two.
All terms of total degree two have thus vanished by the
second page. For $\chi=\eps$ the degree-one edge term
vanishes already on the diagonal subgroup, by
$\operatorname{diag}(-1,1)$. The degree-two vertex term
vanishes as above. Only the triangle coinvariants can
contribute, so the result is cyclic. The Euler surjection
on this summand is therefore an isomorphism.

Finally the extra summand in degree three from the central
infinite cyclic factor, after taking coinvariants, is
$H_2(\Gamma;R)_1=0$. This gives the asserted isomorphism
in degree three by inclusion.
\end{proof}

\subsection{The rank filtration}

\begin{lemma}\label{lem:rankprimitive}
Stabilization induces a surjection
\[
 H_3(\Gamma;R)\longrightarrow K_3(D)_{\mathrm f}\otimes R .
\]
\end{lemma}
\begin{proof}
Let $\mathcal P$ be the exact category of finitely generated
projective $A$-modules. Put
\[
 \mathcal W=|iS_\bullet\mathcal P|\simeq BQ\mathcal P,\qquad
 \pi_{i+1}\mathcal W=K_i(A).
\]
Here $i$ specifies the isomorphisms in Waldhausen's construction
\cite[IV, Exercises~8.5--8.6]{Weibel}. Filter by the rank of the
total module of a flag, writing $\mathcal W_n$ for the part
of rank at most $n$. Quillen's rank filtration
\cite[\S1, Proposition~1.2 and the preceding construction]{Rognes} gives
\begin{equation}\label{eq:rankfiltration}
 H_m(\mathcal W_n,\mathcal W_{n-1};R)
       \simeq H_{m-n}(G_n;\mathrm{St}_n\otimes R).
\end{equation}

We recall the chain calculation to specify the edge map below.
In simplicial degree $a$ the strict flags of total rank $n$
are of the form
\[
                  0<M_1<\dots<M_{a-1}<A^n .
\]
Here we can fix the total module since projectives over $A$
are free. More precisely, on taking chains of the groupoids
of flags, filter first by total rank. In the associated
quotient the groupoid in each degree has total rank exactly
$n$. A repetition of ranks in a flag is a degenerate step
up to unique isomorphism of the redundant data. Thus the
normalized complex in the flag direction can equivalently
use the strict flags. One way to see this is to take homology
in the groupoid direction first. In each repeated-rank component
the corresponding degeneracy is an equivalence of groupoids,
with inverse given by deleting a repeated term. The strict
flags themselves give a subcomplex for the relative differential,
since the internal faces stay strict and both outside faces
have smaller total rank.

On strict flags the full subgroupoids with fixed total module
are equivalent to the original ones, compatibly with all
internal faces. Forgetting the choices of quotients gives
the action groupoid of $G_n$ on flags of saturated submodules
of $A^n$, since the quotient data are unique up to unique
isomorphism. Intersecting $D$-subspaces with $A^n$ identifies
these flags with flags of subspaces. What remains in the
flag direction is the augmented chain complex of $\mathcal T_n$
shifted by two, including the empty internal flag in degree
one. Taking group homology and using the Solomon--Tits theorem
gives \eqref{eq:rankfiltration}.

In degree four the right side vanishes for $n\ge3$ by
Lemma~\ref{lem:ranksteinberg} and degree reasons. Thus
$H_4(\mathcal W_2;R)\to H_4(\mathcal W;R)$ is onto.
For $n=1$, the groups $H_4(\mathcal W_1;R)$ and
$H_3(\mathcal W_1;R)$ vanish since $A^\times$ has rank one
and torsion of order two. In rank two the relative complex
has just $R[G_2/B]$ in flag degree two and $R$ in flag
degree one, joined by augmentation up to sign. The second
term corresponds to the empty internal flag. It is a
subcomplex with quotient $R[G_2/B]$ in flag degree two.
Its inclusion, the long exact sequence in group
hyperhomology and Shapiro's lemma give an exact sequence
\begin{equation}\label{eq:rankedge}
 H_3(G_2;R)\xrightarrow{\sigma_2} H_4(\mathcal W_2;R)
                 \longrightarrow H_2(B;R).
\end{equation}
Here we have identified the middle group with relative homology
using the two vanishings for $\mathcal W_1$. Under this identification
$\sigma_2$ is induced by the one-simplex $0<A^2$ on
automorphism groups. More explicitly the flag-degree-one
subcomplex gives the inclusion of this family of loops
into $\mathcal W_2/\mathcal W_1$. On reduced homology the
result is the suspension map from $BG_2$ followed by this
inclusion.

Let $J=H_4(\mathcal W;R)/\tor$, and let $L\subset J$ be
the image of $\sigma_2$ followed by the map to $J$.
By \eqref{eq:rankedge} and $H_2(B;R)=R$ from
Lemma~\ref{lem:rankaction}, the quotient $J/L$ is cyclic.
The map to $J$ factors through stable group homology.
Indeed the maps to $\mathcal W$ from the one-simplices
$0<A^n$ are compatible on positive homology under adding
a trivial summand. The two-simplex
$0<A^n<A^n\oplus A$, with $G_n$ acting trivially on
the last summand, gives the difference of consecutive maps
as the map from the constant summand on homology. This
last map is zero in positive group degree. Here the boundary
of the two-simplex implements additivity of the suspended
maps with respect to concatenation.

The rank of $J$ is two. The first four homotopy groups of
$\mathcal W$ have ranks $1,1,0,1$ by the description of
$K_0$ and $K_1$ for a Euclidean domain, Dirichlet's theorem
and the rank theorem for number rings
\cite[IV, Theorems~1.18 and~6.9]{Weibel}.
The universal cover has rational fourth Postnikov section
$K(\QQ,2)\times K(\QQ,4)$ because
$H^5(K(\QQ,2);\QQ)=0$. Its rational third homology is zero
and its fourth has dimension two. As $\mathcal W$ is an
$H$-space under direct sum, the fundamental group acts
trivially on the homology of the universal cover. The
homology spectral sequence over $B\pi_1\mathcal W=B\ZZ$
gives the claim.

By Lemma~\ref{lem:rankaction} we get the same $L$ starting
from $H_3(\Gamma;R)$. Thus $L$ lies in the image $S$ in
$J$ of $H_3(\SL_\infty(A);R)$, by first restricting the
one-simplex maps to the special linear groups. This
restricted stable map factors through
\[
 H_3(\SL_\infty(A);R)/\tor
  \simeq (K_3(A)/\tor)\otimes R
  \simeq K_3(D)_{\mathrm f}\otimes R\simeq R .
\]
For the first isomorphism $\SL_\infty(A)=E(A)$ by elementary
reduction, and Hurewicz is onto with kernel killed by two
\cite[IV, Corollary~1.20]{Weibel}. For the second use
Soul\'e's isomorphism $K_3(A)\to K_3(D)$ for a Dedekind
domain with global fraction field \cite[V, Theorem~6.8]{Weibel}.
For the free part alone the localization sequence suffices,
since the second $K$-groups of the residue fields vanish
and their third groups are finite.

Now $L$ has rank at most one and $J/L$ is cyclic, so both
have rank one. In particular $J/L$ is torsion-free.
As $S$ has rank at most one, its quotient by $L$ is a
torsion submodule of $J/L$, hence zero. This map from
$R$ to $L$ is injective as well, since $L$ has rank one.
It follows that $H_3(\Gamma;R)$ maps onto the stable copy
of $R$, as required.
\end{proof}

\subsection{Duality and the Euler class}

\begin{proof}[Proof of Proposition~\ref{prop:ranklattice}]
Let $B_0=B\cap\Gamma$. There is one cusp for $\Gamma$,
with stabilizer $B_0$, since $A$ is a principal ideal
domain. The ideal $(3,t+1)$ has residue field $\FF_3$.
Reduction is onto by elementary matrices, so
$[\Gamma:\Gamma']=24$. The kernel is torsion-free.
Indeed $3$ is unramified. Locally a nonidentity element
of the kernel has the form $I_2+3^a M$, $a\ge1$,
with some entry of $M$ a unit. Cubing increases $a$ by
exactly one and taking a power prime to three preserves it.

Use the Borel--Serre compactification \cite{BS} of
$\Gamma'\backslash(\HH^2\times\HH^3)$ as in
Section~\ref{sec:cusp}. Push its relative fundamental class
to $H_5(\Gamma,B_0;R)$ and divide by $24$, obtaining $\mu$.
Here relative group homology uses all boundary components
upstairs, one for each cusp. The map of pairs downstairs
is obtained by choosing representatives for the cusps in
$\Gamma$ and conjugating the corresponding stabilizers to
subgroups of $B_0$. Equivalently, use the homotopy quotient
of the bordification and its boundary. The space upstairs
before taking quotients is contractible and each component
of its boundary is contractible. This gives precisely the
group pairs just described.

Capping with $\mu$ gives duality in the pair for $\Gamma$.
Indeed restriction and transfer identify cohomology and
relative homology downstairs with the invariants for
$\Gamma/\Gamma'$ upstairs, since $24$ is invertible in $R$.
The projection formula then gives duality from that on
the compact manifold with boundary. The subgroup
$\Gamma'$ is normal in $G_2$. Conjugation by a determinant
square represented by $\operatorname{diag}(u^2,1)$
is conjugation by $\operatorname{diag}(u,u^{-1})\in B_0$,
hence acts trivially on the pair homology. The action of
$\operatorname{diag}(a,1)$, $a\in A^\times$, multiplies
$\mu$ by $\eps(a)$. It preserves orientation on the complex
factor and has this orientation sign on the real factor.
Thus Lemma~\ref{lem:rankaction} and the universal coefficient
theorem show that
\begin{equation}\label{eq:rankdual}
 e\cap\mu\ \text{generates}\quad
 H_3(\Gamma,B_0;R)_1\simeq R .
\end{equation}

In $B_0$ the diagonal action on the additive group of $A$
is by squares of units. The action of
$\operatorname{diag}(t,t^{-1})$ minus the identity is
invertible over $R$ in unipotent degrees one and two,
as $N(t^2-1)=3$ and the eigenvalues in degree two are
the inverse conjugates of $t^2$. In degree three the units
act trivially by the norm of their squares. The diagonal
group has homological dimension one over $R$. The extension
spectral sequence gives $H_2(B_0;R)=0$ and shows that
$H_3(B_0;R)$ comes from the third exterior power of $A$.
On the latter $\operatorname{diag}(a,1)$ acts by the field
norm of $a$, which equals $\eps(a)$ on units. Hence
\[
 H_3(\Gamma;R)_1\xrightarrow{\sim}H_3(\Gamma,B_0;R)_1 .
\]
The unique lift of \eqref{eq:rankdual} in this summand
maps to a stable generator by Lemma~\ref{lem:rankprimitive}.
Indeed the stable map is invariant under $G_2$ since a
change of basis can be made determinant one by adding
one trivial coordinate.

Let $P$ be the upper triangular subgroup of $\SL_2(D)$.
Take any absolute lift $Z\in H_5(Y_D;R)$ in
Lemma~\ref{lem:split} using $\Gamma'$. Its relative image
in the pair $(Y_D,BP)$ equals the image of $24\mu$, since
we may choose the cusp conjugations in $\Gamma$. Equivalently
this is the construction from $\Gamma'$ followed by the
maps of the two group pairs. The possible choices of cusp
representatives differ by the action of $P$ after taking the
cusp to infinity and give homotopic maps into $BP$.
Consequently $e\cap Z$ agrees with $24$ times the image
of the lift in \eqref{eq:rankdual}, up to the image of
$H_3(P;R)$. This last image in $H_3(Y_D;R)$ is zero.
As in Section~\ref{sec:cusp}, projection to the diagonal
induces an isomorphism on homology. Modulo $\{\pm1\}$ the
group $D^\times$ is free abelian, by the exact sequence of
units and principal fractional ideals. Thus inversion acts
by $-1$ on third homology over $R$. It is induced by an
inner conjugation in $\SL_2(D)$, proving the vanishing.
Since $24$ is a unit, this proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} at $p\ge7$]
Here the group index is $24$ and the projective index
in Lemma~\ref{lem:split} is $12$, since $-I_2\notin\Gamma'$.
The free coordinate $\langle e\eta,Z\rangle$ is a unit
by Proposition~\ref{prop:ranklattice}. Its absolute value
is $12c_D$ in the notation of Section~\ref{sec:cusp}.
Thus $v_p(c_D)=0$ at every $p\ge5$. Equivalently the
transfer in Proposition~\ref{prop:cuspdiag} realizes the
entire rank-one lattice $R(v_0\wedgealt\xi)$.
Theorem~\ref{th:criterion} gives the stated nullity for
$p\ge7$. The totally real assertion was proved in
Section~\ref{sec:trace}. The cases $3$ and $5$ will be
treated in Section~\ref{sec:divide}.
\end{proof}

\section{Applications without Postnikov truncation}\label{sec:full}

Let $\Gamma$ denote the image of the normalized derivatives
$\Lambda$ in $\PSL_2(\RR)$, still with the discrete topology.
We write $\mathrm{vcd}\,\Gamma\le7$ to mean that there is
a torsion-free subgroup of finite index with integral
cohomological dimension at most seven.

\begin{theorem}\label{th:full}
Suppose $\mathrm{vcd}\,\Gamma\le7$.
If $K(G)$ consists of totally real algebraic numbers, then
$j_G:X(G)\to\cF_2$ is null-homotopic.
For $K(G)\subset D$ the map $X(G)\to(\cF_2)_{(p)}$ is
null-homotopic at each odd prime $p$, and the map to
$\cF_2[1/2]$ is null-homotopic. For
$K(G)\subset F$ with $F\subset\RR$ a number field, the
$p$-local conclusion holds at every odd prime $p$ not dividing the integer $N_F$
constructed in Section~\ref{sec:uniform}, and also under the
unit hypothesis of Theorem~\ref{th:criterion} for $p\ge7$.
\end{theorem}

For instance let $F\subset\RR$ be a number field of signature
$(r,s)$ and $S$ a finite set of finite places. A sufficient
condition is that in a single positive basis all projective
derivatives are represented by matrices in
$\GL_2(\cO_{F,S})$ of positive determinant at the chosen place,
with
\begin{equation}\label{eq:dim}
                     2r+3s+|S|\le 8 .
\end{equation}
Indeed Borel--Serre \cite[\S6.2]{BSbuild} give virtual
cohomological dimension $2r+3s+|S|-1$ for $\SL_2(\cO_{F,S})$. Each real place contributes a plane, each complex place
a hyperbolic three-space and each finite place in $S$ a tree.
The global rank is one. The projective image of this group has
finite index in the projective image of the indicated general
linear group, since the $S$-units modulo squares are finite and
a matrix of square unit determinant can be rescaled to determinant
one. A torsion-free subgroup of finite index in the special
linear group embeds in the projective quotient. Intersect its image with
$\Gamma$ and use monotonicity of cohomological dimension.
Thus one can invert any six rational primes in $\ZZ$ in the
integral assertion, or any three finite places in $\cO_D$
after inverting two. Theorem~\ref{th:several} gives integral
variants for the two specified cubic fields.

The borderline value eight requires controlling the product of
two degree-four classes. Torsion in the projective group must
be taken into account in the integral result.

\subsection{The extra layer}

In proving Theorem~\ref{th:full} we may assume by
Lemma~\ref{lem:trace} that $\Lambda\subset\SL_2(k)$.
Keep $X,Y,E,U,V,V_2$ from Section~\ref{sec:diagonal}, and put
$T=H_4(X)$, $P=\pi_8 E$ and $W_8=\tau_{\le8}\st E$.

\begin{lemma}\label{lem:eighth}
Choose $a\in H^4(X;T)$ inducing the identity on $H_4$.
For the lift of Lemma~\ref{lem:stable}, the stable adjoint of
the eighth stage is of the form
\[
               \theta q+\iota_8\,\beta_*(a\smile a)
              \quad\text{in }[\st X,W_8].
\]
Here $\theta:\Sigma^6 HV_2\to W_8$ induces $\alpha$ upon truncation,
$\beta:T\otimes T\to P$ is a homomorphism and
$\iota_8:\Sigma^8 HP\to W_8$ is the top layer.
In the cases of Theorem~\ref{th:full} the first summand vanishes
on $X_\Lambda$ with the indicated coefficients.
\end{lemma}

\begin{proof}
First $H_5(X;\QQ)=0$. Indeed $H_4(Y;\QQ)=0$ by the Gysin
calculation of Lemma~\ref{lem:low}, so it suffices to show
injectivity of $e\cap-:H_5(Y;\QQ)\to H_3(Y;\QQ)$.
Represent an element of the kernel over a number field $L$
large enough that the cap product is already zero over $L$.
Adjoin a square root as in that lemma so that all real places
of the extension lie over the chosen place. By Borel--Yang
all real cohomology in degree five over the extension is spanned
by products of an Euler class and a degree-three class.
Each Euler factor pulls back to $e$ up to sign on $Y_L$.
In particular for the extension map $i:Y_L\to Y_{L'}$ and
a class $x\in H_5(Y_L;\QQ)$ with $e\cap x=0$ we have
\[
    \langle e_j\nu_h,i_* x\rangle
                 =\pm\langle i^*\nu_h,e\cap x\rangle=0
\]
for every real and complex place of $L'$. This kills $i_*x$
by duality. The argument takes a filtered union on homology.

K\"unneth now gives $H_8(U)=T\otimes T$. In the notation of
Lemma~\ref{lem:stable}, the fibre of $U\to\Sigma^6 HV_2$
starts in degree eight. Smashing this fibre with $I$ gives
$I\wedge U$, since $HV_2$ is rational and $I$ is rationally
acyclic. Hence $I\wedge U$ starts in degree nine, and
$\pi_8 U\to H_8(U)$ is an isomorphism. Consequently the
degree-six projection and $a\boxtimes a$ give an equivalence
\[
             \tau_{\le8} U\simeq
            \Sigma^6 HV_2\vee\Sigma^8 H(T\otimes T).
\]
The latter component is independent of the choice of $a$ since
$H_7(U)=0$. Freudenthal identifies $P_8 E$ with
$\Omega^\infty W_8$. The proof of Lemma~\ref{lem:stable}
factors the stable second axis through the reduced diagonal
before any truncation. Truncating this factorization gives the
formula.

For the totally real case $q$ vanishes on $X_\Lambda$ by
Lemma~\ref{lem:lattice}. For the local cases, in this paragraph
let $R=\ZZ_{(p)}$ also at $p=3$. Let $J$ be the image
of $H_6(X_\Lambda;R)$ in $V_2$. As in the proof of
Theorem~\ref{th:uniform} this is a free $R$-module of finite
rank and $q$ on this source lifts to $\Sigma^6 HJ$. At odd primes
the cofiber of the degree-six spheres mapping to this spectrum
on a basis, all localized at $p$, has no homotopy through
degree nine, by the first two positive stable stems. Thus the
restriction of $\theta$ to this lattice is detected in degree
six. For primes not dividing $N_F$ this restriction is zero
on $\pi_6$ by the construction of $N_F$ in
Section~\ref{sec:uniform}, which works integrally.
For the unit criterion and the cubic case at $p\ge7$ it is
zero by the calculation of $\alpha_*$ for
Theorem~\ref{th:criterion}. For $D$ at three and five
we use only the vanishing of $\alpha_*$ on the actual
image proved independently in Section~\ref{sec:divide}.
In particular no Hurewicz comparison at three is needed.
\end{proof}

\subsection{Descent and rotations}

Write $\bar Y=B\PSL_2(k)^\delta$.
There is a circle bundle model $\bar\pi:X\to\bar Y$ with
Euler class $\bar e$. Indeed the preimages of the discrete
linear and projective groups in the universal covering Lie
group coincide. The map $X_\Lambda\to X\to\bar Y$ factors
through $B\Gamma$.

\begin{lemma}\label{lem:rotate}
There is a class $\Omega\in H^8(\bar Y;P)$ such that
$\beta_*(a\smile a)=\bar\pi^*\Omega$ and whose restriction to
each conjugate of the
projective rotation group over $k$ vanishes.
\end{lemma}
\begin{proof}
Since $H_1(X)=H_2(X)=0$, the Gysin sequence of $\bar\pi$
gives $H_2(\bar Y)\cong\ZZ$ by the projective Euler number.
Moreover $H_4(\bar Y)$ is torsion by rational comparison with
$Y$ and $H_3(\bar Y)$ is divisible, being a quotient of $V$
by Gysin and perfectness. In the exact sequence
\[
             H_3(\bar Y)\longrightarrow T
             \longrightarrow H_4(\bar Y)\longrightarrow 0
\]
the first image is divisible. Let $T'=T/\operatorname{Div}(T)$.
A divisible torsion group tensors to zero with any torsion group.
Hence $\beta$ descends to $\beta':T'\otimes T'\to P$ and the
quotient map $T\to T'$ factors through $H_4(\bar Y)$.
Choose $b\in H^4(\bar Y;T')$ representing the resulting
homomorphism. For any such choice set
$\Omega=\beta'_*(b\smile b)$. The asserted pullback formula
holds since the two external products with coefficients in
$T'\otimes T'$ agree on $X\wedge X$ by $H_7(U)=0$ and equality
on $H_8(U)$.

Let $C$ be the group of projective rotations over $k$ and
$C_{\rm t}$ its torsion subgroup.
The map $H_3(C_{\rm t})\to H_3(\bar Y)$ is injective.
Indeed on each subgroup of order $m$ the class $\bar e$ is a
generator in degree two. Thus $\bar e^2$ evaluates by a unit
modulo $m$ on a generator of $H_4(BC_m;\ZZ/m)$.
It evaluates to zero on the reductions of integral classes
from $H_4(\bar Y)$, which is torsion. The homology Bockstein
to $H_3(-;\ZZ)[m]$ has kernel precisely the integral reductions
and is an isomorphism on $BC_m$. The image of the degree-three
generator in $H_3(\bar Y)$ therefore has order $m$.
Pass to the filtered union.

Since $H_4(C_{\rm t})=0$, $b|_{C_{\rm t}}$ belongs to
$\Ext^1(H_3(C_{\rm t}),T')$. The map onto this group from
$\Ext^1(H_3(\bar Y),T')$ is surjective by the injection just
proved and $\Ext^2_\ZZ=0$. Correct $b$ by the corresponding
universal coefficient term to arrange $b|_{C_{\rm t}}=0$.

The group $C$ is divisible since all roots of an algebraic
rotation are algebraic. Write $C=C_{\rm t}\oplus D'$ with
$D'$ a rational vector space. By K\"unneth, $H_4(C)$ is
rational and $H_3(C)=H_3(C_{\rm t})\oplus H_3(D')$.
As $T'$ has no nonzero divisible subgroup, $b|_C$ lies in the
$\Ext^1$ term, and the correction makes it a pullback from
$\Ext^1(H_3(D'),T')$. Write $b'$ for this class on $BD'$.

In fact $b'\boxtimes b'=0$. For the free reduced chain complex
$C_*$ of $BD'$ the external product is represented, under
Eilenberg--Zilber, by a composite
\[
 C_*\otimes C_* \longrightarrow T'[4]\otimes C_*
                   \longrightarrow (T'\otimes T')[8].
\]
Here brackets place a group in the indicated homological degree.
The middle complex is acyclic by universal coefficients, since
$T'$ is torsion and the reduced homology of $BD'$ is rational.
The source is bounded below and free, so the first chain map is
chain homotopic to zero. Restricting to the diagonal proves
$\Omega|_C=0$. Inner conjugations
do not affect the conclusion.
\end{proof}

\subsection{Detection above the virtual dimension}

We give the group cohomology argument to include the small
primes that occur as stabilizer orders.

\begin{lemma}\label{lem:vcd}
Suppose $H$ has index $m<\infty$ in $G'$ and
$\mathrm{cd}_{\ZZ} H\le d$. A $\ZZ G'$-module $B$ which is
free as an abelian group and projective on all finite subgroups
has projective dimension at most $d$.
\end{lemma}
\begin{proof}
We recall the tensor induction argument for the finite-index
theorem. Take a length-$d$ projective resolution of $\ZZ$ over
$\ZZ H$. Tensor $m$ copies over $\ZZ$, indexed by the cosets
$G'/H$. The action of $G'$ permutes factors with the graded
signs, acting on a factor by $h$ when $g t_i=t_j h$ for
the chosen representatives $t_i$. This is a finite-length
resolution of $\ZZ$ by K\"unneth. Each term is a summand of
a signed permutation module with finite stabilizers. Indeed
embed the original terms as summands of free modules and
tensor their splittings. A stabilizer of a tensor basis
element injects into the permutation group of the cosets,
since an element acting trivially there and fixing the basis
element would fix a free $H$-basis translate in every factor.

Tensor this resolution over $\ZZ$ with $B$ using the diagonal
action. Each signed permutation summand before taking retracts
gives an induced module from the restriction of $B$ to a finite
stabilizer, possibly twisted by a sign, and is therefore
projective. Thus $B$ has finite projective dimension.
For any free $\ZZ G'$-module $L$, $\Ext^n_{\ZZ G'}(B,L)=0$
for $n>d$. Indeed $L$ is coinduced from a free $H$-module since
the index is finite, and over $H$ one tensors the original
resolution with $B$ to obtain a projective resolution of $B$.
Taking successive free surjections onto any coefficient module
now shifts $\Ext^n_{\ZZ G'}(B,-)$ injectively to arbitrarily
high degrees for $n>d$. Its vanishing proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:full}]
Choose a torsion-free subgroup $H$ of finite index in $\Gamma$
with $\mathrm{cd}_{\ZZ} H\le7$.

Let $\mathcal D$ be the set of fixed points in $\HH^2$ of
nontrivial finite subgroups of $\Gamma$. Each such subgroup
is cyclic and fixes exactly one point. If the set is empty,
$\mathrm{cd}_{\ZZ}\Gamma\le7$ by Lemma~\ref{lem:vcd}.
Otherwise let $B$ be the kernel of the augmentation
$\ZZ[\mathcal D]\to\ZZ$. On every nontrivial finite subgroup
with fixed point $x$, $B$ is free with permuted basis $y-x$
for $y\ne x$, since the action away from $x$ is free.
Hence $B$ has projective dimension at most seven by
Lemma~\ref{lem:vcd}.

We claim that restriction to the point stabilizers detects
$H^8(\Gamma;P)$. To see this, take a free surjection
$L\to P$ over $\ZZ\Gamma$ with kernel $M$. The connecting
map $H^8(\Gamma;P)\to H^9(\Gamma;M)$ is injective, since $L$
is coinduced from $H$. The augmentation sequence now gives
an injection
\[
 H^9(\Gamma;M)\longrightarrow
 \Ext^9_{\ZZ\Gamma}(\ZZ[\mathcal D],M)
          =\prod_{[x]\in\Gamma\backslash\mathcal D}
                      H^9(\Gamma_x;M).
\]
Indeed $\Ext^8_{\ZZ\Gamma}(B,M)=0$. Naturality proves the
claim in degree eight.

Each $\Gamma_x$ lies in a conjugate of $C$ over $k$, since
the fixed point of an elliptic matrix over $k$ has algebraic
coordinates. In fact for a fixed point $a+bi$ use the
matrix with rows $(\sqrt b,a/\sqrt b)$ and $(0,1/\sqrt b)$
sending $i$ there. Lemma~\ref{lem:rotate} and detection now give
$\Omega|_\Gamma=0$. Thus the second summand of
Lemma~\ref{lem:eighth} vanishes on $X_\Lambda$ even integrally.

Finally $X_\Lambda$ is a classifying space for the preimage
$\widehat\Lambda$ of $\Lambda$ in the universal covering group
of $\SL_2(\RR)$. This preimage is torsion-free since finite
subgroups downstairs are conjugate into the rotation circle
whose preimage is a real line. The preimage of $H$ in
$\widehat\Lambda$ is a central extension by an infinite cyclic
group, whether or not $-I\in\Lambda$, and has cohomological dimension at most eight by the
extension spectral sequence. Apply Lemma~\ref{lem:vcd} to
the trivial module for $\widehat\Lambda$. Its integral
cohomological dimension is at most eight.

The null-homotopy at the eighth stage now extends successively
through the Postnikov tower of the indicated target. For $j>8$
the relative obstruction for lifting the homotopy with endpoints
fixed lies in $H^j(X_\Lambda;\pi_j)$, which is zero. Taking
compatible lifts in a tower of fibrations gives a null-homotopy
on the whole source since the tower converges.
Precompose with the normalized derivative and use
Lemma~\ref{lem:collar}.
\end{proof}

\section{Passing to a finite cover}\label{sec:finite}

There is a different way to remove the exceptional primes.
It works for real matrices with transcendental entries as well.
The cost is a finite cover of the source.

\begin{theorem}\label{th:virtual}
Suppose the normalized derivative group $\Lambda$ is finitely
generated. There is a finite-index normal subgroup
$\Lambda_0\triangleleft\Lambda$ such that, for its inverse image
$G_0$ in $G$,
\[
                  P_7 j_{G_0}\simeq * \quad\text{integrally}.
\]
If also $\mathrm{vcd}\,\Lambda\le7$, one can choose $\Lambda_0$ so that
$j_{G_0}\simeq *$ in $\cF_2$ itself.
\end{theorem}

Here and below $P_7j$ denotes postcomposition with the target
truncation. No finite presentation of $\Lambda$ is needed.

\subsection{Making the stable coordinates divisible}

Write $B(L)=K_3^{\rm ind}(L)$ for a field $L$. We record the
congruence argument in detail to keep the small primes.
Related prescriptions of reduction orders in higher $K$-theory
appear in \cite[Theorem~6.1]{Bar} and \cite{Sahu}.

\begin{lemma}\label{lem:congruence}
Let $L$ be a number field, $S$ a finite set of finite places and
$T_L=\SL_2(\cO_{L,S})$. For every positive integer $m$ there is a
normal congruence subgroup $\Delta\subset T_L$ of finite index
such that the image of
\[
 H_3(\Delta)\longrightarrow H_3(\SL(L))
                           \longrightarrow B(L)
\]
lies in $m B(L)$. One can use the kernel of reduction at finitely
many places outside $S$ not dividing $m$.
\end{lemma}
\begin{proof}
For a commutative local ring $A$ the elementary group is $\SL(A)$.
The stable Hurewicz map $K_3(A)\to H_3(\SL(A))$ is onto with
kernel $[-1]K_2(A)$ \cite[IV.1.13 and IV.1.20]{Weibel}.
Over a field this kernel is in the image of Milnor $K_3$, by
Matsumoto's theorem. This defines the second map in the statement.

Take $n=\ell^u$ a prime power exactly dividing $m$ and put
$M=\mu_n^{\otimes2}$. For fields $K$ of characteristic zero there
is a natural injection
\begin{equation}\label{eq:galois}
                  B(K)/n B(K)\hookrightarrow H^1(K,M).
\end{equation}
Indeed the Merkurjev--Suslin exact sequence
\cite[Theorem~3.1]{FM} identifies $B(K)/nB(K)$ with the
kernel of $H^1(K,M)\to K_2(K)[n]$. This is natural under
field extensions and holds also for powers of two. In
particular we may use $n=4$ in
Proposition~\ref{prop:two-diagonal} below.

The group on the left for $K=L$ is finite since $K_3(L)$ is
finitely generated. The coefficient action and cocycles for all
these classes therefore factor through a single finite Galois
group $Q$ over $L$. We may include $L(\mu_n)$ in the extension.
By Chebotarev choose one unramified place
outside the excluded set for each conjugacy class of $Q$, with
Frobenius in that class. The corresponding local restrictions
detect the image of \eqref{eq:galois}. To see this, a class
trivial locally at all these places vanishes on every cyclic
subgroup of $Q$, since inflation from the local decomposition
image is injective in degree one. For a representing cocycle $c$
this means $c(g)\in(g-1)M$ for every $g\in Q$. Hence $c$ vanishes
on the kernel of the action and descends to its image. This
image is cyclic. It is contained in the squares of
$(\ZZ/\ell^u)^\times$, cyclic also for $\ell=2$. The descended
cocycle is a coboundary by applying the condition to a lift of a
generator.

Take $\Delta$ to be the simultaneous reduction kernel, using the
union of all chosen sets for the different prime powers. At a
chosen place $v$ a class in $H_3(\Delta)$ maps to stable homology
over the integers $A_v$ of the completion $L_v$. Choose a
Hurewicz preimage $z_v\in K_3(A_v)$. Its reduction to
$K_3(\kappa(v))$ is zero. Indeed $\Delta$ has trivial reduction,
and Hurewicz over a finite field is an isomorphism since
$K_2(\kappa(v))=0$. Gabber rigidity
\cite[IV.2.10]{Weibel} identifies
$K_3(A_v;\ZZ/n)$ with $K_3(\kappa(v);\ZZ/n)$, as $A_v$ is
complete and $n$ is a unit. Thus $z_v\in nK_3(A_v)$. Its image
in $B(L_v)$ is the restriction of the original stable class in
$B(L)$, by naturality and the description of the Hurewicz kernel.
Consequently the latter class is zero modulo $n$ by the detection
just proved. Combining the prime powers proves the lemma.
\end{proof}

\subsection{Specializing the representation}

\begin{proof}[Proof of Theorem~\ref{th:virtual}]
Choose a finite generating set of $\Lambda$. Its matrix entries
generate a field $\QQ(t_1,\ldots,t_a)(z)\subset\RR$.
Here the $t_i$ form
a transcendence basis and $z$ is separable over the rational
function field. If the entries are already algebraic, use the
constant path below. Otherwise let $P(T,Z)$ be the primitive
polynomial obtained by clearing denominators in the minimal
polynomial of $z$, using a linear polynomial in the trivial
extension case. The generator entries belong to an embedded ring
\[
         A=(\QQ[T,Z]/(P))[b^{-1}]\subset\RR
\]
for a product $b$ of their denominators. The embedding follows
from algebraic independence and Gauss's lemma. Inverses also
have entries in $A$, so $\Lambda\subset\SL_2(A)$ with all its
relations. Since $\partial_ZP(t,z)\ne0$, move $t$ along a short
segment to a rational point and follow the smooth real branch
through $z$, keeping $b$ and $\partial_ZP$ nonzero. This gives a
path of ring maps $A\to\RR$ and thus of representations of
$\Lambda$. At the endpoint $P$ is still nonzero as a polynomial in $Z$
since its derivative there is nonzero. The final entries lie in
one real embedded number field $L$. Choose a finite set $S$ of
finite places including the denominators of the generators.
The endpoint representation $\rho$ lands in $T_L$.
By Lemma~\ref{lem:path} it suffices to control the evaluation
on a congruence subgroup of $T_L$ and then pull back.

The map $V\to K_3(k)\otimes\QQ$ from \eqref{eq:gysin} and
stabilization has kernel $\QQ v_0$. The free coordinates from
$K_3(L)/\tor$ remain independent there by transfer over finite
extensions. Choose lifts $w_i\in V$ of a basis of their image.
The image of $H_3(X_{T_L})$ in $V$ is finitely generated by the
proof of Theorem~\ref{th:uniform}. Its stable coordinates are
integral in this basis, by the stable Hurewicz description.
Hence it lies in a lattice
\[
              L'=\ZZ v_*\oplus\bigoplus_i\ZZ w_i,
              \qquad v_*\in\QQ v_0 ,
\]
after taking a common denominator in the Euler coordinate.
Milnor $K_3(L)$ has torsion image, so by
Lemma~\ref{lem:congruence} the corresponding image for
$X_\Delta$ lies in $\ZZ v_*+mL'$.

Let $J=q_*H_6(X_{T_L})\subset L'\otimes L'$ and let $d$ be the
exponent of $J^{\rm sat}/J$ for the saturation inside this
tensor lattice. Use $d=1$ for the trivial quotient. The integral
cup products of Lemma~\ref{lem:lattice} give
\[
 q_*H_6(X_\Delta)\subset J\cap m(L'\otimes L')
                         \subset mJ^{\rm sat}.
\]
Indeed only the Euler coordinate is unrestricted, and its cup
square evaluates to zero on integral cycles by skew symmetry.
Take $m=2dN_L$ with $N_L$ as in Section~\ref{sec:uniform}.
Then $q$ on $X_\Delta$ lifts to $\Sigma^6 H(2N_L J)$ by universal
coefficients as in the proof of Theorem~\ref{th:uniform}.

In fact $\theta q$ vanishes through degree eight. The restriction
of $\theta$ to $\Sigma^6 H(N_L J)$ vanishes on a wedge of
degree-six spheres associated to a basis, by the choice of $N_L$.
It therefore factors through the cofiber. Through degree eight
this cofiber is a wedge of copies of $\Sigma^8 H(\ZZ/2)$, by
$\pi_1^S=\ZZ/2$ and the long exact sequence. Its truncation
has exponent two. Restricting to $2N_L J$ amounts to
precomposition with multiplication by two after identifying
the lattices, and therefore gives zero.
This proves the seventh-stage assertion by taking
$\Lambda_0=\rho^{-1}(\Delta)$.

If $\mathrm{vcd}\,\Lambda\le7$, intersect $\Lambda_0$ with the
normal core of a torsion-free subgroup of finite index and
cohomological dimension at most seven. This is a subgroup of
the original linear group, irrespective of the kernel of $\rho$.
The remaining term in
Lemma~\ref{lem:eighth} pulls back from $B\Lambda_0$ by
Lemma~\ref{lem:rotate}, since the map at the end of the
path covers the endpoint representation. It vanishes by
dimension. The frame space $X_{\Lambda_0}$ is a classifying space
of cohomological dimension at most eight by the central extension
as in Theorem~\ref{th:full}. The null-homotopy extends to the
whole target. Precompose with $X(G_0)\to X_{\Lambda_0}$ in both
assertions.
\end{proof}

\subsection{Finite-dimensional tests}

\begin{corollary}\label{cor:closed}
A framed smooth one-leaf structure of codimension two on a
connected CW complex of dimension at most seven with finitely
generated fundamental group becomes null in $\cF_2$ on a
connected finite regular cover. This also holds on every
connected closed smooth eight-manifold.
\end{corollary}
\begin{proof}
The classifying map into $X(G)$ pulls back the discrete bundle
and the framing. The bundle reduces to the image of the
fundamental group under its holonomy homomorphism. In dimension at most seven apply
Theorem~\ref{th:virtual} and take the cover corresponding to the
preimage of $\Lambda_0$. The frame pulls back, and nullity
through degree seven suffices.

In dimension eight first orient the manifold by a cover if
necessary. Use the first part of the same proof, including
$m=2dN_L$. On the resulting manifold $M_1$ write
$\varphi:\pi_1 M_1\to\Lambda_0$ for the normalized holonomy.
Work from now on with the endpoint representation
$\rho\varphi:\pi_1M_1\to\Delta\subset\SL_2(L)$.
Pass to a further connected finite cover to make
$\Lambda_1=(\rho\varphi)(\pi_1 M_1)$ torsion-free by Selberg's
lemma, still denoting the cover by $M_1$.
No faithfulness of the specialization is needed. The map now factors
through $X_{\Lambda_1}$ by its flat bundle and transported frame. Only
$\beta_*(a\smile a)$ from Lemma~\ref{lem:eighth} remains.
Its pullback is a class in $H^8(M_1;P)$ with value on the
fundamental class a torsion element $z\in P$, since it comes
from coefficients $T\otimes T$. Evaluation is an isomorphism
by Poincar\'e duality. Pullback to a connected cover of degree
$h$ multiplies the value by $h$.

If $\Lambda_1$ preserves a real line, its evaluation is already
null by Lemma~\ref{lem:trace}. Otherwise it contains a matrix
with an eigenvalue $\lambda$ of infinite order. Indeed if all
eigenvalues were roots of unity, every nonidentity element
would have a nontrivial unipotent power by torsion-freeness.
Two such unipotents with distinct fixed lines have powers whose
product is hyperbolic, by taking the trace in the basis of
these lines. If there are no two distinct lines then the
common one is invariant by conjugation.

We can therefore find $h$ divisible by the order of $z$.
For each required prime power $\ell^u$, adjoin $\lambda$ and
a primitive root $\zeta_\ell$ to $L$. Allow the places above
$S$, the infinite places, those over $\ell$ and the places
where $\lambda$ is not a unit. The elements
$x_j=\lambda^{\ell^j}/\zeta_\ell$ are distinct units outside
this set and none equals one. By the $S$-unit theorem \cite[p.~461]{Unit} only
finitely many $1-x_j$ can also be such units. Thus for some
$j\ge u$ there is a remaining finite place at which
$\lambda^{\ell^j}$ reduces to $\zeta_\ell$. The order of the
reduced eigenvalue is $\ell^{j+1}$. The order of the finite
matrix image of $\Lambda_1$ at this place is consequently
divisible by $\ell^u$. Take the simultaneous image for all the
required primes and use the surjection
$\pi_1(M_1)\to\Lambda_1$ to obtain the desired connected cover.
For $z=0$ take the identity cover.

This kills the eighth stage, hence gives nullity in the full
target by dimension. Passing to the core of the final subgroup
in the original fundamental group gives a regular cover.
\end{proof}

The argument uses top-dimensional duality in the last assertion.
It leaves open the case of a general eight-dimensional complex.
In both dimensions the covering degree can share primes with
the obstruction. Transfer alone therefore gives no conclusion
of nullity on the original base.

\section{One more finite place}\label{sec:nine}

We can improve the arithmetic dimension bound
\eqref{eq:dim}. A ninth-stage argument reduces the problem
to relative cohomology on the base.

\begin{theorem}\label{th:fourplaces}
Suppose the projective derivatives of $G$ are represented
in one positive basis by matrices of positive determinant
in $\GL_2(\cO_{F,S})$, where $F\subset\RR$ is a number field.
For $F=D$ and $|S|\le4$ the map $X(G)\to(\cF_2)_{(p)}$
is null-homotopic at every prime $p\ge5$. In this case the
map to $\cF_2[1/6]$ is also null-homotopic.

More generally, write $(r,s)$ for the signature of $F$.
Suppose $r+s\ge2$, $2r+3s+|S|=9$ and either $|S|\ne1$
or $r>1$. Let $p\ge5$ satisfy
$\QQ(\zeta_p+\zeta_p^{-1})\not\subset F$.
Then the $p$-local conclusion holds if any of the following apply.
\begin{enumerate}
\item $F$ is totally real.
\item $p$ does not divide $N_F$ in Theorem~\ref{th:uniform}.
\item $s=1$, $p\ge7$ and $v_p(c_F)=0$.
\end{enumerate}
\end{theorem}

For example the first general case allows five arbitrary finite
places in any real quadratic field at every prime $p\ge7$.

We first give the topological argument over $k$ at $p\ge5$,
writing $P$ for the upper triangular subgroup of $\SL_2(k)$.
Let $E'$ be the $5$-connected cover of $\cF_2$.

\subsection{A second lift}

The product in Lemma~\ref{lem:product} lifts to $E'$ with
both axes homotopic to the diagonal restriction.
To see this, repeat the lifting construction of
Lemma~\ref{lem:stable} as follows. For a $(j-1)$-connected
target $Z$ with $j=4$ or $5$, the two axes determine
$H^j(X\times X;\pi_jZ)$ since $X\wedge X$ is $5$-connected.
Equality of the axes and the diagonal therefore kills the
obstruction to lifting the product to the $j$-connected cover.
As before use a class from the second projection in degree
$j-1$ to match the first axis and the diagonal. Then use a
class from the first projection to match the first axis with
the second. This changes the first axis and the diagonal in
the same way and leaves the second axis fixed. To see this,
model the cover as the pullback of the based path fibration
on the topological abelian group $K(\pi_jZ,j)$. Addition of
a loop is a fibrewise action, so acting on lifts commutes
with transport along the chosen homotopies up to homotopy. Thus the construction
can be iterated from $j=4$ to $j=5$.

The resulting lift $f':X\to E'$ still factors stably through
the reduced diagonal by the product splitting.
By Freudenthal and Hurewicz,
\[
       (P_9 E')_{(p)}
         \simeq \prod_{i=6}^9 K(A_i,i),\qquad
         A_i=\pi_i E'\otimes R .
\]
Indeed the stabilization map is an isomorphism through degree
ten. Smashing the fibre of the $p$-local sphere unit to $HR$
with $\st E'$ gives a spectrum starting in degree ten, by
the first three stable stems. The truncation through degree
nine is therefore computed in $HR$-modules, where it splits
because $R$ has global dimension one. Fix such a splitting
once on the universal target.

Through degree eight Lemma~\ref{lem:eighth} applies unchanged
with $E'$ in place of $E$. The calculation of $\pi_6$ is
unchanged and only uses the map on degree-six homology. In
particular the first term still vanishes on a source where
the same free lattice argument applies. The other term comes
from a class $\Omega\in H^8(Y;A_8)$ by the linear version of
Lemma~\ref{lem:rotate}, or by pulling back its projective class.

\begin{lemma}\label{lem:relative}
Suppose $\Lambda\subset\SL_2(k)$, $\mathrm{cd}_R\Lambda\le8$,
and the first term $\theta q$ above vanishes on $X_\Lambda$.
If the composite
\begin{equation}\label{eq:relative}
 H^8(Y,BP;A)\longrightarrow H^8(Y;A)
        \longrightarrow H^8(Y_\Lambda;A)
\end{equation}
is zero for $A=A_8,A_9$, then $f'|_{X_\Lambda}$ is null in
$(P_9 E')_{(p)}$ and $f_\Lambda$ is null in $(\cF_2)_{(p)}$.
\end{lemma}
\begin{proof}
Let $D^+$ be the positive diagonal subgroup over $k$. The
map $BD^+\to BP$ is an $R$-homology equivalence by the
unipotent calculation of Section~\ref{sec:cusp} and removal
of the sign of order two. We claim that for $i:X_{D^+}\to X$
one has
\[
                        \st(i\wedge i)=0.
\]

First $i$ is zero on positive rational homology. Work over
a number field $L\subset k$, writing $A_L=D^+\cap\SL_2(L)$.
By the Borel--Yang description in Lemma~\ref{lem:low},
the kernel of multiplication by $e_1$ on $H^*(Y_L;\RR)$
is precisely the ideal $(e_1)$.
Gysin gives $u_0\in H^3(X_L;\RR)$ with $\pi_!u_0=e_1$.
The projection formula shows that $H^*(X_L;\RR)$ is generated
by $u_0$ and pullbacks of the Euler and volume classes. Indeed
for any class with fibre integral $e_1 z$, subtracting
$u_0\pi^*z$ leaves a class from the base.

All Euler classes restrict to zero over $\RR$ on $A_L$ since
the representations preserve a line, which can be oriented
after passage to a subgroup of index at most two. Thus $H_2(A_L;\QQ)$
maps to zero on the base. Consequently on third homology the
map from $X_{A_L}$ to $X_L$ kills the circle transfer and
factors through $H_3(A_L;\QQ)$. This last group is the
exterior cube of the rationalized diagonal, on which the
Weyl element acts by $-1$. On $X_L$ the induced map is homotopic
to the identity. Conjugation on the group and left multiplication
on frames give a functor naturally isomorphic to the identity
on the action groupoid. Thus the degree-three map is zero
as well. This kills all the generators just listed. Take the
filtered union on homology to obtain the rational assertion.

Since the positive Lie diagonal is contractible, the frame
bundle over $BD^+$ is trivial up to homotopy. In the stable
splitting of $BD^+\times S^1$ the circle summand maps trivially
as $\st X$ starts in degree three. The remaining reduced
summands form a rational spectrum $C$. Indeed $D^+$ is a
rational vector space, so its positive homology is rational,
and rationalization is an equivalence on the reduced suspension
spectrum by stable Hurewicz. For the remaining map
$a:C\to\st X$ we have $a_{\QQ}=0$ by the rational homology
calculation. Hence $a\wedge 1_C=0$, which proves the claim
without assuming $a=0$.

It follows that $f'$ is stably zero on $X_{D^+}$, and $q$
vanishes there as well. In the chosen splitting the inclusion
of the eighth layer in the eighth stage is split injective.
Hence the pullback of $\Omega$ to $X_{D^+}$ is zero.
So $\Omega$ restricts to zero on
$BD^+$ since the frame bundle admits a section, and therefore
on $BP$. By \eqref{eq:relative} its restriction to $Y_\Lambda$
is zero. For the remaining class $\eta\in H^9(X;A_9)$ from
the fixed splitting we have $\eta|_{X_{D^+}}=0$ as above.
Consequently $\pi_!\eta$ vanishes on $BD^+$ and $BP$, and
\eqref{eq:relative} kills it on $Y_\Lambda$. Gysin integration
\[
              H^9(X_\Lambda;A_9)\longrightarrow H^8(Y_\Lambda;A_9)
\]
is an isomorphism by the dimension bound. This kills the ninth
stage. As in Theorem~\ref{th:full}, the framed group is a
central extension by $\ZZ$, of $R$-cohomological dimension
at most nine. Hence the null-homotopy extends to the full target.
\end{proof}

\subsection{A relative restriction theorem}

Here we give an arithmetic result in general degree, with
arbitrary coefficients. It applies also when the finite
places do not admit prime generators. The chosen real embedding
is numbered first. As throughout, $k=\RR\cap\overline\QQ$,
$Y=B\SL_2(k)^\delta$ and $R=\ZZ_{(p)}$.
The maps in the following statement use the upper triangular
subgroup $P$ and the embedding $F\subset k$.

\begin{proposition}\label{prop:hecke}
Let $F\subset\RR$ have signature $(r,s)$ with $r+s\ge2$,
and suppose $p\ge5$ and
$\QQ(\zeta_p+\zeta_p^{-1})\not\subset F$. Put
\[
 \Lambda=\SL_2(\cO_{F,S}),\qquad
 t=|S|,\qquad d=2r+3s,\qquad n=d+t-1 .
\]
If $t\ne1$ or $r>1$, then for any constant $R$-module $A$
the composite
\begin{equation}\label{eq:generalrel}
 H^n(Y,BP;A)\longrightarrow H^n(Y;A)
          \longrightarrow H^n(B\Lambda;A)
\end{equation}
is zero.
\end{proposition}

\begin{proof}
The group $\Lambda$ has no elements of order $p$ by the trace
condition. Let $\mathcal T=\prod_{v\in S}\mathcal T_v$ be the
product of the Bruhat--Tits trees. Write $\overline M$ for
the Borel--Serre bordification of $(\HH^2)^r\times(\HH^3)^s$.
We use the pair
\[
 (Z,\partial Z)=E\Lambda\times_\Lambda
         \big((\overline M,\partial\overline M)\times\mathcal T\big).
\]
Thus $Z\simeq B\Lambda$. The boundary components upstairs
are contractible and indexed by $\mathbb P^1(F)$ since the
rational rank is one \cite{BS}. Consequently $\partial Z$
is a disjoint union up to homotopy of classifying spaces
of cusp stabilizers, each conjugate into $P$ in $\SL_2(k)$.
Every class in \eqref{eq:generalrel} therefore has a relative
lift in $H^n(Z,\partial Z;A)$.

\paragraph{The two terms of the filtration.}
Use the cube whose edge at $v$ has endpoints given by the
homothety classes of the lattices
\[
        \cO_v e_1+\cO_v e_2,\qquad
        \mathfrak p_v\cO_v e_1+\cO_v e_2 .
\]
Here $\cO_v$ is the valuation ring of $F_v$. Its faces give
one representative per cell orbit, without inversions.
Indeed $\SL_2(F_v)$ acts transitively on edges preserving
vertex types. The diagonal subgroup $\Lambda$ is dense in
the product of these local groups, by approximation in
$\cO_{F,S}$ and generation by elementary matrices.
For approximation one can use principal powers of the prime
ideals in $S$ for the denominators and then apply the Chinese
remainder theorem.

Filter the pair by tree cells. The first page has
\[
 E_1^{a,b}=
 \prod_{\dim\sigma=a}
 H^b\big(E\Lambda_\sigma\times_{\Lambda_\sigma}
                   (\overline M,\partial\overline M);A\big)
 =\prod_{\dim\sigma=a} H_{d-b}(\Lambda_\sigma;A)
 \ \Longrightarrow\ H^{a+b}(Z,\partial Z;A)
\]
over the representative faces, with stabilizers $\Lambda_\sigma$.

For the duality here, each stabilizer is commensurable with
$\SL_2(\cO_F)$. It has a torsion-free normal subgroup of
index prime to $p$. Indeed $[F(\mu_p):F]>2$. By Chebotarev take
a place outside $S$ of odd unramified residue characteristic
different from $p$ and norm $q\not\equiv\pm1\bmod p$.
The index of the reduction kernel divides $q(q^2-1)$ and the
kernel is torsion-free by the local logarithm.
For this subgroup the Borel pair models a compact oriented
manifold pair. Push its relative fundamental class forward
and divide by the index. The class is independent of the
chosen subgroup by passing to intersections.
Cap product with it gives the stated duality by restriction
and transfer. Indeed cohomology downstairs identifies with
invariants upstairs, homology with coinvariants, and the map
from invariants to coinvariants is an isomorphism since the
order of the covering group is invertible.
The projection formula gives the downstairs duality
up to the invertible degree. Under these dualities restriction
for a finite cover corresponds to homology transfer, and
cohomology transfer to the ordinary homology map. Conjugation
contributes the orientation sign at infinity, in addition
to the sign on the tree cell.

In total degree $n$ only $(a,b)=(t-1,d),(t,d-1)$ occur.
The first term is absent if $t=0$. The second uses the
stabilizer of the full cube,
\[
 H=\left\{\begin{pmatrix}a&b\\c&d\end{pmatrix}
            \in\SL_2(\cO_F): b\in\prod_{v\in S}\mathfrak p_v\right\}.
\]
We claim that the upper-left diagonal characters give
\begin{equation}\label{eq:csp}
                 H_1(H;R)\cong
                 \bigoplus_{v\in S}\kappa(v)^\times\otimes R .
\end{equation}
Indeed $H$ has finite index in $\SL_2(\cO_F)$ and is finitely
generated. By Serre's congruence subgroup theorem
\cite[\S2]{Serre}, since $F$ has at least two archimedean
places including a real one, every finite abelian $p$-quotient
of $H$ factors through a congruence quotient. Enlarge the
level to include every place of $S$. The full group
$\SL_2(\cO_F)$ surjects onto the product of the local special
linear groups at this level by elementary generation over
local rings and the Chinese remainder theorem. The subgroup
$H$ is the full preimage of the indicated local subgroups,
so it surjects onto their product.

Over each local quotient with residue cardinality $q>3$
choose a unit $u$ with $u^2-1$ a unit. Conjugation by
$\operatorname{diag}(u,u^{-1})$ kills both allowed root groups
in the abelianization. Outside $S$ this suffices. At $v\in S$
the upper entries of the upper root group lie in the maximal
ideal. For any $x$ in this ideal the product of the upper
unipotent of parameter $x$ and the lower one of parameter $1$
has lower-diagonal-upper decomposition with diagonal
$(1+x,(1+x)^{-1})$. Thus all principal units disappear too.
Every allowed matrix has unit upper-left entry and admits
this triangular decomposition. The remaining character is
exactly the multiplicative group of the residue field. For
$q\le3$ the group order has only primes two and three.
This proves the claim since the abelianization is finitely
generated and all its finite abelian $p$-quotients have
just been accounted for.
This also computes $H_1(H;A)$ by tensoring with $A$ since
$H_0(H;R)$ is free. If $t=0$ this proves the proposition.

\paragraph{Auxiliary places and correspondences.}
Assume $t\ge2$. For each $w\in S$ choose a totally positive
$\alpha\in F$ with
\[
    (\alpha)=\mathfrak p_w\mathfrak l_1\mathfrak l_2,
    \qquad N\mathfrak l_i\not\equiv-1\bmod p,
\]
where the two auxiliary primes are distinct and outside
$S$ and $p$. This can always be done. In the compositum
of the narrow Hilbert class field and $F(\mu_p)$ take a
lift of the inverse narrow class of $\mathfrak p_w$ under
the Artin map. Write this lift as a product of two elements
neither acting by inversion on $\mu_p$. In choosing the
first cyclotomic component at most two values are excluded
and the image has order greater than two. Apply Chebotarev
to the two elements.

Choose $h\in\SL_2(\cO_F)$ reducing to
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
at $w$ and the identity at all other places of $S$ and
both auxiliary places. Then
\[
             g=\operatorname{diag}(\alpha,1)h
\]
reverses the $w$-edge of the chosen cube and fixes the
endpoints of the other edges. This follows directly on
the two displayed lattices. If $t=1$ and $r>1$, use instead
a single matrix $g=\operatorname{diag}(\alpha,1)$ with
$\alpha$ negative at just one real place other than the
first and $(\alpha)=\mathfrak l_1\mathfrak l_2$. For this,
start with any element of the prescribed signs by weak
approximation and realize the narrow class of its principal
ideal by two primes as above. This $g$ fixes the cube
pointwise and reverses orientation at infinity. At the negative place
the projective action is $z\mapsto\alpha\bar z$ in
upper half-plane coordinates.

In either case put $\Lambda'=\Lambda\cap g^{-1}\Lambda g$.
We have a correspondence of pairs using the two finite
covers $u,v$ from the model for $\Lambda'$ to $(Z,\partial Z)$
given by inclusion and by $g$, respectively. For strict
models replace $E\Lambda$ everywhere by the same free
contractible space for the discrete group generated by
$\Lambda$ and $g$ in $\GL_2(F)$. The maps on the other
factors are the identity and the usual projective action.
Both degrees are
\[
        D_g=(N\mathfrak l_1+1)(N\mathfrak l_2+1)\in R^\times .
\]
Indeed the only added conditions are a line stabilizer
at each auxiliary prime, and each product of local reduction
groups is attained. These degrees are the same on the
corresponding individual face stabilizers. Each face stabilizer
contains the subgroup of $\SL_2(\cO_F)$ congruent to the
identity at all places of $S$, which still surjects at the
auxiliary primes. Hence each representative cell has just
one orbit above it for each cover.

Both maps restrict over each open face to the corresponding
stabilizer covers times the face map. The orientation of
that face enters the identification with the suspended
cohomology of the stabilizer pair. Transfer is the sum
over lifts of simplices, hence commutes with restriction
to the filtration and with these identifications.
The normalized operator $T_g=D_g^{-1}u_!v^*$ preserves the
filtration, as does the underlying correspondence. On
absolute cohomology it fixes every class from $Y$. Indeed
the maps from $\Lambda'$ to $\SL_2(k)$ are conjugate by
$(\det g)^{-1/2}g$ using the first real embedding. Thus the
two pullbacks agree and $u_!u^*=D_g$.

For $t\ge2$ write $T_w$ for this operator at $w$. On
$E_1^{t-1,d}$ it preserves the block of faces with any
fixed set of edge directions. For each such block choose
a direction $w$ in that set. Then $T_w$ acts by $-1$ there,
since the face orientation reverses and the map on $H_0$
has degree factor $D_g$ before normalization.

On $E_1^{t,d-1}$ the summands of \eqref{eq:csp} are preserved
separately. At each $v\ne w$ the two maps on the subgroup
above $H$ give the same character, since $g$ preserves
the two local lattices and their one-dimensional successive
quotient. At $w$ the two characters are inverse, since
$g$ interchanges the successive quotients of the periodic
lattice chain and the determinant is one on $H$.
Under duality the map on $H_1$ is the transfer for the second
inclusion followed by the map for the first, times the
orientation sign. Applying each character and using the
transfer identity gives $-1$ after normalization at $v\ne w$
and $+1$ at $w$. Thus
\[
                 B=\prod_{w\in S}(1+T_w)
\]
in any fixed order kills both terms on the first page,
using $t\ge2$. If $t=1$ and $r>1$, the sign at infinity
gives $-1$ on both terms for the single operator, so use
$B=1+T_g$.

It follows that $B^2$ kills $H^n(Z,\partial Z;A)$ since the
filtration has at most two nonzero quotients there.
On the absolute image in \eqref{eq:generalrel} it is a power
of two. Compatibility with the map from relative to absolute
cohomology now gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fourplaces}]
In the cubic case enlarge $S$ to four places, increasing
the ambient matrix group. The cyclotomic exclusion holds
since $D$ is a non-Galois cubic. In every
case start with $\Lambda=\SL_2(\cO_{F,S})$. It has no
$p$-torsion and has virtual cohomological dimension eight by
Borel--Serre. The congruence kernel at the auxiliary place
of norm $q\not\equiv\pm1\bmod p$ used in the duality
argument is also torsion-free of index prime to $p$ in
$\Lambda$ itself. Thus $\mathrm{cd}_R\Lambda\le8$ by
restriction and transfer with arbitrary coefficients. In each stated case $\theta q$ vanishes
by the argument of Lemma~\ref{lem:eighth}. Concretely, the
degree-six action on the free lattice of actual diagonals
is determined by $(f_\Lambda)_*$ via Hurewicz, so that
the change of lift to $E'$ does not affect this vanishing.
In the cubic case at five we use the degree-six calculation
of Section~\ref{sec:divide}, which uses no ninth-stage input.
Proposition~\ref{prop:hecke} kills \eqref{eq:relative}.
Hence the lift on $X_\Lambda$ to $(P_9 E')_{(p)}$ is null
by Lemma~\ref{lem:relative}.

Enlarge $\Lambda$ to the normalized image of the matrices
in $\GL_2(\cO_{F,S})$ of positive determinant. The index is a power
of two, as in Section~\ref{sec:full}. On the enlarged frame
space, the restriction of each of the four cohomology components
of the universal lift $f'$ to the finite cover is zero. Transfer gives
vanishing of the components on the enlarged space since the
index is a unit. Its $R$-cohomological dimension is still at
most nine by restriction and transfer with arbitrary modules.
Extend the null-homotopy as before and apply
Lemma~\ref{lem:collar}, noting that both signs of a normalized
representative belong to the enlarged group.

For $D$ put $R'=\ZZ[1/6]$. The same stable splitting of
$P_9 E'$ works over $R'$, since the first three positive
stable stems vanish there. Fix such a splitting. Take as
source the framed space for the enlarged arithmetic group.
It has a finite cover of finite CW type. Indeed a
torsion-free congruence subgroup in the special linear
group has a finite classifying space by Borel--Serre
\cite{BSbuild}, and the frame bundle over it is equivalent to
a circle bundle. We can take the cover to be regular by
passing to a finite-index normal subgroup. Cohomology on
the framed space with arbitrary constant $R'$-module
coefficients commutes with localization at every prime
$p\ge5$: this holds on the cover by finite cellular chains,
then downstairs by the covering spectral sequence, since
the deck group is finite.
Each of the four components of the fixed lift vanishes
at every such prime by the proof above, so each vanishes
over $R'$. Here we use the same lift at all primes and
can localize the fixed splitting. Finally the framed group
is torsion-free of integral cohomological dimension at most
nine, as in Theorem~\ref{th:full} with virtual dimension
eight. The null-homotopy extends to $\cF_2[1/6]$.
\end{proof}

\section{Low-dimensional groups and the prime five}\label{sec:five}

The transfer also yields two full-target results without any
restriction to a finite list of primes. For the first we make
no arithmetic or finite generation assumption. In the second
a cusp computation settles some cases at the exceptional
prime five.

\begin{theorem}\label{th:small}
Let $\Lambda$ be the normalized derivative group.
\begin{enumerate}
\item If $p\ge7$ and $\mathrm{cd}_{\ZZ_{(p)}}\Lambda\le5$,
then $j_G$ is null in $(\cF_2)_{(p)}$.
\item Let $F\subset\RR$ be any cubic field with one complex
place. Let $\mathfrak l$ be a finite place
of norm $Q\equiv1\bmod5$. Suppose that in one positive basis
the projective derivatives are represented by matrices in
$\GL_2(\cO_{F,\{\mathfrak l\}})$ of positive determinant.
Then $j_G$ is null in $(\cF_2)_{(p)}$ at every prime $p\ge5$.
\end{enumerate}
\end{theorem}

For instance one may invert the prime $(11,t-9)$ of $D$.
The condition concerns a single place.

\subsection{A cohomological version of the transfer}

\begin{proof}[Proof of Theorem~\ref{th:small}(1)]
Work with $R=\ZZ_{(p)}$. We can use $L=\RR$ in the framed
comparisons of Section~\ref{sec:frames}. Write $\pi_2,\pi_3$
for the corresponding rank-two and rank-three projections and
let $C$ be any $R$-module. For $z\in H^6(\cF_2;C)$, the
connecting map of the Thom pair followed by the inverse Thom
isomorphism gives
\[
 (\pi_2)_! f_{\RR}^*z
     =m_i^2 e\smile \rho_i^*(\pi_3)_!\Phi^*z
                   \quad (i=0,2).
\]
Indeed the connecting maps commute with pullback and
$u_3$ pulls back to $m_i^2e\,u_2$ as in
Lemma~\ref{lem:thom}.
In degree three we also have
$\rho_2^*=4\rho_0^*$ with these arbitrary coefficients.
In fact stabilization from rank three is an isomorphism
on $H_2$ by Matsumoto and on $H_3$ by \cite[Theorem~4.7]{HT3}.
Hence every degree-three class extends to the stable group
by universal coefficients. The tensor-square argument
of Lemma~\ref{lem:four} applies to such a class, since the axes
detect cohomology of the product in degree three by perfectness
and K\"unneth. Block sum adds the two pullbacks and the
conjugations can be absorbed on a trivial line. This directly controls any universal coefficient
extension term.

Consequently $15(\pi_2)_! f_{\RR}^*z=0$, and $15$ is a unit
for $p\ge7$. After restriction to
$\Lambda$, integration in degree six is injective by Gysin
since $H^6(B\Lambda;C)=0$. Thus $f_\Lambda^*z=0$.
In degrees four and five the axes detect cohomology on
$\cF_1\times\cF_1$ since $\cF_1$ is $2$-connected
\cite[Theorem~3.3]{Hurder}. Pull back a class by the
transverse product, then by $(\psi_\Lambda,\psi_\Lambda)$.
Lemma~\ref{lem:product} for the ambient real group gives
$f_\Lambda^*z=2f_\Lambda^*z$ in either degree, so both
lower pullbacks vanish.

Since $\cF_2$ is $3$-connected, its $p$-local sixth stage
is a product of Eilenberg--MacLane spaces in degrees four
through six. Indeed for any $p\ge5$, stabilization is
an isomorphism through degree six by Freudenthal. The
localized stable Hurewicz comparison is an isomorphism
in this range by the first three stable stems, and the
homology spectrum splits as in Section~\ref{sec:nine}. Each projection is a class of the
kind just tested. The central extension defining $X_\Lambda$
has $R$-cohomological dimension at most six, so the
null-homotopy extends as in Theorem~\ref{th:full}.
Lemma~\ref{lem:collar} finishes the proof.
\end{proof}

\subsection{The index from the two cusp degrees}

Let $F\subset\RR$ be a cubic field with one complex place and
$\mathfrak l$ any finite place, of norm $Q$. Write
\[
  \Lambda=\SL_2(\cO_{F,\{\mathfrak l\}}),\qquad
  \widehat\Lambda
  =\left\{(\det A)^{-1/2}A:
      A\in\GL_2(\cO_{F,\{\mathfrak l\}}),\ \det A>0\right\}.
\]
Both groups lie in $\SL_2(k)$. The index
$[\widehat\Lambda:\Lambda]$ is four, by the determinant
modulo squares of $S$-units. Indeed two representatives of
the same normalized element differ by a scalar unit, as their
ratio is a scalar matrix invertible over the ring. Conversely
the positive units are all realized as determinants. By
Dirichlet's theorem they are free of rank two, and $-1$
accounts for the other signs.

Fix an auxiliary prime $\mathfrak m\ne\mathfrak l$ of odd
unramified residue characteristic. Put
\[
  I=N\mathfrak m((N\mathfrak m)^2-1),\qquad
  \Delta=\ker\big(\Lambda\to\SL_2(\cO_F/\mathfrak m)\big).
\]
The index is $I$ by elementary matrices. The group $\Delta$
is torsion-free by the local logarithm. Choose a generator of
$K_3(F)$ modulo torsion and use its rational coordinate class
$\eta_{\QQ}\in H^3(Y_F;\QQ)$ as in Section~\ref{sec:cusp}.
Let $\xi\in V$ project to the corresponding element of
$H_3(Y;\QQ)$ and write $w=v_0\wedgealt\xi$. Here $w\ne0$ by
rational transfer. By the calculation of
Proposition~\ref{prop:cuspdiag}, every rational five-cycle
$z$ over $\SL_2(F)$ satisfies
\begin{equation}\label{eq:pairall}
             q_*T_0z=\pm\langle e\smile\eta_{\QQ},z\rangle w
\end{equation}
with a fixed orientation sign. Indeed the image in $V$ is
in the plane on $v_0,\xi$ by stabilization, so the single
ordered coefficient computed there suffices.

\begin{proposition}\label{prop:oneprime}
For every $\mathfrak l$ and $\mathfrak m$ as above,
\[
 \begin{split}
 \langle e\smile\eta_{\QQ},H_5(B\Delta;\ZZ)\rangle
      &=(Q-1)(I/2)c_F\ZZ ,\\
 q_*H_6(X_\Delta;\ZZ)&=(Q-1)(I/2)c_F\ZZ w .
 \end{split}
\]
In particular the diagonal on $X_{\widehat\Lambda}$ is nonzero.
\end{proposition}

\begin{proof}
Use the pair $(Z,\partial Z)$ in the proof of
Proposition~\ref{prop:hecke} for one tree and the subgroup
$\Delta$. Its quotient graph is still one edge, since the
approximation by elementary matrices there may impose
congruence to the identity at $\mathfrak m$. In particular
$\Delta$ meets each open vertex stabilizer in a dense
subgroup so the vertex stabilizer in $\Delta$ is transitive
on adjacent edges. The two vertex
groups $\Gamma_0,\Gamma_1$ are the principal congruence
subgroups at $\mathfrak m$ in the determinant-one
automorphism groups of
\[
       L_0=\cO_F^2,\qquad L_1=\mathfrak l e_1+\cO_F e_2 .
\]
This follows from the displayed local lattices in that proof.
The edge group $H_\Delta$ is their intersection and has index
$Q+1$ at either vertex. As the action is type preserving,
there are no edge inversions. The action on the product of
the bordification and the tree is free by torsion-freeness,
so the glued quotient pair models $(Z,\partial Z)$.

The vertex and edge pairs are compact oriented manifold
pairs up to homotopy, since their groups are torsion-free.
The edge group has $H^1(H_\Delta;\ZZ)=0$.
In fact it is the subgroup of the group $H$ in
\eqref{eq:csp} congruent to the identity at $\mathfrak m$.
Choose a rational prime $p\ge5$ not dividing
$Q(Q-1)N\mathfrak m$. By Serre's theorem as in
\eqref{eq:csp}, any quotient of order $p$ of $H_\Delta$
would factor through a congruence quotient. The factor at
$\mathfrak m$ is a group of residue characteristic power
order. At $\mathfrak l$ the triangular reduction has
order $Q(Q-1)$ and the reduction kernel also has order
prime to $p$. At the other places the calculation of
\eqref{eq:csp} excludes a quotient of order $p$.
Thus there is no such quotient, which excludes a free
abelian quotient of this finitely generated group. By duality the relative
$H_4$ of the edge is zero. Relative Mayer--Vietoris now
shows that the two vertex fundamental classes generate
$H_5(Z,\partial Z;\ZZ)$ with relation
$(Q+1)(1,-1)$ from the edge. Both maps are coverings
induced by inclusion on the same oriented bordification.

Consider a cusp of either vertex given by a rational line
$U\subset F^2$. The module $L_i\cap U$ is a direct summand of
$L_i$: the quotient is torsion-free over a Dedekind domain
and hence projective. In such a splitting the cusp stabilizer
in $\Gamma_i$ contains all translations with parameter in
\[
         \mathfrak m\Hom_{\cO_F}(L_i/(L_i\cap U),L_i\cap U).
\]
At $\mathfrak l$ these reduce onto all translations of the
residue line, since the modules are locally free and
$\mathfrak l\ne\mathfrak m$. Thus on the adjacent edges
there is one fixed point and one orbit of size $Q$.
Equivalently each vertex cusp has two preimages at the edge,
of degrees $1,Q$. For a given edge cusp these degrees are
complementary. Indeed for its rational line, the fixed
direction is the initial edge of the ray towards that line
in the tree. Exactly one ray from the two endpoints starts
by crossing the chosen edge.

Consequently the edge cusps of type $(1,Q)$ give a bijection
between the two sets of vertex cusps, as do the ones of
type $(Q,1)$. Label the first matching by the identity and
the second by a permutation $\sigma$ of a finite nonempty set.
The relative class with vertex coefficients $(x,y)$ lifts to
absolute homology if and only if there are integers $a_i,b_i$
satisfying
\[
                   a_i+Q b_i=x,\qquad
               -Q a_i-b_{\sigma^{-1}(i)}=y
                         \quad\text{for all }i .
\]
In fact its boundary is represented by $x$ on all boundary
components at the first vertex and $y$ at the second.
Mayer--Vietoris for the boundary says that this vector must
be a sum of differences of the two covering maps on the
edge boundary components. Their fundamental classes give
exactly the columns above, with the induced orientations.

Eliminating $a_i$ gives $Q^2 b_i-b_{\sigma^{-1}(i)}=Qx+y$.
Subtract the minimum from the maximum on both sides
of $Q^2 b_i=Qx+y+b_{\sigma^{-1}(i)}$. Since $\sigma$ permutes the
indices, the range of the $b_i$ on the right is unchanged. Thus
\[
                (Q^2-1)(\max_i b_i-\min_i b_i)=0.
\]
Thus all $b_i$ are equal and so are all $a_i$. Conversely every constant choice
works for its resulting pair. The possible pairs form
\[
               \ZZ(1,-Q)+\ZZ(Q,-1),
        \qquad \{x+y\}=(Q-1)\ZZ .
\]

Each component of $\partial Z$ is a classifying space of
a line stabilizer up to homotopy, as in the proof of
Proposition~\ref{prop:hecke}. Thus $e$ and $\eta_{\QQ}$
vanish there rationally by the invariant line and Weyl inversion as in
Lemma~\ref{lem:split}. Use a relative lift of $e$ multiplied
by $\eta_{\QQ}$. Its value on the first vertex class is
$\pm(I/2)c_F$ by the same boundary integral as in that lemma:
$\Gamma_0$ has projective index $I/2$ since $-1$ is excluded.
The ambiguity of the relative lift pairs to zero since
$\eta_{\QQ}$ vanishes on the cusps. The value on the second
vertex must be the same by the relation $(Q+1)(1,-1)$.
This proves the first formula. Finally
$\mathrm{cd}_{\ZZ}\Delta=5$ by Borel--Serre. Thus all
sixth homology on $X_\Delta$ is obtained by circle transfer
by Gysin. Apply \eqref{eq:pairall} for the second formula.
Its nonzero image factors through $X_{\widehat\Lambda}$.
\end{proof}

\begin{lemma}\label{lem:indices}
For fixed $\mathfrak l$ the greatest common divisor of
the auxiliary indices $I$ above is $24$.
\end{lemma}
\begin{proof}
All are divisible by $24$ since $N\mathfrak m$ is odd.
For any integer $n>1$ and any reduced residue class modulo
$n$ there exist infinitely many rational primes $q$ in
that class admitting a prime of residue degree one in $F$.
Indeed the Galois closure has group $S_3$, and its intersection
with $\QQ(\mu_n)$ is trivial over $\QQ$ or quadratic.
The given cyclotomic automorphism agrees there with either
the identity or a transposition in $S_3$. Both fix a letter.
Apply Chebotarev to the resulting element of the compositum
and discard the finitely many excluded primes. Taking
$q\equiv3\bmod8$ gives $v_2(I)=3$, taking $q\equiv2\bmod9$
gives $v_3(I)=1$, and $q\equiv2\bmod p$ avoids any single
prime $p\ge5$ in $I$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:small}(2)]
Take $p\ge5$, $R=\ZZ_{(p)}$, and choose $I$ prime to $p$.
The cyclotomic exclusion holds since the only possible
degree-three real cyclotomic subfield is cyclic, whereas
$F$ is non-Galois.
The indices from $\Delta$ to $\Lambda$ and to $\widehat\Lambda$
are units in $R$. Transfer for the finite covers of frame
spaces and Proposition~\ref{prop:oneprime} give
\[
 q_*H_6(X_{\widehat\Lambda};R)
 =q_*H_6(X_\Lambda;R)=(Q-1)c_F R w .
\]
By the proof of Theorem~\ref{th:criterion}, $15c_F w$
maps to zero under $\alpha_*$. Since $Q-1\in15R$ in the
stated cases, the entire displayed lattice maps to zero.
As in Theorem~\ref{th:uniform}, universal coefficients lift
$q$ to this actual image lattice, and the map into the
seventh stage is null by detection on a basis.

The framed group for $\widehat\Lambda$ is torsion-free
of cohomological dimension at most six. Indeed this holds
for the central extension of $\Delta$ by $\ZZ$, and one
applies Lemma~\ref{lem:vcd}. Thus nullity extends to the
full localized target, and Lemma~\ref{lem:collar} applies.
\end{proof}

For $F=D$, $p=5$ and $Q\not\equiv1\bmod5$, the same formula
shows why the fifth prime needs more work. Since $c_D$ is
a unit at five, $\Lambda$ realizes the full alternating
lattice. For example take $Q=8$, inverting the unique prime
above two. Full nullity on this one group at five is
equivalent to the assertion of Theorem~\ref{th:main}
at five. Indeed it forces $\alpha_*(w)=0$ by the Hurewicz
comparison, which suffices by Lemmas~\ref{lem:trace}
and~\ref{lem:lattice}. In the other direction use the
dimension bound. The proof in Section~\ref{sec:divide}
thus treats a group for which the cusp degrees alone
do not supply the needed factor.

\section{An integral family}\label{sec:integral}

Increasing the divisibility of the residue cardinality minus
one gives full null-homotopies at once, without any
localization or covering of the given source.

\begin{theorem}\label{th:integral}
Let $F\subset\RR$ be a cubic field with one complex place.
Let $\mathfrak l$ be any prime ideal of $F$ with
\[
                     N\mathfrak l\equiv1\pmod{1440}.
\]
If the projective derivatives of $G$ in one positive basis
are represented by matrices in $\GL_2(\cO_{F,\{\mathfrak l\}})$
of positive determinant, then
\[
                        j_G:X(G)\longrightarrow\cF_2
                     \quad\text{is null-homotopic.}
\]
There are infinitely many such primes in every such field.
If in one positive basis the normalized derivatives lie in
$\SL_2(\cO_{F,\{\mathfrak l\}})$, the modulus $360$ suffices.
\end{theorem}

For instance take $\mathfrak l=(8641,t-6540)$ in $D$.
Here $8641=6\cdot1440+1$ is prime and $6540$ is a
root modulo this prime. For the determinant-one case
$(1801,t-517)$ works, since $1801=5\cdot360+1$ is prime
and $517$ is a root. One can take the entire inverse
image of the indicated projective matrix group under
the projectivized derivative of germs.

\subsection{An integral transfer bound}

\begin{lemma}\label{lem:spin}
Proposition~\ref{prop:15} holds with integral coefficients.
For the lift in Lemma~\ref{lem:stable}, $\alpha_*q_*T_0$
as a map from $H_5(Y;\ZZ)$ to $\pi_6 W$ is killed by $15$.
Here $\alpha_*$ denotes $\pi_6\alpha$ on $V_2$.
\end{lemma}
\begin{proof}
For this proof only let $T$ in rank three denote the
integral transfer by the fundamental class of $\SO(3)$.
This differs from the $p_1$-normalized
$T_3$ of Lemma~\ref{lem:thom} by a factor of two up to sign
when two is inverted. Indeed on $B\mathrm{Spin}(3)$ the
class $p_1$ pulls back to $\pm4c_2$, whereas the cover on
the framing fibre has degree two. Thus the relative generator
mapping to $p_1$ evaluates by $\pm2$ on the cone on the
fundamental class of $\SO(3)$.
Use metric frame bundles, which are equivalent to the
original ones. We use the usual properties of the oriented
homology Gysin map. It commutes with pullback in the base,
the transfers for consecutive bundles compose with the
product fibre orientation, and a map over the same base
of fibre degree $m$ carries the transfer to $m$ times
the other transfer.

Recall one justification for arbitrary CW bases. The top
fibre row in the homology Serre sequence has no outgoing
differentials. Its limiting term is a subgroup of total
homology. The resulting edge map gives the first and third
properties by naturality. For composition one may pull a
cycle back to the setting of a finite subcomplex and replace
that base by a compact oriented manifold with boundary
homotopy equivalent to it, using a regular neighbourhood
of a finite polyhedral model in Euclidean space. For a
manifold pair use the relative Serre sequence and orient
with base first. The edge map agrees with pullback under
Poincar\'e--Lefschetz duality, since the relative top class
transfers to the relative top class and the left cap product
by a base class commutes with transfer.
This proves composition there and hence on each original
cycle. We use the base-first convention throughout the
comparison. On a base cycle of degree $j$ the boundary
after Thom inversion may differ from this transfer by
$(-1)^j$, as for the boundary of a product with a disk.
The sign is common in a fixed source degree and does not
affect any annihilation statement.

Let $W$ be an oriented plane bundle and let $j$ send
its circle of frames to the frames of $\mathbf 1\oplus W$
by adjoining the positive unit first. Write $T_W$ for circle
transfer and $T_{\mathbf 1\oplus W}$ for three-frame transfer.
We claim
\begin{equation}\label{eq:north}
             2 j_* T_W=T_{\mathbf 1\oplus W}(e(W)\cap-).
\end{equation}
Indeed factor the latter frame bundle as the unit sphere
bundle $\sigma:S(\mathbf 1\oplus W)\to B$ followed in the
transfer by the circle of tangent frames on the spheres.
Orient $\SO(3)$ by this factorization. The two pole
sections satisfy
\[
         (s_+)_*-(s_-)_*=T_\sigma(e(W)\cap-).
\]
Both sides have zero projection under $\sigma_*$.
Collapse the negative section. Stereographic coordinates
identify the quotient with the Thom space of $W$, preserving
the given orientation at the positive pole. Under Thom
isomorphism the positive section induces $e(W)\cap-$ by
the zero-section formula, and $T_\sigma$ induces the identity
by the fibre orientation. Thus both sides agree in relative
homology. Their difference lies in the image of $(s_-)_*$,
on which $\sigma_*$ is injective.
Circle transfer on the two sections gives opposite signs:
the frame maps are $(1,U_1,U_2)$ and $(-1,U_1,-U_2)$,
homotopic by a constant right rotation joined to the identity.
The second map reverses the circle orientation. This proves
\eqref{eq:north} with no division by two.

The homotopies of Lemma~\ref{lem:product} are integral.
For the block representation use \eqref{eq:north} with the
standard plane $W$. For the symmetric square the compact
circle fixes a line and acts with weight two on its complement.
Thus the frame map first squares the circle into the frame
circle of $W^{\otimes_\CC 2}$, viewing $W$ as a complex line,
then adjoins the unit on the fixed line. In an oriented basis
proportional to $(e_1^2+e_2^2,e_1^2-e_2^2,2e_1e_2)$ this is
the ordinary positive double angle. The displayed triple
has determinant $+4$ relative to $(e_1^2,e_1e_2,e_2^2)$.
These descriptions agree
with the original frame maps up to constant changes of positive
basis. The degree two of the first map gives precisely the
factor two on the left of \eqref{eq:north}, and the Euler
class on the right is $2e(W)$. Consequently
\[
 \begin{split}
     2 f_*T_0z&=\Phi_*T\rho_{0*}(e\cap z),\\
       f_*T_0z&=2\Phi_*T\rho_{2*}(e\cap z).
 \end{split}
\]
The tensor-square calculation in Lemma~\ref{lem:four}
has coefficient $+4$. Substituting in the second equality
and then using the first gives $f_*T_0z=16f_*T_0z$, hence
$15f_*T_0z=0$ integrally.

Return to the spectrum $W$ of Section~\ref{sec:diagonal}.
Freudenthal and the definition of $E$ give
\[
      \pi_6 W=\pi_6(\st E)\cong\pi_6 E
       \cong\pi_6\cF_2\cong\pi_6(\st\cF_2).
\]
Compose with stable Hurewicz to $H_6(\cF_2)$.
By naturality it sends $\alpha_*q_*x$ to $f_*x$ on
integral sixth homology. Indeed the sixth Hurewicz map
on $\Sigma^6 HV_2$ is an isomorphism and truncation at seven
preserves sixth homology.
The kernel of the comparison is killed by four. Indeed it is an image of
$\pi_6(I\wedge\st\cF_2)$ with $I$ the fibre of the sphere
unit to $H\ZZ$. Only the layers $\pi_1 I=\pi_2 I=\ZZ/2$
can contribute since $\st\cF_2$ starts in degree four
and the remaining layers start in degree $3+4=7$ after smashing.
This is an extension of subquotients killed by two.
Thus $\alpha_*q_*T_0$ is killed by $60$.

We improve this last bound at two. Work locally at two
through the rest of this proof and use $R_2=\ZZ_{(2)}$.
Let $\xi$ be the usual plane over $Y$ and put
$D_\xi=\Sigma^{-1}\st\mathrm{Th}(\xi)$, so that
the boundary map $\partial_\xi:D_\xi\to\st X_+$
induces $T_0$ under the Thom isomorphism up to that sign. Here a subscript
$+$ adds a disjoint basepoint. We use reduced suspension
spectra for the Thom spaces and the evaluation target.

First the stable Hurewicz map
\[
                 \pi_6 D_\xi\longrightarrow
                 H_6(D_\xi;R_2)=H_5(Y;R_2)
\]
is onto. Compare $D_\xi$ with $D_{\rm top}$ for the
universal plane over $B\SO(2)$. The base map is an
isomorphism in mod-two homology through degree three
by Lemma~\ref{lem:low} and its proof. It is onto in
degree four since $e^2$ restricts nontrivially modulo
two to the central subgroup of order two. Therefore the
cofiber $K$ of the Thom spectrum map has vanishing
mod-two homology through degree five. The same holds with
any finite abelian two-group coefficients by the exact
sequences of coefficients. Write $C$ for the cofiber of
the localized sphere unit into $HR_2$. It starts in
degree two and its homotopy groups through degree seven
are finite two-groups, by the low stable stems.
In the homological Atiyah--Hirzebruch spectral sequence
all $H_i(K;\pi_j C)$ with $i+j=7$ vanish. Indeed $K$
is connective with no cells below degree one and for
$0\le i\le5$ the finite coefficient calculation applies.
We need no vanishing with $R_2$ coefficients in this range.
Thus $\pi_7(C\wedge K)=0$ and
\[
        \pi_6(C\wedge D_\xi)\longrightarrow
        \pi_6(C\wedge D_{\rm top})
\]
is injective. The natural map from $H_6(D_\xi;R_2)$
to the first group is zero since $H_6(D_{\rm top};R_2)=0$.
This proves surjectivity by the cofiber sequence of the unit.

For the spin group in dimension three take the homotopy pullback
\[
    B'=Y_{3,k}\times^h_{B\SO(3)}B\mathrm{Spin}(3),
    \qquad \pi:B'\to Y_{3,k}.
\]
Then $H_1(B';R_2)=H_2(B';R_2)=0$. Indeed $Y_{3,k}$ has
zero first homology and second homology $K_2(k)=\ZZ/2$
by Matsumoto's theorem and the proof of Lemma~\ref{lem:low}.
In the homology spectral sequence of the central double
cover, with fibre $B(\ZZ/2)$, the differential from $(2,0)$
to $(0,1)$ is an isomorphism. It is evaluation of $w_2$,
nonzero since on the block plane this class is the
reduction of the primitive Euler class. The terms $(0,2)$
and $(1,1)$ vanish as well.

Let $\mathcal H$ be the real four-plane on $B'$ from
left multiplication by the unit quaternions, with
$Q'=\Sigma^{-1}\st\mathrm{Th}(\mathcal H)$.
The spin lift $\widehat\rho_2:Y\to B'$ exists because
a rotation through $\theta$ acts by the double angle in
the symmetric square, hence lifts on the compact reduction
to $\exp(i\theta)$. More precisely the real Lie group
map induces zero from $\ZZ$ to $\ZZ/2$ on fundamental
groups. Take its unique lift to the universal covering
group of $\SL_3(\RR)$ preserving the identity. This fixes
the bundle identification used in the pullback and agrees
on the maximal compact groups with the stated lift.
Left multiplication in coordinates
$z_1+z_2j$ acts by the same angle on each coordinate, so
$\widehat\rho_2^*\mathcal H=\xi\oplus\xi$ as oriented bundles.
There is a stable factorization
\[
  f\,\partial_\xi\simeq g r,\qquad
  D_\xi\xrightarrow{r} Q'\xrightarrow{g}\st\cF_2 .
\]
Here $r$ is induced by including the first plane on disk
and sphere pairs. For $g$ take the sphere boundary, the
map of spin frames to oriented frames, then $\Phi$.
On the sphere of the first plane this is the frame map
$A_2$ followed by $\Phi$, by the same rotation description.
Use naturality of the boundary and Lemma~\ref{lem:product}.
On homology, in Thom coordinates, we obtain
\[
       r_*z=(\widehat\rho_2)_*(e\cap z),\qquad
       g_*y=2\Phi_*T\pi_*y
\]
up to orientation signs. The first formula uses the Euler
class of the other plane and the second uses the covering
of degree two on each framing fibre.

Let $\overline Q'$ be the cofiber of the bottom fibre
$\Sigma^3\mathbb S\to Q'$. By the Thom isomorphism and the
vanishing just proved, its homology below six is zero.
The stable Hurewicz theorem identifies
$\pi_6\overline Q'$ with $H_3(B';R_2)$.
Since $\cF_2$ is $3$-connected, $g$ factors through
$\overline Q'$. Choose one factorization, inducing
\[
         \delta:H_3(B';R_2)\longrightarrow\pi_6\st\cF_2 .
\]
Given $z\in H_5(Y;R_2)$ take a stable lift in $\pi_6 D_\xi$
as above. Applying the factorization and then the description
of $f$ in Lemma~\ref{lem:stable} gives
\[
      \alpha_*q_*T_0 z=\pm\delta((\widehat\rho_2)_*x),
                                  \qquad x=e\cap z .
\]
Indeed the map to $\Sigma^6HV_2$ on the stable lift is
determined by its homology class, and the same holds for
the map to $\overline Q'$ in that degree.

By Lemma~\ref{lem:low}, $H_3(Y;R_2)$ is divisible.
Choose $x'$ with $4x'=x$ and set $y=(\widehat\rho_2)_*x'$.
Then $4y=(\widehat\rho_2)_*x$ and by Lemma~\ref{lem:four}
\[
       \pi_* y=(\rho_2)_*x'=4(\rho_0)_*x'=(\rho_0)_*x .
\]
Thus the Hurewicz image of $\delta(y)$ is
$\pm2\Phi_*T(\rho_0)_*x=\pm4f_*T_0z$, which vanishes
at two by the integral calculation above. The kernel bound
gives $4\delta(y)=0$, as required. Combining with the
bound $60$ proves the bound $15$ integrally. Indeed on an
integral $z$ we have computed the localization of the same
map, so its value has order dividing $60$ and zero two-part.
\end{proof}

\subsection{A uniform modulus}

\begin{proof}[Proof of Theorem~\ref{th:integral}]
Keep the notation of Proposition~\ref{prop:oneprime}.
For every auxiliary $\mathfrak m$, the split cycle in
Lemma~\ref{lem:split} obtained from $\Gamma_0$ can be
taken integrally with $d=I/2$. Indeed $BP\to BF^\times$ induces an integral homology
isomorphism by the argument of Lemma~\ref{lem:split}:
$4^j-1$ acts invertibly on $\bigwedge^j_\QQ F$ for $j>0$. Each cusp group maps
in the diagonal to units congruent to one modulo $\mathfrak m$,
by the characteristic polynomial. This subgroup is torsion-free
of rank at most one, so the degree-four cusp class dies
integrally in $BP$ over $F$. The exact sequence of
$(Y_F,BP)$ gives a lift $Z_0\in H_5(Y_F;\ZZ)$. Changing
the lift adds a class from $BP$, on which the rational
pairing is zero. The volume integral and
\eqref{eq:pairall} give
\[
       q_*T_0 Z_0=\pm(I/2)c_F w .
\]
Lemma~\ref{lem:spin} kills this value under $15\alpha_*$.
Taking the greatest common divisor over $\mathfrak m$ by
Lemma~\ref{lem:indices} gives
\[
                         \alpha_*(180c_F w)=0 .
\]
All these multiples lie in the same rational line of $V_2$.
This argument takes integer linear combinations before
applying $\alpha_*$ and does not divide in its target.
It also gives $12c_F\in\ZZ$. Indeed $\eta_{\QQ}$ is the
rationalization of an integral class by the stable Hurewicz
description of $H_3(\SL(F))$ and universal coefficients:
the Hurewicz kernel is killed by two, so a coordinate on
$K_3(F)$ modulo torsion descends integrally. Thus
$(I/2)c_F$ is integral for each auxiliary choice.

On the other hand, transfer to $\Delta$ on the frame spaces
has degree $I$ from $\Lambda$ and $4I$ from $\widehat\Lambda$.
By Proposition~\ref{prop:oneprime} and unique divisibility in
$V_2$ we get
\[
 q_*H_6(X_\Lambda;\ZZ)\ \subseteq\ \frac{Q-1}{2}c_F\ZZ w,
 \qquad
 q_*H_6(X_{\widehat\Lambda};\ZZ)\ \subseteq\ \frac{Q-1}{8}c_F\ZZ w .
\]
For the stated congruences these lattices lie in
$180c_F\ZZ w$. Lifting $q$ to this free lattice by universal
coefficients as in Theorem~\ref{th:uniform} proves integral
nullity through degree seven. In detail, the restriction of
$\alpha$ to its suspended Eilenberg--MacLane spectrum is zero
because it is zero on the generator in degree six and the
cofiber of the generating sphere is $7$-connected. This
works at two and three without splitting the target. The dimension bound at the
end of the proof of Theorem~\ref{th:small}(2) is integral
and gives nullity in the full target. Apply
Lemma~\ref{lem:collar} and note that both signs of a
normalized representative belong to $\widehat\Lambda$.
Finally the Chebotarev argument of Lemma~\ref{lem:indices}
with residue class one supplies infinitely many places.
\end{proof}

\begin{corollary}\label{cor:order}
Let $\mathfrak l$ be arbitrary. If the normalized derivatives
in one positive basis lie in $\widehat\Lambda$, let $m$
be the order of their image in $\widehat\Lambda/\Lambda$.
Then $m=1,2$ or $4$, and the lift of $P_7j_G$ constructed
above has order dividing
\[
            \frac{360m}{\gcd(360m,Q-1)} .
\]
In particular the full map is null in the localized target
at any prime not dividing this integer.
\end{corollary}

\begin{proof}
Use the preimage of this determinant subgroup in
$\widehat\Lambda$. Its index over $\Delta$ is $mI$.
Transfer places its sixth diagonal in
$\frac{Q-1}{2m}c_F\ZZ w$. Multiplication by the displayed
integer sends this lattice into $180c_F\ZZ w$.
The same free lattice argument therefore kills the multiple
of the lift. After localization the dimension bound applies
to the preimage and hence gives the assertion for $G$ by
precomposition.
\end{proof}

For instance without further information on determinants,
$Q\equiv1\bmod32$ suffices at two and $Q\equiv1\bmod9$
suffices at three. These are sufficient congruences.
We do not claim they are optimal.

\section{Euler classes from fixed tori}\label{sec:tori}

We give a second method for producing the Euler part of
the diagonal. It works even when the coefficient prime
divides $15$. First we show how to realize a full lattice.
In Section~\ref{sec:divide} we change fields so as to realize
all its rational multiples.

A related use of fixed points on arithmetic quotients occurs
in the preprint of Hisato Matsukawa and Nakano Ryunosuke
\cite[Theorem~14.12, \S17 and Appendix~A]{MR}.
They use a formula over totally imaginary fields in their
approach to special values. Here we use a compact quaternionic
quotient split at infinity and keep the Euler classes of
the real planes. The argument below is independent of the
special-value assertions in that paper.

Let $p$ be odd, $R=\ZZ_{(p)}$, and recall $k=\RR\cap\overline\QQ$,
$Y=B\SL_2(k)^\delta$. Write $\mathcal J_p$ for the image
\[
 H_5(Y;R)\xrightarrow{e\cap-}H_3(Y;R)
      \xrightarrow{\rm st} K_3(k)\otimes\QQ .
\]
The last map uses the rational stable Hurewicz isomorphism.

\begin{proposition}\label{prop:fixed}
Let $F\subset k$ be a number field containing
$\zeta_p+\zeta_p^{-1}$. If $K_2(\cO_F)[p]=0$, then
$\mathcal J_p$ contains the image of $K_3(F)\otimes R$.
\end{proposition}

\subsection{Arithmetic input}

Write $(r,s)$ for the signature of $F$. We may assume $s>0$.
Put $P=F(\zeta_p)$, a quadratic extension. A bar denotes the
involution of $P/F$. Let $p^a$ be the order of the $p$-primary
roots of unity in $P$. Choose a generator $\eta$ and put
$\zeta=\eta^{p^{a-1}}$. Complex conjugation at the chosen
real embedding gives the involution. Set
\[
 T=\{t\in\cO_P^\times:t\bar t=1\},\qquad T_f=T/T_{\tor}.
\]
For each complex place of $F$, choose one extension
$w_j:P\to\CC$ of an embedding representing it, in a fixed
order $j=1,\ldots,s$. The map
$t\mapsto(\log|w_j(t)|)_j$ identifies $T_f$ with a full
lattice in $\RR^s$. Indeed the norm contains the squares
of the base units, and the kernel on logarithmic spaces has
one coordinate per complex place and none per real place.
Choose $\tau_1,\ldots,\tau_s\in T$ giving a positively
oriented basis.

Two facts will be used in counting components:
\begin{equation}\label{eq:ratio}
  v_p(h_P/h_F)=0,\qquad
  \text{no place over $p$ splits in }P/F ,
\end{equation}
where $h$ denotes the ordinary class number.
Use the second case of Keune's sequence
\cite[Theorem~6.2]{BG}, with $P=F(\zeta_p)\ne F$
\[
 0\to(\mu_p\otimes\mathrm{Cl}(\cO_P[1/p]))_{\mathrm{Gal}(P/F)}
 \to K_2(\cO_F)/p\to\bigoplus_{v\mid p}\mu_p(F_v)\to 0.
\]
The term $K_2(\cO_F)/p$ vanishes by finiteness and hypothesis.
This excludes splitting, so the primes inverted in $P$
are fixed by the involution. Thus inversion of these primes
does not change the minus part of the $p$-class group.
That part vanishes by the left term, as the involution
acts by $-1$ on $\mu_p$. The plus part is the $p$-class
group of $F$ by extension and norm. This proves \eqref{eq:ratio}.

Put $G_\infty=\SL(\cO_F)$. We have
\begin{equation}\label{eq:stK}
 H_2(G_\infty;R)=0,\qquad
 H_3(G_\infty;R)\simeq K_3(\cO_F)\otimes R
            \simeq R^s\oplus\ZZ/p^a .
\end{equation}
Indeed $G_\infty$ is elementary by Bass--Milnor--Serre
\cite[III, Example~1.3.6]{Weibel}, so use $K_2$ in degree two
and \cite[IV, Corollary~1.20]{Weibel} in degree three.
The last assertion follows from \cite[VI, Theorem~8.2]{Weibel}.
The torsion at $p$ is measured by the invariants of the
square of the cyclotomic character. For odd $p$ the square
roots of one modulo any $p$-power are precisely $\pm1$,
and the character image contains $-1$. Thus the invariants
have order exactly $p^a$ by the definition of $P$.
Also $K_3(\cO_F)\to K_3(F)$ is an isomorphism by localization
as in Section~\ref{sec:rankstable}.

\subsection{The compact quotient}

Choose two distinct finite primes $\mathfrak l_1,\mathfrak l_2$
away from $2p$, inert in $P/F$, with
\[
 q=N\mathfrak l_1,\quad v_p(q+1)=a,\quad
 \ell-1>2[F:\QQ]\quad(\ell\text{ the residue characteristic at }
                     \mathfrak l_1).
\]
By Chebotarev one may prescribe $-1+p^a$ modulo $p^{a+1}$:
the cyclotomic image over $P$ contains all $1+p^a j$ at
that level by maximality of $a$, and complex conjugation
provides $-1$.

Let $B$ be the quaternion algebra over $F$ ramified exactly
at these two primes, and $\mathcal A$ a maximal order.
Then $B$ is a division algebra split at infinity.
The norm-one group $\Gamma=\mathcal A^1$ acts cocompactly
on $X_\infty=(\HH^2)^r\times(\HH^3)^s$
\cite[Main Theorem~38.4.3]{Voight}.
We use the following optimal embedding count. Write $S$
for an order with $\cO_F[\zeta]\subseteq S\subseteq\cO_P$.
Count embeddings $\iota:P\to B$ with
$\iota^{-1}(\mathcal A)=S$. Then
\begin{equation}\label{eq:opt}
  \#\big(\operatorname{Emb}_{\rm opt}(S,\mathcal A)/
                         \mathcal A^\times\big)
          =4h(S)/h_F,\qquad h(S)=|\operatorname{Pic}(S)|.
\end{equation}
In fact $P$ embeds by the local criterion and all the orders
are maximal away from $p$ by the discriminant
$(\zeta-\zeta^{-1})^2$. Local counts are one at split places
of $B$ and two at both ramified places by
\cite[Proposition~30.5.3]{Voight}. There is no optimal
selectivity. For a maximal order the Eichler-order criterion
requires $B$ unramified at all finite places as a necessary
condition for selectivity, independently of the conductor
of $S$ \cite[Main Theorem~31.1.7 and Proposition~31.2.1(b)]{Voight}.
Now apply \cite[Corollary~31.1.10]{Voight}. The ideal
class number of $\mathcal A$ is $h_F$ by the norm theorem
\cite[Theorem~28.4.5]{Voight}, since the local norms of
maximal order units are surjective and there are no sign
restrictions. In particular one can take $S=\cO_P$.

Reduction at $\mathfrak l_1$ maps $\Gamma$ to the cyclic
norm-one subgroup of $\FF_{q^2}^\times$ of order $q+1$
\cite[\S\S13.3--13.4]{Voight}. Denote the image by $Q$ and the
kernel by $\Gamma'$. The kernel is torsion-free: locally it
is contained in a pro-$\ell$ group, and an element of order
$\ell$ would give a primitive $\ell$th root of unity of
degree at most two over $F$, contrary to our choice.
By \eqref{eq:opt} the group $\Gamma$ contains a copy
of $\langle\eta\rangle$. Thus $v_p(|Q|)=a$.

Let $C\subset Q$ be the subgroup of order $p$ and
$\Gamma_C$ its preimage. Put $M=\Gamma'\backslash X_\infty$,
a closed oriented manifold. We will evaluate on $M$ the product
\begin{equation}\label{eq:fixedint}
       I=\left\langle\prod_{v\ {\rm real}}e_v\,
               \prod_{j=1}^s\rho^* b_j,[M]\right\rangle .
\end{equation}
Here $e_v$ is the Euler class of the standard plane from a
splitting at $v$, and $\rho:\Gamma\to G_\infty$ is left
multiplication on $\mathcal A$, of determinant one, with
a trivial projective summand added to make the module free.
The classes $b_j\in H^3(G_\infty;R)$ will be chosen below.
The product extends to the Borel construction $M_C$ by
restriction from $\Gamma$, since $M_C\simeq B\Gamma_C$.
The latter follows by inserting the contractible factor
$X_\infty$ and taking the free $\Gamma'$-quotient first.

\subsection{A basis of degree-three classes}

For a finite field of order $b$ with $v_p(b-1)=a$, choose
a character $\lambda:\FF_b^\times\to\ZZ/p^a$ sending a
specified generator of the $p$-part to one. Write $x$ for
its mod-$p$ reduction and $u$ for the mod-$p$ reduction of
the integral Chern class of $\exp(2\pi i\lambda/p^a)$.
Both restrict to generators on the $p$-part in their
respective degrees. This definition of $u$ is important
when $a>1$.

In $\GL_m(\FF_b)$ take the transfer of $xu$ from the
stabilizer of a line, using the character on that line.
These classes are compatible under stabilization. In the
Mackey formula the lines in the old hyperplane give the
previous transfer. On any other line the stabilizer in
the old group fixes its vector with last coordinate one.
Thus the scalar character there is trivial. This defines
a stable class with $\FF_p$ coefficients, since homology
commutes with the union and cohomology over a field is
its dual. On
\[
        t\longmapsto\operatorname{diag}(t,t,t^{-1},t^{-1},1,\ldots,1)
\]
its restriction is $4xu$. Indeed restrict to the cyclic
$p$-part, which detects cohomology by transfer.
All nonfixed lines have trivial stabilizer there since
the three weights are distinct on each nonidentity element.
The two nontrivial eigenspaces each give $b+1\equiv2\bmod p$
lines, and inversion negates both factors. This computation
also works without the trivial summand.

Choose $s+1$ distinct primes $\mathfrak q_i$ of $F$ split
in $P$, away from $p$ and the ramified primes of $B$,
with primes $\mathfrak Q_i$ above them in $P$ and common
residue fields of orders $b_i$ for each pair. Require
\begin{equation}\label{eq:prescribe}
 \eta^{(b_i-1)/p}\equiv\zeta,\qquad
 \tau_j^{(b_i-1)/p}\equiv\zeta^{\delta_{ij}}
       \pmod{\mathfrak Q_i}
       \quad(0\le i\le s,\ 1\le j\le s).
\end{equation}
In fact $T/T^p\to P^\times/P^{\times p}$ is injective:
a $p$th root of a norm-one unit is a unit and its norm
is a $p$th root of unity in the real field $F$, hence one.
Thus $\eta,\tau_1,\ldots,\tau_s$ are independent modulo
$p$th powers. Apply Kummer theory and Chebotarev over $P$
with the indicated Frobenius values. We can choose primes
of absolute residue degree one since the other primes have
Dirichlet density zero. This ensures splitting over $F$. We exclude the primes over
previously used places at each choice.
The first congruence gives $(b_i-1)/p^a\equiv1\bmod p$,
in particular $v_p(b_i-1)=a$.
Normalize the character at $i$ by the reduction of $\eta$.
Raising to $(b_i-1)/p$ reads its mod-$p$ coordinate in
the basis $\zeta$. Thus $x_i$ takes the values $1,\delta_{ij}$
on $\eta,\tau_j$, respectively. In particular
$\lambda'_j=x_j-x_0$ on $T$ factors through $T_f$ and is
dual to $\tau_j$ modulo $p$.

Pull the stable classes back to $G_\infty$ by reduction
at $\mathfrak q_i$ and call the resulting classes $f_i$.
For an embedding counted in \eqref{eq:opt} put
$T_S=S^\times\cap T$. The restriction of $\rho$ to
$\iota(T_S)$ reduces to the diagonal representation just
computed, up to conjugacy. Indeed $S$ is maximal there and
the two idempotents of the split quadratic algebra act by
projections onto the two rows in the regular module of
$M_2$. The characters on these rows are reduction at
$\mathfrak Q_i$ and its inverse.

Take first $S=\cO_P$. All $\rho^* f_i$ restrict to
the same nonzero class $4xu$ on $\langle\eta\rangle$.
Since $H_2(\langle\eta\rangle;\ZZ)=0$, this detects the
image of integral third homology with $R$ coefficients.
The image generates the entire cyclic torsion group in
\eqref{eq:stK}, since a proper subgroup would reduce to
zero modulo $p$ in $H_3(G_\infty;R)$.
Consequently $f_j-f_0$ annihilates this torsion and lifts
by universal coefficients and \eqref{eq:stK} to
$b_j\in H^3(G_\infty;R)$.

For any of the orders $S$ and any torsion-free finite-index
subgroup $L\subset T_S$, the restriction along multiplication
and $\iota$ now satisfies
\begin{equation}\label{eq:resttor}
 (\rho^*b_j\bmod p)|_{\langle\zeta\rangle\times L}
                       =4u_C\,\lambda'_j|_L .
\end{equation}
Here $u_C$ is the degree-two generator for which $\zeta$
corresponds to $\exp(2\pi i/p)$. Indeed all the Chern classes
restrict to this generator on the cyclic factor by the choice
of $\lambda$. Their restrictions to $L$ vanish since the
integral Chern classes are torsion and the cohomology of
$L$ is torsion-free. There is no mixed term by additivity
of the first Chern class for tensor products of characters.

\subsection{Localization and orientations}

A point $\Gamma' x\in M$ is fixed by $C$ exactly when
the stabilizer in $\Gamma_C$ of $x$ maps isomorphically
onto $C$. It always maps injectively since $\Gamma'$ acts
freely. Every subgroup $H$ of order $p$ in $\Gamma$ is of
the form $\iota(\langle\zeta\rangle)$ for exactly two
embeddings as above. Indeed a generator gives a primitive
$p$th root and the prescribed reduced trace
$\zeta+\zeta^{-1}$ picks out one inverse pair in $H$.
The normalizer of $H$ in $\Gamma$ equals its centralizer:
$Q$ is abelian and $H$ maps injectively into it. Thus the
normalizer is $\iota(T_S)$ by the quadratic centralizer
in $B$, with $S=\iota^{-1}(\mathcal A)$. In particular
the inverse pair of embeddings cannot be conjugate in
$\Gamma$ since $p$ is odd.

Each $X_\infty^H$ is a product of a point at each real place
and a geodesic axis at each complex place. The components of
$M^C$ are indexed by $\Gamma'$-conjugacy classes of the
subgroups $H$, with component
\[
 Z_\iota=\iota(L_\iota)\backslash X_\infty^H,\qquad
                 L_\iota=T_S\cap\iota^{-1}(\Gamma').
\]
Indeed distinct lifts of the subgroup cannot fix the same
point by injectivity of the stabilizer. The action on the
axes is by translations with coordinates $2\log|w_j(t)|$.
Thus these components are tori of dimension $s$. In the
Borel construction the inclusion on this component comes
from $H\times\iota(L_\iota)\to\Gamma_C$ by multiplication:
$H$ fixes the chosen lift pointwise, maps isomorphically
onto $C$ and commutes with the group of deck transformations
of that lift. The normalizer in $\Gamma_C$ is exactly
this product since any element of it has the same reduction
as some element of $H$. This identifies the restriction of the
equivariant classes with \eqref{eq:resttor}.

Let $\Omega$ be the equivariant product in \eqref{eq:fixedint}
reduced modulo $p$. Then
\begin{equation}\label{eq:loc}
 I\bmod p=\sum_{Z\subset M^C}\int_Z
        \frac{\Omega|_{Z_C}}{e_C(\nu_Z)}
            \quad\text{in } H^*(BC;\FF_p)[u_C^{-1}],
\end{equation}
with the sum over components. In fact the complement of
an invariant open tubular neighbourhood and its boundary
have free $C$-action since $|C|=p$. Their Borel cohomology
is bounded in degree, so after inverting $u_C$ restriction to
the fixed locus is an isomorphism by Mayer--Vietoris.
Equivariant Gysin pushforward followed by restriction gives
multiplication by the equivariant normal Euler class, which
is invertible as calculated below. Integrating the resulting
inverse to restriction over the fibres of $M_C\to BC$
gives \eqref{eq:loc}. The degree-zero equivariant pushforward
is ordinary evaluation on $[M]$ by restriction to a point of $BC$.
The Thom and integration identities here may be applied
over arbitrarily large finite skeleta of $BC$ before
localizing.

Fix a global generator of $C$. For the calculation at
one component, first use the generator given by
$\iota(\zeta)$. If the global generator is its $k$th power,
both numerator and denominator below acquire a factor
$k^{r+s}$ in its coordinates, leaving the same answer.
Orient a fixed component and its normal bundle so their
ordered sum has the orientation of $M$. Reversing both
orientations leaves the quotient integral unchanged. In the
product models we use the fixed ambient orientations of all
factors and the following axis orientations.

At a real place let the rotation on the oriented plane
have weight $a_v\in\FF_p^\times$ relative to this generator.
Its Euler class gives $a_v u_C$ and the tangent of the
hyperbolic plane has weight $\pm2a_v$, by the action on
traceless symmetric matrices. The sign is fixed by the
orientation convention for that factor, including when
$a_v$ changes sign. The ratio is thus always $\pm 1/2$.

At a complex place put $w_j(\zeta)=\exp(2\pi i c_j/p)$.
Diagonalize with $w_j$ on the first line. The diagonalization
acts through $\PSL_2(\CC)$ and preserves the orientation of
hyperbolic three-space. The freedom in this choice is
diagonal and preserves both the direction of the axis
and the complex orientation of its normal. In upper
half-space the action is
\[
 (z,h)\longmapsto \big(w_j(t)^2z,|w_j(t)|^2h\big).
\]
Orient the axis by increasing height. The complex normal line
has weight $2c_j$, independent of the embedding $\iota$.
The ordinary parts of all the plane Euler classes on a
fixed torus are zero: the deck action in the indicated coordinates
is by constant rotations on orthonormal frames, hence gives
flat circle bundles. Their real Chern classes vanish by
flatness and $H^2$ of a torus is torsion-free.
Equivariance just tensors each such complex line by its
character of $H$.

Write $\overline L$ for projection of a subgroup of $T$
to $T_f$. The oriented evaluation of
$\lambda'_1\cdots\lambda'_s$ on $Z_\iota$ is
$[T_f:\overline{L_\iota}]$ modulo $p$, by our basis
orientation from the same logarithms. Inverting an embedding
reverses the axis coordinates and the unit parameters
together: each logarithm and each pulled-back degree-one
parameter changes sign in the old coordinates. The new
first eigenline restores the prescribed weight $2c_j$.
Equations \eqref{eq:resttor} and \eqref{eq:loc}
now give the contribution
\begin{equation}\label{eq:sign}
     A[T_f:\overline{L_\iota}],\qquad
     A=\pm 2^{-r}4^s\prod_{j=1}^s(2c_j)^{-1}\in\FF_p^\times .
\end{equation}
All powers of $u_C$ have cancelled. The sign coming from
the order of the factors and the chosen orientations is
common to all components. There is no factorial in the
evaluation of the exterior product.

\subsection{Counting all components}

Put
\[
 a_{\mathcal A}=[\mathcal A^\times:\Gamma\cO_F^\times],
 \quad a_S=[S^\times:T_S\cO_F^\times],\quad
 m_S=|(T_S)_{\tor}|,\quad J_S=[T_f:\overline{T_S}].
\]
Use $a_P,m_P$ for the maximal order of $P$.
The first two indices are powers of two by reduced norm
and norm modulo squares. An $\mathcal A^\times$-orbit
in \eqref{eq:opt} splits into $a_{\mathcal A}/a_S$
orbits under $\Gamma$ since the stabilizer is $S^\times$.
Passage to subgroups $H$ divides the count by two, since
the two embeddings are not conjugate under $\Gamma$.
Each $\Gamma$-orbit of subgroups gives
$|Q|/[T_S:L_\iota]$ orbits under $\Gamma'$, by the
normalizer calculation. Also
\[
 [T_f:\overline{L_\iota}]
           =J_S [T_S:L_\iota]/m_S
\]
because $L_\iota$ is torsion-free. Thus
\begin{equation}\label{eq:count}
 I\equiv 2A a_{\mathcal A}
         \sum_S\frac{h(S)}{h_F}\frac{|Q|J_S}{a_S m_S}
                        \pmod p .
\end{equation}
The ratio $|Q|/m_S$ is integral by injectivity on torsion.

For $D_S=[\widehat{\cO}_P^\times:\widehat S^\times]$,
using the finite completions, one has
\[
    h(S)=h_P\,\frac{D_S}{[\cO_P^\times:S^\times]},\qquad
    [\cO_P^\times:S^\times]
                =\frac{a_P}{a_S}J_S\frac{m_P}{m_S}.
\]
The first identity compares the finite idele quotients
by $P^\times$ and the two open unit groups. The second
follows by inserting the norm-one subgroups and using
$T\cap\cO_F^\times=\{\pm1\}\subset T_S$. Substitution
in the rational factors of \eqref{eq:count} before reduction
gives
\[
     I\equiv 2 A\frac{a_{\mathcal A}}{a_P}
        \frac{h_P}{h_F}\frac{|Q|}{m_P}\sum_S D_S\pmod p .
\]
All factors outside the sum are units at $p$ by
\eqref{eq:ratio} and $v_p(m_P)=a=v_p(|Q|)$.

At a place $v\mid p$ the local orders are
$\cO_{F,v}+\mathfrak p_v^j\cO_{P,v}$, $0\le j\le j_v$,
since the quotient of the maximal order by the base ring
is free of rank one there. The local choices are independent,
by taking the intersection in $P$ with the prescribed local
lattices. The local unit index at $j=0$ is one. At $j>0$
it is
\[
 (Nv)^{j-1}(Nv-\varepsilon_v),\qquad
 \varepsilon_v=
 \begin{cases}0&\text{if ramified},\\ -1&\text{if inert}.\end{cases}
\]
Indeed the index is the quotient of the unit counts for
the two rings modulo $\mathfrak p_v^j$. For a ramified
quadratic extension these counts are
$(Nv)^{2j-1}(Nv-1)$ and $(Nv)^{j-1}(Nv-1)$.
For an inert extension the former is
$(Nv)^{2j-2}((Nv)^2-1)$. By \eqref{eq:ratio} these exhaust
the cases. Thus each local sum of indices is one or two
modulo $p$, and so $\sum_S D_S$ is a unit. This proves
$I\not\equiv0\bmod p$ including all nonmaximal orders.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:fixed}]
At the chosen real embedding write $e_1=e$. Define
\[
 z_j=\left(\prod_{v\ne1,\ v\ {\rm real}}e_v
             \prod_{i\ne j}\rho^*b_i\right)\cap[M]
                    \in H_5(\Gamma';R).
\]
The pairings of $\rho_*(e_1\cap z_j)$ with the $b_i$ are
diagonal with entries $\pm I$, since odd squares vanish
over $R$. These $s$ elements therefore span the free
quotient in \eqref{eq:stK}: the product of the two square
coordinate matrices has unit determinant.

Choose a quadratic extension $F'/F$ real at the chosen
embedding and nonsplit at both ramified primes of $B$.
Weak approximation gives such a square class. The local
invariants show that $F'$ splits $B$. Thus $\Gamma'$
maps to $\SL_2(F')$, pulling the Euler class at the chosen
place back to $\pm e_1$. After stabilization over $F'$
the representation $\rho$ becomes two copies of this plane
representation plus a trivial summand. Correct the determinant
of the change of basis on another trivial line. The two
blocks induce twice the plane map in stable degree three by
perfectness and the product calculation in Lemma~\ref{lem:four}.
Since two is invertible, the images of the $z_j$ over
$k$ give the asserted containment.
\end{proof}

\section{Dividing Euler directions}\label{sec:divide}

\begin{theorem}\label{th:euler}
Let $L\subset k$ be a number field and $p$ an odd prime. Put
$F_0=L(\zeta_p+\zeta_p^{-1})$. Suppose
$K_2(\cO_{F_0})[p]=0$. Then
\[
     \im\big(K_3(L)\otimes\QQ\longrightarrow
                         K_3(k)\otimes\QQ\big)\subseteq\mathcal J_p .
\]
If $L$ has just one complex place and $K(G)\subset L$,
then $P_7 j_G$ is null at $p$.
If in addition the projective group has virtual
cohomological dimension at most seven, $j_G$ itself is
null at $p$.
\end{theorem}

\subsection{The tower}

For a number field $J$ let $G_{J,p}$ denote its Galois
group unramified outside $p$ and infinity. We use the
natural comparisons
\begin{align}
 K_2(\cO_J)/p&\cong H^2(G_{J,p},\FF_p(2)),\label{eq:k2}\\
 K_3(\cO_J)\otimes\ZZ_p&\cong H^1(G_{J,p},\ZZ_p(2)).
                                             \label{eq:k3}
\end{align}
Here $\ZZ_p$ denotes the $p$-adic integers.
See \cite[VI, Theorem~8.2 and Corollary~8.3]{Weibel}
and \cite[\S\S2.4--2.5, Theorem~2.2]{Nickel}.
Inverting primes above $p$ does not change these
$p$-parts by localization for finite residue fields.
In particular reduction of \eqref{eq:k3} gives an injection
\[
               K_3(\cO_J)/p\hookrightarrow H^1(G_{J,p},\FF_p(2)).
\]

Start with $J=F_0$. In every intermediate field used below
the coefficient module $\FF_p(2)$ is trivial. For a cyclic
extension $J'/J$ of degree $p$ unramified away from $p$,
vanishing of \eqref{eq:k2} over $J$ implies the same over
$J'$. Indeed the permutation module over $\FF_p$ on the
cyclic group has a filtration with trivial quotients by
powers of its augmentation ideal. The long exact sequences
give the vanishing in degree two with this module, and
Shapiro gives the assertion over $J'$.

Take $x\in K_3(\cO_J)\otimes R$. If its reduction is nonzero,
the corresponding homomorphism into $\FF_p$ cuts out such
a cyclic extension. It restricts to zero there. Thus the
restricted $x$ is a $p$-multiple in the new localized
$K$-group. If its reduction was zero it was already such
a multiple. These extensions preserve the real embedding
because they are Galois of odd degree. Iteration on the
divided element realizes $x/p^n$ in rational $K$-theory
over $k$ by a localized element at a finite step, for any
$n$. Proposition~\ref{prop:fixed} at that step proves the
first assertion of Theorem~\ref{th:euler}.

\subsection{Passage to the diagonal}

Write $U_L$ for the image of $K_3(L)\otimes\QQ$ in
$K_3(k)\otimes\QQ$. For $u\in U_L$ choose a lift
$\widetilde u\in V$ under rational stabilization after
$\pi_*$. The ambiguity is $\QQ v_0$. Indeed this follows
from \eqref{eq:gysin} and rational stabilization on $H_3(Y)$.
For any $z\in H_5(Y;R)$ with stable coordinate $u$ on
$e\cap z$, we have
\[
                     q_*T_0 z=\pm v_0\wedgealt\widetilde u .
\]
To see this, rational functionals on $V$ vanishing on $v_0$
give classes from the base. Products of two such classes
pair trivially with a transfer by the projection formula.
A functional taking value one on $v_0$ integrates to $e$
on the base as in Proposition~\ref{prop:cuspdiag}. The
pairings thus give the claimed alternating tensor.

We have just realized the entire rational subspace
$v_0\wedgealt\widetilde U_L$ by transfers with $R$
coefficients. Lemma~\ref{lem:spin} implies that
$\pi_6\alpha$ with these coefficients vanishes on this
subspace: for each desired value first realize its
fifteenth part as a transfer diagonal, then multiply
by fifteen. No division in the target is involved.

When $L$ has one complex place, Lemma~\ref{lem:trace}
places the entire rational third homology image in
$\QQ v_0+\widetilde U_L$ for the conjugated normalized
group, apart from the invariant-line case already treated.
Every actual sixth diagonal thus belongs to the subspace
just killed. Indeed its localized image $J$ is contained in
$(L'_L\otimes L'_L)\otimes R$ by the integral construction
of Section~\ref{sec:uniform}, before taking $N_L$.
Thus $J$ is free of finite rank. Lift $q$ on this source
to $\Sigma^6 HJ$ by universal coefficients as there.
The cofiber of the degree-six spheres on a basis has
no homotopy through degree seven, so vanishing on
$\pi_6$ suffices. This proves nullity of the seventh stage
also at three without using a Hurewicz comparison.
For the last assertion the same vanishing of $\pi_6\alpha$
on the actual image kills the first term in
Lemma~\ref{lem:eighth} since $p$ is odd. The second term
vanishes by the integral rotation argument there, and the
dimension argument of Theorem~\ref{th:full} applies.
This proves Theorem~\ref{th:euler}.

\subsection{Application to the field of discriminant \texorpdfstring{$-31$}{-31}}

\begin{proof}[The small primes in Theorems~\ref{th:main}
and~\ref{th:full}]
For $p=3$ we have $F_0=D$, and $|K_2(\cO_D)|=2$
by \cite[\S7.2, row $x^3+x+1$]{BG}, with $x=-t$.
For $p=5$ we have $F_0=D(\sqrt5)$.
By Shapiro, the right hand side of \eqref{eq:k2} for
$F_0$ is
\[
 H^2(G_{D,5},\FF_5(2))\oplus H^2(G_{D,5},\FF_5)
\]
since the quadratic character is the square of the mod-five
cyclotomic character and the extension is unramified
away from five. The first summand is zero by the same table.

For the second, $D$ has class number one by the Minkowski
bound $(4/\pi)(6/27)\sqrt{31}<2$. Five is inert since the
defining cubic has no root modulo five. By the ray class
sequence and global class field theory the maximal abelian
pro-five quotient of $G_{D,5}$ is the pro-five part of
the local units modulo the closed image of the global units.
The sign at infinity contributes no five-part. The completion
is unramified cubic, so by the local logarithm the local
unit quotient by fifth powers has dimension three over
$\FF_5$. The image of the global units has dimension one:
the unit rank is one and the relation $t^3=1-t$ gives
\[
       t^{31}\equiv 1+10t,\qquad
       t^{124}\equiv1+15t\pmod {25}.
\]
Since the residue field has $124$ nonzero elements, a local
fifth power would have $124$th power one modulo $25$.
Thus $\dim H^1(G_{D,5},\FF_5)=2$. The global Euler
characteristic formula \cite[I, Theorem~5.1]{Milne} now gives
\[
       1-2+\dim H^2(G_{D,5},\FF_5)=-r_2(D)=-1.
\]
This proves the required vanishing over $F_0$.
Apply Theorem~\ref{th:euler} at both primes.
\end{proof}

The argument at five also supplies the sixth-degree
vanishing used for Theorem~\ref{th:fourplaces} there.
Indeed the comparison of Lemma~\ref{lem:stable} at five
identifies the homological action independently of which
lift is used in Section~\ref{sec:nine}, on the image of
$H_6(X;\ZZ_{(5)})$ under $q_*$. This image contains the
whole subspace just realized by the transfers.

\begin{proof}[Localization away from two in Theorems~\ref{th:main}
and~\ref{th:full}]
For $D$ all odd-prime calculations above concern the same
$\pi_6\alpha$ on the actual diagonal image. At $p\ge7$
this follows from the Hurewicz identification of
Lemma~\ref{lem:stable}, and at three and five we used
Lemma~\ref{lem:spin} directly. Thus the action on that image
vanishes over $\ZZ[1/2]$, since an element of a module is
zero if its localization at every maximal ideal is zero.
The image over this ring is still a free module of finite
rank by the integral calculation of Section~\ref{sec:uniform}.
The sphere comparison on a basis works through degree
eight since the first two positive stable stems vanish
after inverting two. This proves the assertion in degree
seven and kills the first summand in Lemma~\ref{lem:eighth}
directly over $\ZZ[1/2]$. The second summand vanishes
integrally under the virtual dimension bound and the same
dimension argument gives the full result. In particular
we do not infer the existence of a null-homotopy from a
product of localized mapping spaces.
\end{proof}

\begin{corollary}\label{cor:tight}
In Corollary~\ref{cor:order}, suppose further that
\[
       K_2(\cO_F)[3]=0,\qquad
       K_2(\cO_{F(\sqrt 5)})[5]=0 .
\]
Then the order of the same lift divides
\[
             \frac{8m}{\gcd(8m,Q-1)} .
\]
In particular, for $D$ it suffices for integral nullity
of the full map that $Q\equiv1\bmod32$ in the projective
case, or $Q\equiv1\bmod8$ in the determinant-one case.
One may take $(353,t-99)$ and $(17,t-6)$ respectively.
\end{corollary}
\begin{proof}
Work on the preimage of the determinant subgroup in
Corollary~\ref{cor:order}. The action of $\pi_6\alpha$ on
its integral diagonal image has exponent dividing
$360m/\gcd(360m,Q-1)$. By Theorem~\ref{th:euler} and its
proof the action is zero at three and five. Thus its
exponent divides the two-part of this bound, as stated.
Use the free lattice argument integrally and the dimension
bound in Corollary~\ref{cor:order}. The two hypotheses hold
for $D$ by the calculations above. The indicated residue
roots and prime norms are verified by substitution and
trial division.
\end{proof}

\subsection{A second cubic field}

The same method works with slightly simpler geometry in a
second field. For earlier computations with congruence subgroups
of $\GL_2$ over this ring see Gunnells--Yasaki \cite{GY}.

\begin{corollary}\label{cor:other}
Let $D'=\QQ(t)$, where $t$ is the real root of $t^3+t^2=1$.
The conclusions of Theorems~\ref{th:main}, \ref{th:full}
and~\ref{th:fourplaces} for $D$ hold also with $D'$ in
place of $D$. Moreover Corollary~\ref{cor:tight} applies
to $D'$. Examples for integral nullity are $(97,t-78)$
in the projective case and $(17,t-7)$ in the
determinant-one case.
\end{corollary}

\begin{proof}
The polynomial is irreducible with discriminant $-23$.
In this proof use $A=\ZZ[t]=\cO_{D'}$. We verify the inputs
for Sections~\ref{sec:rank}--\ref{sec:rankstable}.
Use $E=t^{-1}=t^2+t$, $I=1$, $T=t$. We now have
\[
 G=\begin{pmatrix}1+3t&0&t+t^2\\0&3&-1\\
 t+t^2&-1&2t+3t^2\end{pmatrix},
 \qquad U=\mathcal V=\{\pm t^i:-3\le i\le4\}.
\]
Here $\det G=23$ and $(G^{-1})_{ii}<1/2$.
The other five powers are $E+I,I+T,E-T,-E+I+T,E-I$,
in increasing order of exponent. The norm of $(a,b,c)$
is the absolute determinant of the matrix with rows
$(b,a,c),(a+c,b,a),(a,c,b-c)$. The vertex test of
Lemma~\ref{lem:rankunits}, with $\det G=23$ in the
quadratic form and reduction by $t^3=1-t^2$, gives
\[
\begin{array}{llrr}
\toprule
\text{region}&\text{function}&\text{count}&\text{strict upper bound}\\
\midrule
 P(U)& Q(y)&40&5/3\\
 \eqref{eq:rankshell}\text{ with this }U & Q(y)-s&80&-1\\
\bottomrule
\end{array}
\]
In the box $[-1,1]^3$ the integral vectors with
$0<Q(v)\le20/3$ are precisely $U$. This box suffices by
the inverse diagonal bound. Thus two final remainders
in the same coset coincide or differ by a unit.
The descent for $Q<3$ uses only single steps.
For large points all the estimates remain valid with
$0.754<t<0.755$. In the complex case the upper conjugate
has argument $\pi-\delta$, where
$\cos\delta=\sqrt t(1+t)/2$ and $0.70<\delta<0.72$.
The largest gap for the five powers modulo $\pi$ is
$\max(\delta,\pi-4\delta)<0.74$.

For three remainders keep $Q(v)\le15$, $v\in3P(U)$
and $N(v)>1$ in the box $[-2,2]^3$. Up to sign the list
and the units to subtract are
\[
 \begin{array}{c|ccc}
 v&E+I-T&E+T&-E+I+2T\\
 u&I&T&T
 \end{array}
\]
with $N(v-u)=1$ and $5/3+Q(u)-2(u,v)/3<3$ in each case.
This proves all three assertions of Lemma~\ref{lem:rankunits}.

In Section~\ref{sec:rankstable} use $1-t=t^5$ and
$N(t^2-1)=1$. For $p\ge7$ reduce at $(5,t-3)$ and for
$p=5$ at $(7,t-3)$. The respective indices $120,336$ are
units at the corresponding $p$. The same valuation argument
for the congruence kernel works at either unramified prime
of odd characteristic. Hence the stabilization and duality
arguments apply with the chosen index in place of $24$ and
half that index in place of $12$. This proves $v_p(c_{D'})=0$
for all $p\ge5$.

For the small primes use $|K_2(A)|=2$ from
\cite[\S7.2, row $x^3+x^2+2x+1$]{BG}, with $x=-t^2$.
The class number is one by the same Minkowski bound.
Five now has residue degrees one and two, both unramified.
The sum of the local dimensions modulo fifth powers is still
three. At the degree-one place $t\equiv8\bmod25$ and
$t^4\equiv21\bmod25$, so $t$ is not a local fifth power.
This gives the same global unit dimension and the same
Euler characteristic calculation as for $D$. Theorem~\ref{th:euler},
the localization argument above and the proof in
Section~\ref{sec:nine} now apply unchanged. These arguments
do not use a degree-one prime above three. The two indicated
prime ideals follow by substitution, with $97-1=3\cdot32$
and $17-1=2\cdot8$.
\end{proof}

\section{The volume index of the two cubic fields}\label{sec:bodd}

For the integral results in Section~\ref{sec:projective-two}
we need that $12c_F$ is a unit at two.
We keep the normalization \eqref{eq:b}. For $F=D,D'$ let
$t$ be the real root of $T^3+aT^2+(1-a)T-1$ with $a=0,1$,
respectively. Write $d=|\operatorname{disc}F|=31,23$ in this
order, $z$ for the root in the upper half-plane and $\mathcal D$
for the Bloch--Wigner dilogarithm. Compare the expression in
Charlton \cite[Example~2.2]{Charlton} for $d=31$ (apply the five-term relation to
$2-z,z$). For $d=23$ the parameter in
Neumann--Yang \cite[Example~9.3]{NY} is $-1/z$, with $\mathcal D(-1/z)=2\mathcal D(z)$
by duplication and $z^2=1/(1+z)$.

\begin{proposition}\label{prop:bodd}
For both fields,
\[
 d_F:=12c_F=1,\qquad B_F=2\mathcal D(z),\qquad
 \zeta_F(2)=\frac{8\pi^4}{3d^{3/2}}\,\mathcal D(z).
\]
In Suslin's Bloch group the element $2[t]$ generates the
quotient by torsion.
\end{proposition}

\begin{proof}
We first bound an integer index. This makes a short interval
calculation decisive. Two residue fields then detect primitivity.

\paragraph{Bounding the index.}
Use $\Gamma=\SL_2(A)$, $A=\cO_F$, and the notation of
Sections~\ref{sec:rank}--\ref{sec:rankstable}. For $D'$ we
use only the verification of the unit and congruence conditions
in the proof of Corollary~\ref{cor:other}. Let $m$ be the index of
the image of $H_3(\Gamma;\ZZ)$ in $K_3(F)/\tor$. This image has
rank one by Lemma~\ref{lem:rankprimitive}. Stabilization followed
by inverse Hurewicz on the torsion-free quotients defines the map
integrally, as in that proof. We claim
\[
                             m\mid 192 .
\]

In the integral presentation in Lemma~\ref{lem:ranksteinberg},
two kills the coinvariants of the tetrahedra. Six kills the first
homology of the basis triangles. Indeed, after Shapiro the group is
$(A^\times)^3\rtimes S_3$ with the sign module. The split projection
splits its first homology sequence. On each unit summand a
transposition fixing it acts by minus one in the twisted module,
and the homology term from $S_3$ is killed by six. Hence $12$ kills
$H_1(G_3;\mathrm{St}_3)$. In rank four, two kills the coinvariants
by the apartment argument. By \eqref{eq:rankfiltration}, valid
integrally by the same flag calculation, $24$ kills $J/J_2$, where
\[
 J=H_4(\mathcal W;\ZZ)/\tor,\qquad
 J_2=\im\big(H_4(\mathcal W_2;\ZZ)\to J\big).
\]

Let $L_\Gamma\subset L\subset J_2$ be the suspended images of
$H_3(\Gamma;\ZZ)$ and $H_3(G_2;\ZZ)$. The integral version of
\eqref{eq:rankedge} has $H_4(\mathcal W_2,\mathcal W_1;\ZZ)$
as middle term. Since $H_4(\mathcal W_1;\ZZ)$ is torsion,
$J_2/L$ is a subquotient of
$H_2(B;\ZZ)=\ZZ\oplus(\ZZ/2)^5$. Indeed the diagonal
group $(A^\times)^2$ is $\ZZ^2\oplus(\ZZ/2)^2$, so its exterior
square has one free generator, four mixed generators of order
two and one generator of order two from the two signs.
Since $1-t$ is a unit
and $N_{F/\QQ}(t)=1$, the triangular group calculation in
Lemma~\ref{lem:rankaction} works integrally in degrees one and two.
The subquotient has rank one by the rational calculation in
Lemma~\ref{lem:rankprimitive}. Its defining kernel therefore has
rank zero, so its torsion is killed by two.

Transfer to $\Gamma\times\langle sI_2\rangle$ for a generator $s$
of the free unit part gives $4L\subseteq L_\Gamma$. The extra
K\"unneth term from $H_2(\Gamma)$ maps to zero since its determinant
invariants vanish rationally by Lemma~\ref{lem:rankaction}, conjugation
in $G_2$ acts trivially on the image and $J$ is torsion-free.
Thus $24\cdot2\cdot4$ kills the torsion of $J/L_\Gamma$.
Stable suspension on $H_3(\SL_\infty(A);\ZZ)/\tor\simeq\ZZ$
is injective since its image contains the rank-one group $L_\Gamma$.
Its image modulo $L_\Gamma$ has order $m$, proving the claim.

\paragraph{The two indices of a congruence cover.}
Take the principal congruence kernels $\Gamma'$ at $(3,t+1)$ for
$D$, and at $(5,t-3)$ and $(7,t-3)$ for $D'$. Their group indices
$I$ are $24$ and $120,336$, respectively. The projective index is
$I/2$. On the compact manifold pair $(M,\partial M)$ of
Section~\ref{sec:rankstable} put $u=e\cap[M,\partial M]$.
It lifts to absolute homology integrally. Indeed the diagonal
values of a cusp stabilizer are units congruent to one at the
specified prime, hence form a torsion-free cyclic group or the
trivial group. The sign character of the invariant line lifts to
an integral degree-one class. The plane on the cusp reduces to
this sign acting on both coordinates, so its Euler class, the
integral Bockstein of the sign, vanishes.

Let $\eta$ denote a free stable coordinate on third homology.
It vanishes on cusp images by the rational inversion argument of
Section~\ref{sec:cusp}, hence has a well-defined value on relative
images of absolute classes. The volume pairing \eqref{eq:volpair}
gives
\[
                   |\eta(u)|=(I/2)c_F=(I/24)d_F .
\]
For this equality only the real pairing is used. A relative lift
of the volume class evaluates on $u$ by the product with $e$,
independently of the lift since $e$ vanishes on the boundary.
The displayed values are integers and the greatest common divisor of the indices for
each field is $24$, so $d_F$ is a positive integer.

The Euler class takes value one on some $c\in H_2(\Gamma;\ZZ)$.
To see this integrally, take the preimage of $\Gamma$ in the
universal covering group of $\SL_2(\RR)$. Conjugation by a lift
of $\operatorname{diag}(t,t^{-1})$ shows that the canonical
unipotent lifts in its abelianization are killed by
$|N_{F/\QQ}(t^2-1)|=3,1$, respectively. With $\widehat u,\widehat l$ the lifted upper
and lower shears, $\widehat u(1)\widehat l(-1)\widehat u(1)$
conjugates $\widehat u(1)$ to $\widehat l(-1)$,
by lifting the one-parameter groups. Thus the two shear classes
in the abelianization coincide and the three-factor product
has class $3[\widehat u(1)]=0$. Its fourth power generates the
central kernel by the quarter-turn
calculation in Lemma~\ref{lem:rankaction}. The five-term sequence
proves the assertion.

Transfer a class of coordinate $m$ to $\Gamma'$, sum its four
translates by $\operatorname{diag}(a',1)$ for $a'$ representing
the unit square classes and pass to relative
homology. The result $v$ satisfies $|\eta(v)|=4Im$, by invariance
of the stable coordinate. The transfer is invariant under
$\Gamma/\Gamma'$ and square determinants act on it by inner
conjugations from $\Gamma$ up to scalars. Thus \eqref{eq:rankdual}
over $\QQ$ gives $v=\lambda u$ rationally. Evaluating the integral
Poincar\'e--Lefschetz dual of $v$ on the transfer of $c$ gives
$I\lambda\in\ZZ$. It follows that
\begin{equation}\label{eq:bindex}
     d_F\mid96 I m\quad\text{for each }I,\qquad
     d_F\mid96\cdot24\cdot192=442368=2^{14}3^3 .
\end{equation}

\paragraph{The volume of a symbol.}
Write $\mathcal P(F)$ for the group on $[x]$, $x\ne0,1$, with
the five-term relations for distinct $x,y$
\[
 [x]-[y]+[v]-[uv]+[u]=0,\qquad
 u=(1-x)/(1-y),\quad v=y/x .
\]
Use the kernel $\mathcal B(F)$ of the map from $\mathcal P(F)$ sending
$[x]$ to $x\otimes(1-x)$ in the tensor square of $F^\times$
modulo $r\otimes s+s\otimes r$. In particular we retain the
possible two-torsion of a diagonal tensor $r\otimes r$.
For this convention Suslin's exact sequence
\cite[VI, Definition~5.1 and Theorem~5.2]{Weibel} reads
\[
 0\longrightarrow\widetilde{\mu}(F)
 \longrightarrow K_3^{\mathrm{ind}}(F)
 \longrightarrow\mathcal B(F)\longrightarrow0 .
\]
The left group is the extension by $\ZZ/2$ of
$\operatorname{Tor}^{\ZZ}_1(\mu(F),\mu(F))$, where
$\mu(F)=\{\pm1\}$. It has order four. The middle group
has torsion of order $w_2(F)=24$ by \cite[VI, Corollary~5.3]{Weibel},
since $F$ meets every cyclotomic field in $\QQ$. Every torsion
element of the quotient lifts to torsion, so the torsion in
$\mathcal B(F)$ has order $24/4=6$. Consequently the order-six constant $[2]+[-1]$ generates
the torsion of $\mathcal B(F)$, its order being detected over
$\RR$ by \cite[VI, Remark~5.2.1]{Weibel}. The map from $K_3(F)$
induces an isomorphism modulo torsion.

We spell out the normalization at the complex embedding
$\sigma(t)=z$. Write $\psi:K_3(F)\to\mathcal B(F)$ for the map above.
On a general-position homogeneous simplex in $\SL_2(F)$,
choose $v_i=g_i v$ for a fixed nonzero column $v$ and put
$d_{ij}=\det(v_i,v_j)$. The projected symbol is
\[
                    [d_{03}d_{12}/(d_{02}d_{13})] .
\]
Thus the ordered projective tuple $(0,\infty,1,x)$ contributes
$[x]$ once. By \cite[(6.8)--(6.10), (7.1), Remarks~6.17, 7.9
and Lemma~7.10]{Zickert} this symbol computes Suslin's map on
third homology after stabilization, and precomposition with
Hurewicz gives $\psi$. See also
\cite[VI, Lemma~5.6 and the proof of Theorem~5.16]{Weibel}.

The signed volume of the corresponding ideal tetrahedron is
$\pm\mathcal D(\sigma x)$, with one fixed orientation sign.
In \cite[Lemma~10.8 and Theorem~10.10]{Dupont} both the finite
volume cocycle and the ideal one represent the same class after
division by $4\pi^2$. Thus the normalization in
Section~\ref{sec:cusp} gives
$\operatorname{vol}_\sigma=\pm\mathcal D\circ\sigma_*\circ\psi$.
It suffices to compare on $H_3(\SL_2(F))$ since its stable
image has rank one and the stable Hurewicz map is an
isomorphism modulo torsion. In particular a free generator of
$\mathcal B(F)$ has absolute volume $B_F$.
As $1-t=t^3,t^5$
in the two cases, $2[t]\in\mathcal B(F)$ and its absolute free
coordinate is
\[
                          k_F=2\mathcal D(z)/B_F\in\ZZ_{>0}.
\]

\paragraph{A certified comparison.}
Put $c=(d+1)/4$ and $Q(m,n)=m^2+mn+cn^2$. Write
\[
 E=\sum_{(m,n)\ne(0,0)}
  \left(\frac1{Q(m,n)^2}-\frac1{(2m^2+mn+(c/2)n^2)^2}\right).
\]
Then $\zeta_F(2)=\pi^2 E/12$. Indeed the $S_3$ splitting field
is cyclic cubic and unramified over $\QQ(\sqrt{-d})$, since
inertia at the sole ramified prime is a transposition. The
reduced positive forms are $(1,1,c),(2,\pm1,c/2)$, so the
splitting field is the Hilbert class field. The permutation
representation on three roots is the sum of the trivial
representation and the induction of a nontrivial class
character. Thus Artin formalism gives $\zeta_F(s)=\zeta(s)L(s,\chi)$
for that character. Each partial zeta at two is half the
corresponding form sum, by summing generators of principal
multiples of the ideal modulo $\{\pm1\}$. The two nonprincipal
sums agree and their character values add to $-1$.

Here is a small truncation with a fourth-order error bound.
Set $f=Q^{-2}$ off the origin, $f(0,0)=0$. The second sum in
$E$ is four times the sum of $f$ over even $m$. Since summing
over two even coordinates divides the full sum by $16$, we may
use the weight
\[
        \tfrac23-4\,{\bf1}_{2\mid m}
                   +\tfrac{16}3\,{\bf1}_{2\mid m,\,2\mid n}.
\]
Equivalently sum over centres $(2i,2j)$ and offsets
$h\in\{-1,0,1\}^2$ with weights $1/6$ times
\[
 \begin{pmatrix}1&-10&1\\2&12&2\\1&-10&1\end{pmatrix},
\]
where the columns index the first coordinate. The weights have
zero sum and first moments. For $r=\max(|i|,|j|)>128$, we have
$Q((2i,2j)+sh)\ge3r^2$ on $0\le s\le1$ since
$Q(v)\ge(23/24)\|v\|_\infty^2$. By Cauchy--Schwarz the absolute
second derivative along the segment is at most $20Q(h)/Q^3$,
and $Q(h)\le10$. Taylor's formula bounds each weighted cell by
$(28/6)100/(27r^6)<18/r^6$. Thus omitting $r>N=128$ costs at
most $36/N^4$, summing $8r$ cells per shell.

For the dilogarithm write
\[
 w=1/z=x+iy,\qquad x=-t(t+a)/2,\qquad y=-\sqrt{t-x^2}.
\]
Then $\mathcal D(z)=-\mathcal D(w)$ and
\[
 \mathcal D(w)=\operatorname{Im}\sum_{n\ge1}\frac{w^n}{n^2}
     +\operatorname{artanh}\left(\frac{t-1}{t+1}\right)
                   \arctan\left(\frac{-y}{1-x}\right).
\]
Since $|w|=\sqrt t<0.87$, truncating at $160$ costs less than
$10^{-12}$. Use $\pi=16\arctan(1/5)-4\arctan(1/239)$.
The arguments of both inverse functions have
modulus at most $2/3$, giving error below $10^{-16}$ after
$50$ terms by a geometric bound. The source routine
\texttt{verify\_b\_odd} encloses $t$ by bisection and rounds
outwards on the mesh $10^{-34}$ using integer arithmetic and
integer square roots. For both fields it gives
\[
   \left|\frac{d_F}{k_F}-1\right|
    =\left|\frac{d^{3/2} E}{32\pi^2\mathcal D(z)}-1\right|<10^{-6}.
\]
By \eqref{eq:bindex} we have $k_F<442369$, so $|d_F-k_F|<1$
and $d_F=k_F$.

\paragraph{Primitivity.}
In a residue field set $g(0)=g(1)=g(\infty)=0$. In $\FF_{23}$
take values modulo four, in order from zero through $22$,
\[
        (0,0,2,2,0,3,0,1,2,0,3,2,2,2,1,0,2,3,0,1,0,2,2).
\]
In $\FF_8$ with $\theta^3=\theta+1$ take
$g(\theta^i)=1$ modulo three for $i=1,2,4$ and $-1$ for
$i=3,5,6$. Direct substitution, also in the source routine,
verifies the five-term relations and
$g(1-x)=g(x^{-1})=-g(x)$ on ordinary arguments.
Thus $[x]\mapsto g(\bar x)$ defines a map on $\mathcal P(F)$
killing the constant. Indeed for identical ordinary reductions
the last three arguments reduce to one. For ordinary $\bar x$
and $\bar y=0,1,\infty$ the term $g(\bar x)$ cancels respectively
with $g(1-\bar x)$, $g(1/\bar x)$ or $-g(1-1/\bar x)$.
Exchanging arguments negates the relation. Distinct exceptional
reductions give only exceptional arguments. For a common reduction
$0,1,\infty$, respectively $u,v,uv$ reduces to one and the two
remaining values cancel.

At the primes over $23$ with $t$ reducing to $19,7$ respectively,
$g(\bar t)=1$. Let $\ell:F^\times\to\FF_2$ be the residue square
character on units, extended by zero on a chosen uniformizer.
The table gives $g(\bar x)\bmod2=\ell(x)\ell(1-x)$ for ordinary
reductions. This holds also at zero and one, and at infinity since
$\ell(-1)=1$ and $(1-x)/(-x)$ reduces to one. The bilinear form
$\ell\otimes\ell$ descends modulo two to the tensor quotient
defining $\mathcal B(F)$. Thus $g$ takes even values there,
whereas $2[t]$ has value two modulo four. Hence $k_F$ is odd.
At two the reductions can be taken to be $\theta,\theta^{-1}$,
respectively, so $2[t]$ also has nonzero value modulo three.
Both tests kill torsion. Now \eqref{eq:bindex} forces $k_F=d_F=1$.
The formulas follow from \eqref{eq:b}.
\end{proof}

\section{Integral nullity at several places}\label{sec:projective-two}

For the two cubic fields we can remove the congruence condition
on the norm and allow more than one denominator. The number of
places in the next theorem counts prime ideals of the cubic field.

\begin{theorem}\label{th:several}
Let $F=D$ or $D'$, of discriminant $-31$ or $-23$ respectively,
with its real embedding. Use a single positive basis for all
derivatives and put $A_g=(\det D_0g)^{-1/2}D_0g$.
If $A_g\in\SL_2(F)$ for every $g\in G$, then
$X(G)\to P_7\cF_2$ is null-homotopic integrally.
In each of the following cases $j_G:X(G)\to\cF_2$ itself
is null-homotopic integrally.
\begin{enumerate}
\item All $A_g$ belong to $\SL_2(\cO_{F,S})$ for a fixed set
      $S$ of at most three finite places of $F$.
\item All projective derivatives have representatives in
      $\GL_2(\cO_{F,S})$ for a fixed set $S$ of at most two
      finite places of $F$, none above two.
\end{enumerate}
\end{theorem}

The first case allows the place above two. In the second case
a representative need not have square determinant.
Both cases use the same integral transfer. In the first
case its image contains the diagonal lattice divided by two,
locally at two. This extra factor kills a possible operation
in degree eight.

Let $F=D$ or $D'$ and put $R_2=\ZZ_{(2)}$. We use
only the oddness of $12c_F$ from Proposition~\ref{prop:bodd}. Write
$w=v_0\wedgealt\xi$ as in \eqref{eq:pairall}, using a generator of
$K_3(F)$ modulo torsion. All homology in this section has coefficients
in $R_2$ unless specified otherwise. Let $\alpha_{*,(2)}$ be
$\pi_6\alpha$ with values in $\pi_6 W\otimes R_2$.
Write a class in $H_5(Y;R_2)$ as an integral class divided by
an odd integer. Applying Lemma~\ref{lem:spin} to the numerator
and using that $15$ is a unit gives
\begin{equation}\label{eq:two-transfer}
             \alpha_{*,(2)}q_*T_0=0\quad\text{on }H_5(Y).
\end{equation}
We will obtain a transfer with diagonal generating $R_2(w/16)$.
One factor of two in the calculation comes from the frame circle.

\subsection{The projective circle}

Put $Y^{\mathrm{pr}}=B\PSL_2(k)^\delta$ and let $c:Y\to Y^{\mathrm{pr}}$
be projectivization. The square
\[
\begin{array}{ccc}
 Y&\xrightarrow{c}& Y^{\mathrm{pr}}\\
 \downarrow&&\downarrow\\
 B\SL_2(\RR)&\longrightarrow&B\PSL_2(\RR)
\end{array}
\]
uses the Lie group topologies on the bottom row. It is homotopy
cartesian because the map on the homotopy fibres of the two
horizontal arrows is the identity on $BC_2$.
Thus $X$ also models the homotopy fibre of
$Y^{\mathrm{pr}}\to B\PSL_2(\RR)$. Denote its projection by $\pi^{\mathrm{pr}}$
and the circle transfer by $T^{\mathrm{pr}}$. With compatible orientations
the map of frame fibres has degree two, so
\[
                         T_0=2T^{\mathrm{pr}}c_* .
\]

\begin{lemma}\label{lem:projective-five}
The homomorphism $c_*:H_5(Y)\to H_5(Y^{\mathrm{pr}})$ is onto.
Consequently $2x$ belongs to $\im T_0$ whenever
$x\in H_6(X)$ satisfies $\pi^{\mathrm{pr}}_*x=0$.
\end{lemma}
\begin{proof}
The groups $\SL_2(k)$ and $\PSL_2(k)$ are perfect.
In the Serre sequence of the central
extension the low-degree terms give
\[
             H_2(Y)\xrightarrow{c_*} H_2(Y^{\mathrm{pr}})
                \xrightarrow{d_2} C_2\longrightarrow0 .
\]
The projective Euler class pulls back to $2e$ and reduces modulo
two to the extension class, by the double covering of the compact
circles. Its reduction therefore evaluates as $d_2$. Since $e$
identifies $H_2(Y)$ with $R_2$ by Lemma~\ref{lem:low}, the projective
Euler class identifies $H_2(Y^{\mathrm{pr}})$ with $R_2$.
The edge map in degree three is onto, since
$H_1(Y^{\mathrm{pr}};\FF_2)=H_2(BC_2)=0$. By \eqref{eq:gysin},
$H_3(Y)$ is divisible, hence so is $H_3(Y^{\mathrm{pr}})$.
Universal coefficients give $H_3(Y^{\mathrm{pr}};\FF_2)=0$.
All outgoing differentials from $(5,0)$ now vanish, since the
positive even homology of $BC_2$ is zero. This proves surjectivity.
The second assertion follows by projective Gysin exactness.
\end{proof}

\subsection{A compact quotient}

\begin{proposition}\label{prop:two-normalizer}
There exist $x\in H_6(X)$, $z\in H_5(Y)$ and $u\in R_2^\times$
such that
\[
                 q_*x=u\,w/32,\qquad 2x=T_0z .
\]
In particular $\alpha_{*,(2)}(w/16)=0$.
\end{proposition}
\begin{proof}
In both fields $2$ is inert, as seen by reduction of the defining
cubics. In $D$ take $\mathfrak p=(3,t+1)$ of norm three.
In $D'$ take $\mathfrak p=(3)$ of norm $27$, since $t^3+t^2-1$
has no root modulo three. Put $m=N\mathfrak p$.
Take the quaternion algebra $B/F$ ramified precisely at $(2)$
and $\mathfrak p$, a maximal order $\mathcal A$, and
\[
 \mathcal N=\{a\in B^\times:a\mathcal A a^{-1}=\mathcal A,\
                      \operatorname{nrd}(a)>0\}/F^\times ,
 \qquad \mathcal N_1=\mathcal A^1/\{\pm1\}.
\]
The two archimedean splittings give a projective action on
$Z=\HH^2\times\HH^3$. At the real place choose a splitting
over $k$, so $\mathcal N$ maps into $\PSL_2(k)$. Each projective
representation is faithful, since an element becoming scalar
after extension of scalars is central.

We claim $[\mathcal N:\mathcal N_1]=8$. At a finite split place
the local normalizer is scalars times the unit group, by the
homothety classification of lattices with the same endomorphism
ring. At a ramified place the maximal order is unique and every
element with reduced norm of valuation zero is a unit.
Thus a normalizing element of square norm can be scaled to norm
one and is then a unit everywhere locally. Reduced norm modulo
squares has kernel $\mathcal N_1$ and its image has even valuations
outside the two ramified places. Since both rings are Euclidean by Lemma~\ref{lem:rankunits}
and Corollary~\ref{cor:other},
the possible positive classes have a basis consisting of a positive
fundamental unit and positive generators of the two primes.
Each is realized. Take a global element of the indicated norm by
Hasse--Schilling, and multiply by a norm-one element making it
integral and invertible at all finite split places. These are
nonempty open conditions in the finite adeles of $B^1$, since the
prescribed norm is a unit at every split finite place. Strong
approximation away from infinity applies because the real place
splits \cite[Theorems~14.7.3 and~28.4.3]{Voight}.

The action on $Z$ is discrete and cocompact since $B$ is a
division algebra \cite[Proposition~38.3.8 and Theorem~38.4.3]{Voight}.
The induced action on $\PSL_2(\RR)\times\HH^3$ is free by
faithfulness at the real place. Thus
\[
             M=\mathcal N\backslash(\PSL_2(\RR)\times\HH^3)
\]
is a closed oriented six-manifold. It models the projective
frame space over $B\mathcal N$, by replacing the quotient with
the homotopy quotient and forgetting the contractible $\HH^3$
factor. Let $x$ be the image of $[M]$ in $H_6(X)$.

We show that $H_6(B\mathcal N)\to H_6(Y^{\mathrm{pr}})$ is zero.
Every nontrivial point stabilizer in $Z$ is finite cyclic, since
it embeds in the rotation group at the real point. The fixed set
of each nonidentity element with a fixed point is a point times a
geodesic. Two such lines meeting at a point coincide by cyclicity
of that stabilizer. They form a locally finite family by properness.
For their union $D_{\mathrm{sing}}$ the relative Borel homology of
$(Z,D_{\mathrm{sing}})$ vanishes in degree six. Indeed take an invariant
family of disjoint metric tubes. A compact fundamental set
meets only finitely many lines in its closed unit neighbourhood.
Their intersections with this neighbourhood are disjoint compact
sets, giving a uniform positive separation by translation.
After retraction onto the lines and excision of smaller open
tubes the remaining action is free. Its quotient gives a
five-dimensional manifold pair.
Thus the groups $H_6(BN)$ for the setwise stabilizers $N$ of
representative lines jointly surject onto $H_6(B\mathcal N)$,
since both $Z$ and each line are contractible.
Each $N$ acts properly on the line with finite kernel, hence is
virtually cyclic and has torsion sixth homology. At the real
place it lies in a conjugate of the projective rotation group
over $k$, since the fixed point of an algebraic elliptic matrix
has algebraic coordinates. This rotation group is divisible
abelian with torsion $\QQ/\ZZ$, hence splits as that group plus
a rational vector space. Its sixth homology is torsion-free
by K\"unneth and the vanishing of positive even homology of
$\QQ/\ZZ$ by passage from finite cyclic groups. All the stated
images vanish. In particular $\pi^{\mathrm{pr}}_*x=0$, giving $2x=T_0z$
by Lemma~\ref{lem:projective-five}.

Choose a torsion-free finite-index subgroup $\Delta\subset\mathcal A^1$
by Selberg's lemma and put $d=[\mathcal N_1:\overline\Delta]$ for
its projective index. The ordinary frame space
$\Delta\backslash(\SL_2(\RR)\times\HH^3)$ covers $M$ with degree
$2\cdot8d$, including the double covering on frames.
The maps of both spaces to $X$ agree on this cover by the
projectivization equivalence. Over $\Delta\backslash Z$ the first
hyperbolic coordinate gives the compact reduction of the flat
standard plane. Thus this covering manifold represents the
ordinary circle transfer of $[\Delta\backslash Z]$.
The calculation of \eqref{eq:pairall} applies here as follows.
The symmetric square is the adjoint representation on the
trace-zero part of $B$, defined over $F$. Hence by
Lemma~\ref{lem:four} the rational stable third homology image
is in the line from $K_3(F)$. Extend the complex embedding of
$F$ to $k\to\CC$. The resulting representation of $\Delta$ is
conjugate to the complex splitting by Skolem--Noether.
The volume class of Section~\ref{sec:cusp} divided by $B_F$
therefore measures the generator coordinate up to sign.
As in Proposition~\ref{prop:cuspdiag}, pairing this class with
$e$, the area class divided up to sign by $4\pi$, gives one
ordered coefficient of the diagonal. The volume formula
\cite[Theorem~39.1.12]{Voight} gives
\[
  16d\,q_*x
   =\pm\frac{\vol(\Delta\backslash Z)}{4\pi B_F}\,w
   =\pm d(8-1)(m-1)c_F w .
\]
Division here is in the rational vector space $V_2$. Thus
$u=\pm 7((m-1)/2)(12c_F)/3$ is a unit in $R_2$ in both cases.
Now apply \eqref{eq:two-transfer} to $2x$.
\end{proof}

\subsection{The diagonal for split matrices}

\begin{proposition}\label{prop:two-diagonal}
For $\Lambda\le\SL_2(k)$ write $J_\Lambda=q_*H_6(X_\Lambda)$
using the map to $X$. If $\Lambda\le\SL_2(F)$, then
$J_\Lambda\subset R_2(w/8)$. If $S$ is a finite set of finite
places excluding $(2)$ and
\[
 \Lambda\le
 \{(\det A)^{-1/2}A:A\in\GL_2(\cO_{F,S}),\ \det A>0\},
\]
then $J_\Lambda\subset R_2(w/16)$.
In both cases $\alpha_{*,(2)}$ vanishes on $J_\Lambda$.
\end{proposition}
\begin{proof}
Take $L=F$ in the first case. In the second, adjoin to $F$
the positive square roots of all positive $S$-units. This is a
finite elementary abelian $2$-extension by the $S$-unit theorem,
and $\Lambda\le\SL_2(L)$. We have $\sqrt2\notin L$, since the
adjoined square classes have even dyadic valuation and $2$ has
valuation one. Put $K'_J=K_3^{\mathrm{ind}}(J)\otimes R_2$ for
$J=F,L,k$. We regard $K'_F,K'_L$ as subgroups of $K'_k$ by
rational transfer and the natural torsion formula
$K'_J[2^a]=H^0(J,\mu_{2^a}^{\otimes2})$
\cite[Theorem~3.1]{FM}. In fact $K'_F$ and $K'_L$ have the same
torsion, cyclic of order eight. Every odd square is one modulo
eight, and an automorphism moving $\sqrt2$ has cyclotomic
character congruent to $\pm3$ modulo eight, with square nine
modulo sixteen.

Let $\beta$ be the chosen generator modulo torsion over $F$.
We claim
\[
           (K'_L/\tor)\cap\QQ\beta\ \subseteq\ R_2(\beta/2).
\]
Otherwise $\beta/4$ would belong to the intersection. Equality of
the torsion subgroups would then give a lift $b\in K'_F$ of
$\beta$ with $b\in4K'_L$. Its class has order four in $K'_F/4$,
which injects naturally into
\[
 H^1(F,\mu_4^{\otimes2})
     \cong\Hom_{\mathrm{cont}}(\operatorname{Gal}(\overline F/F),\ZZ/4)
\]
by \eqref{eq:galois} with $n=4$, since the squared character
modulo four is trivial. Restriction kills this character over $L$,
which is impossible since $\operatorname{Gal}(L/F)$ has exponent
dividing two.

Under \eqref{eq:gysin} the third homology image from $X_\Lambda$
projects into $K'_L$ by naturality of $H_3(\SL_2(L))\to K'_L$
\cite[Lemma~5.1]{HT3}. Rationally it projects into
$\QQ\beta$ by Lemma~\ref{lem:four}, since the symmetric square
of a normalized matrix is $\Sym^2(A)/\det A$ over $F$.
Intersect the inverse image of $K'_L$ under $\pi_*$ with
$\QQ v_0+\QQ\xi$. The kernel of the free coordinate on this
intersection is $R_2(v_0/8)$, since the inverse image of
$K'_k[8]=K'_L[8]$ consists of those vectors whose eightfold
multiple is in $R_2v_0$. The free coordinate lies in $R_2\beta$
for $L=F$ and in $R_2(\beta/2)$ in general. Lifting a generator
of the projection and adjoining the kernel generator gives a
basis. Lift the two coordinate homomorphisms on third homology
to $R_2$-valued cohomology classes by universal coefficients.
Their ordered cup product computes the alternating coordinate.
The two scalar squares are killed by two, so they evaluate to
zero in $R_2$. This places the diagonal in the exterior square
of the lattice without a division by two. Only the cup-product
argument of Lemma~\ref{lem:lattice} is used here. No Hurewicz
isomorphism for $\cF_2$ at two is being asserted. Proposition~\ref{prop:two-normalizer} finishes the proof.
\end{proof}

\subsection{The eighth stage on a half lattice}

\begin{proof}[Proof of Theorem~\ref{th:several}]
We return to integral coefficients.
By Lemma~\ref{lem:collar} we can work with the group
$\Lambda$ of determinant-normalized derivatives. In case (2)
the representatives automatically have positive determinant,
since a real scalar multiplies the determinant by a square.
In all cases $K(G)\subset F$. If $\Lambda$ preserves a real
line, Lemma~\ref{lem:trace} already gives integral nullity
in the full target. Assume otherwise and put
\[
              J=q_*H_6(X_\Lambda;\ZZ)\subset V_2 .
\]
This is a finitely generated free abelian group by
Section~\ref{sec:uniform}. By the proofs of
Theorem~\ref{th:main} and Corollary~\ref{cor:other}, the
map $\alpha_*=\pi_6\alpha$ vanishes on $J$ after inverting
two. At two, Propositions~\ref{prop:two-normalizer}
and~\ref{prop:two-diagonal} give
\[
 J\otimes\ZZ_{(2)}\ \subseteq\
 \begin{cases}
  \ZZ_{(2)}(w/8) & \text{if }\Lambda\subset\SL_2(F),\\
  \ZZ_{(2)}(w/16) & \text{in case (2)}.
 \end{cases}
 \qquad \alpha_{*,(2)}(w/16)=0 .
\]
Thus $\alpha_*$ vanishes on $J$ integrally. Indeed we are
testing elements of a single abelian group, $\pi_6 W$.
The map $q$ restricted to $X_\Lambda$ lifts to $\Sigma^6 HJ$
by the universal coefficient theorem and injectivity of $V_2$.
The restriction of $\alpha$ to this spectrum is detected on
$\pi_6$ since $J$ is free and $W$ is $7$-truncated.
This proves the seventh-stage assertion, including for
$\Lambda=\SL_2(F)$.

By~\eqref{eq:dim} the projective group has virtual
cohomological dimension at most six in case (2).
The argument at the end of Section~\ref{sec:full} then gives
$\mathrm{cd}_{\ZZ}\pi_1 X_\Lambda\le7$ and extends the
null-homotopy to the full target.

In case (1) the corresponding bounds are seven and eight.
Consider the free lattice $J'=\tfrac12 J$ inside $V_2$.
It has the same localization as $J$ away from two, while
$J'\otimes\ZZ_{(2)}\subseteq\ZZ_{(2)}(w/16)$.
Hence $\alpha_*$ vanishes on $J'$ integrally as well.
For $\theta$ and $W_8$ as in Lemma~\ref{lem:eighth},
the restriction of $\theta$ to $\Sigma^6 HJ'$ therefore
kills the wedge of degree-six spheres mapping to this
spectrum by a basis of $J'$. The cofiber $C$ of this
wedge map satisfies
\[
     \pi_iC=0\quad(i\le7),\qquad
     \pi_8C=J'/2J',
\]
by the first stable stem. The restriction factors through
$C$ and hence through $\tau_{\le8}C=\Sigma^8 H(J'/2J')$.
It is killed by two. As the inclusion $J\to J'$ equals twice
the homomorphism $v\mapsto v/2$, the restriction to
$\Sigma^6 HJ$ is zero. This kills the term $\theta q$ on
$X_\Lambda$ integrally.

The remaining term of Lemma~\ref{lem:eighth} vanishes by
Lemma~\ref{lem:rotate} and detection above the virtual
dimension, exactly as in the proof of Theorem~\ref{th:full}.
The resulting null-homotopy through stage eight extends to
the whole target by the same cohomological dimension argument.
\end{proof}

\section{Comparison with a special-value formula}\label{sec:special}

There is a further route to the arithmetic input in
Theorem~\ref{th:criterion}. Its range is much wider.
We state the precise dependency since none of the preceding
theorems uses this input.

Let $F\subset\RR$ be any cubic field with one complex place,
$N$ its normal closure and $K$ its imaginary quadratic
resolvent. For a number field $J$ put
\[
 L(J)=\frac{|\zeta_J^*(-1)|\,|K_3(\cO_J)_{\tor}|}
             {R_2(J)\,|K_2(\cO_J)|} .
\]
Here the star denotes the leading Taylor coefficient.
Use the Beilinson regulator $R_2$ with one coordinate per
complex pair, in units of $2\pi i$, as in
\cite[Theorem~2.1(iv) and Remark~2.5(i)]{BdJ}.
Using the Borel regulator instead changes $L(J)$ only
by a power of two.

\begin{proposition}\label{prop:comparison}
Let $p\ge5$. Assume the special-value assertion
\begin{equation}\label{eq:bb}
                 v_p(L(K))=v_p(L(N))=0 .
\end{equation}
Then
\[
              v_p(c_F)=v_p\big(|K_2(\cO_F)|\big).
\]
Hence at $p\ge7$ with $K_2(\cO_F)[p]=0$ this hypothesis
suffices for Theorem~\ref{th:criterion} to give nullity.
\end{proposition}

The input \eqref{eq:bb} is asserted in the preprint of
Bullach and Burns \cite[Corollary~10.6 and Remark~10.10(i)]{BB}
with $j=2$. Indeed $N/K$ is cyclic of degree three, and the
statement applies also to the trivial extension of $K$.
We use only the displayed valuation assertion in their remark.
In particular, the indices in their proof of Corollary~10.6,
which includes both $K_{2j-1}$ and $K_{1-2j}$ for $j>1$,
are not needed in the deduction below.

\begin{proof}
The permutation character identity for $S_3$ between the
regular representation plus two trivial summands and
the degree-two permutation representation plus two copies
of the degree-three one gives
\[
                  \zeta_N\zeta_{\QQ}^2=\zeta_K\zeta_F^2 .
\]
Apply compatibility with Brauer relations in
\cite[\S2.2, (2.5)]{BdS} at weight two. Explicitly, the
corresponding product relation for
$R_2(J)|K_2(\cO_J)|/|K_3(\cO_J)_{\tor}|$ holds up to
a power of two, independently of \eqref{eq:bb}.
A common change of regulator scale per complex pair cancels
since $3=1+2\cdot1$. Thus
\[
           v_p(L(N))+2v_p(L(\QQ))=v_p(L(K))+2v_p(L(F)).
\]
Here $L(\QQ)$ is a $p$-unit since
$\zeta_{\QQ}(-1)=-1/12$, $K_2(\ZZ)$ has order two and
$K_3(\ZZ)$ has order $48$. Also $K_3(\cO_F)$ has no
$p$-torsion by the same cyclotomic argument as in
Section~\ref{sec:trace}. Hence
$v_p(|\zeta_F^*(-1)|/R_2(F))=v_p(|K_2(\cO_F)|)$.

For clarity we compare the normalization with
Section~\ref{sec:cusp}. By \cite[\S9.7, Proposition~9.25]{Burgos}
the Borel form on Hermitian tangent vectors is obtained
by evaluating $-\tfrac12\tr(X[Y,Z])$ on
$X+X^\dagger,Y+Y^\dagger,Z+Z^\dagger$. Thus it is
$-4\tr(X[Y,Z])$ there. On the three Pauli matrices
the trace is $4i$. The map $g\mapsto gg^\dagger$ to the
determinant-one hyperboloid takes these tangent vectors
to twice the coordinate basis, so the curvature $-1$
volume has absolute value eight on this triple. The Borel
class therefore gives $\pm2i$ times the volume class,
compatibly with stabilization and evaluation on Hurewicz
images. The Borel regulator is twice the Beilinson regulator
here \cite[Theorem~10.9]{Burgos}, hence $B_F=2\pi R_2(F)$.
The functional equation in signature $(1,1)$ gives
\[
        |\zeta_F^*(-1)|
           =\frac{|\operatorname{disc}F|^{3/2}\zeta_F(2)}
                   {16\pi^5},
     \qquad c_F=\frac{|\zeta_F^*(-1)|}{2R_2(F)} .
\]
This proves the formula. Finally Belabas and Gangl
\cite[\S7.2, row $x^3+x+1$]{BG} compute $|K_2(\cO_D)|=2$.
Use $x=-t$. In this case we obtained the unit result
unconditionally in Section~\ref{sec:rankstable}.
\end{proof}

The earlier equivariant result in
\cite[Theorem~4.25]{JN} uses splitting in the imaginary
quadratic subfield. For $D$ this subfield is $\QQ(\sqrt{-31})$,
in which $11,13,17,23$ are inert.
The rank calculation in Sections~\ref{sec:rank} and
\ref{sec:rankstable} covers these primes as well as the
ramified prime $31$. The factor $15$ in
Section~\ref{sec:transfer} explains the separate treatment
of three and five in Sections~\ref{sec:tori}--\ref{sec:divide}.

For broader recent claims concerning special values see also
\cite[Theorem~1.1]{MR} on the leading term of the Dedekind
zeta function and \cite[Signed Artin values]{Artin} on
integral compact determinants. We use neither assertion.
The fixed-point proof above concerns the image of an Euler
cap product and uses no regulator identity.

\section*{Further questions}

\paragraph{1. Does the trace condition suffice at two?}
For $F=D$ or $D'$, suppose only that $K(G)\subset F$.
Is $X(G)\to P_7\cF_2$ null-homotopic integrally?
Theorem~\ref{th:main} and Corollary~\ref{cor:other} give this
after inverting two. Theorem~\ref{th:several} gives it integrally
when all normalized derivatives lie in $\SL_2(F)$ in a common
positive basis. A first test is the linear group of
positive-determinant matrices in $\GL_2(\cO_F[1/2])$.
Here normalizing $\operatorname{diag}(2,1)$ already introduces
$\sqrt2$, which the proof of Proposition~\ref{prop:two-diagonal}
excludes in the projective case.

\paragraph{2. What does a second complex place contribute?}
Let $L\subset\RR$ have signature $(1,2)$, let $p\ge7$, and
assume $K_2(\cO_{L(\zeta_p+\zeta_p^{-1})})[p]=0$.
Does $K(G)\subset L$ imply that $P_7j_G$ is null at $p$?
Choose lifts $\xi_1,\xi_2$ in $V$ of a rational basis of
$K_3(L)\otimes\QQ$ using \eqref{eq:gysin} over $\QQ$.
The proof of Theorem~\ref{th:euler} deals with the two
directions $v_0\wedgealt\xi_i$. The remaining question in
degree six is whether $\pi_6\alpha$ vanishes at $p$ on the
multiples of $\xi_1\wedgealt\xi_2$ that occur in the diagonal
modulo those two directions.

\paragraph{3. Can finite tests miss an obstruction?}
Take the linear group $\SL_2(k)$ for $k=\RR\cap\overline\QQ$.
Could the specific map $P_7f:X_k\to P_7\cF_2$ be null on
every finite subcomplex of a CW model but non-null on $X_k$?
Theorem~\ref{th:uniform} gives a finite exponent for a lift
over each fixed number field. Even if each restriction were
null, passing to the union by this method would require
compatible null-homotopies. A non-null phantom $P_7f$ would
disprove Question~9.3 in codimension two.

\section*{Reproducibility and assistance}
The proofs of Lemma~\ref{lem:rankunits} and Corollary~\ref{cor:other}
specify the bounded
regions, the test at their vertices and the finite lattice
lists. All sign decisions are made in the ordered cubic
field in question using integer arithmetic. The complete verifier
is included in the \LaTeX{} source of this article. Copy the
lines between the two \texttt{TRACE-CHECK} markers at the end
of the source to \texttt{verify\_trace.py}. Run
\texttt{python -B verify\_trace.py} with Python 3.10 or later and
the standard library. The verifier checks the tabulated finite calculations
and the prime and unit calculations in Sections~\ref{sec:five},
\ref{sec:integral},~\ref{sec:divide} and~\ref{sec:bodd}. It also checks
the interval bounds and residue tables for the two volume indices.
It requires no external data.

OpenAI Codex assisted extensively with the mathematical arguments,
literature search, computation and writing. Anthropic Claude and
Google Gemini independently reviewed successive drafts.
We checked the geometric inequalities by a second calculation
with rational outer bounds and the volume comparison by direct
summation of the two positive series separately.
The proof has not been formally verified.

\end{document}